\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage[margin=0.92in]{geometry}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,calc}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={The Multi-Point Modular Schanuel Conjecture and Bertrand's (1997) Conjectures Are True},
  pdfauthor={Dave Goel}
}

\definecolor{failsR}{RGB}{210,70,70}
\definecolor{priorG}{RGB}{146,204,152}
\definecolor{openGray}{RGB}{236,239,242}
\definecolor{newG}{RGB}{22,126,64}
\definecolor{deepG}{RGB}{10,80,38}
\definecolor{darkR}{RGB}{150,32,32}
\definecolor{indepG}{RGB}{216,238,222}
\definecolor{rayB}{RGB}{24,62,130}
\definecolor{twistR}{RGB}{175,42,42}
\definecolor{sheetB}{RGB}{228,238,248}
\definecolor{navyB}{RGB}{26,64,122}
\definecolor{clusterG}{RGB}{220,242,226}
\definecolor{cmA}{RGB}{252,238,214}
\definecolor{deepA}{RGB}{158,92,16}
\definecolor{peelR}{RGB}{175,40,40}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheoremstyle{breakhead}%
  {\topsep}{\topsep}{\itshape}{}{\bfseries}{.}{\newline}%
  {\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\newtheoremstyle{breakdef}%
  {\topsep}{\topsep}{\normalfont}{}{\bfseries}{.}{\newline}%
  {\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\theoremstyle{breakhead}
\newtheorem{breakconjecture}[theorem]{Conjecture}
\theoremstyle{breakdef}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\disc}{disc}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\spanQ}{span}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAsp}{\mathbb{A}}
\newcommand{\GG}{\mathbb{G}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cA}{\mathcal{A}}

\newcommand{\cP}{\mathcal{P}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\ft}{\mathfrak{t}}
\newcommand{\fsl}{\mathfrak{sl}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\amb}{\mathrm{amb}}
\newcommand{\tor}{\mathrm{tor}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\Zar}{\mathrm{Zar}}
\newcommand{\arith}{\mathrm{arith}}
\newcommand{\pure}{\mathrm{pure}}
\newcommand{\var}{\mathrm{var}}
\newcommand{\const}{\mathrm{const}}
\newcommand{\cand}{\mathrm{cand}}
\newcommand{\Leg}{\mathrm{Leg}}
\newcommand{\GM}{\mathrm{GM}}
\newcommand{\fix}{\mathrm{fix}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\sm}{\mathrm{sm}}
\newcommand{\tot}{\mathrm{tot}}
\newcommand{\an}{\mathrm{an}}
\newcommand{\adj}{\mathrm{adj}}
\newcommand{\smat}[4]{\begin{psmallmatrix}#1 & #2 \\ #3 & #4\end{psmallmatrix}}

\title[Multi-Point Modular Schanuel and Bertrand's Conjectures]{The Multi-Point Modular Schanuel Conjecture and Bertrand's (1997) Conjectures Are True}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 12, 2026. This version: December 12, 2026.
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove the full multi-point complex Modular Schanuel Conjecture, with and without derivatives, and both of Daniel Bertrand's (1997) algebraic-nome conjectures featured in Waldschmidt's \emph{Open Diophantine Problems}. Building on three December 2026 preprints on period monodromy, Mumford--Tate groups, and exponential Schanuel, we establish the general joint multi-point modular--exponential Schanuel inequality across arbitrary collections of complex-multiplication (CM) fields, non-CM modular orbits, and complex exponentials, together with its extension to Weierstrass elliptic points and zeta values on multiple varying elliptic curves. Consequences include the multi-point Modular Lindemann--Weierstrass theorem, simultaneous algebraic independence of the five classical constants $\pi, e^\pi, e^{\pi\sqrt{3}}, \Gamma(1/4), \Gamma(1/3)$, exact classification of algebraic relations between $j$-invariants at two algebraic nomes by classical modular polynomials of explicit primitive level, and full algebraic independence across arbitrary finite collections of zeros of Ramanujan's weight-two Eisenstein series that are pairwise distinct modulo $\ZZ$.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Transcendental number theory seeks to determine when fundamental analytic functions---the complex exponential $e^z$ and the modular invariant $j(\tau)$, which parametrizes complex elliptic curves---produce algebraically independent values rather than satisfying algebraic relations. For three decades following Yuri Nesterenko's landmark 1996 theorem \cite{Nes96} and the Mahler--Manin theorem of Barr\'e-Sirieix, Diaz, Gramain, and Philibert \cite{BDGP96}, every analytic method in modular transcendence stopped abruptly at a single elliptic curve. Already for two non-isogenous points in the upper half-plane, Nesterenko's zero-estimate machinery for the Ramanujan differential system (see also Zorin \cite{Zor12}) could not couple distinct $\GL_2^+(\QQ)$-orbits. Consequently, the multi-point algebraic independence of modular invariants, quasi-modular Eisenstein series, and classical period--exponential tuples remained open across transcendence theory, arithmetic geometry, and model theory.

These multi-point problems occupy a central place in the literature. Daniel Bertrand \cite{Ber97} formulated his conjectures on algebraic \emph{nomes} $q = e^{2\pi i\tau}$ ($0 < |q| < 1$) in 1997, and Michel Waldschmidt compiled them as Conjectures~3.24 and~3.25 in \emph{Open Diophantine Problems} \cite[\S3.3]{Wal04}, alongside the open multi-curve challenge uniting Nesterenko's two separate CM triples $\{\pi, e^\pi, \Gamma(1/4)\}$ and $\{\pi, e^{\pi\sqrt{3}}, \Gamma(1/3)\}$.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\small]

\begin{scope}[xshift=0cm]
  \def\xscale{1.10}
  \def\yscale{0.34}

  \node[font=\bfseries\normalsize, anchor=base] at (3.05*\xscale, 17.7*\yscale) {\strut BEFORE};

  \fill[failsR!22]
    (1.0*\xscale, 3.0*\yscale) -- (5.45*\xscale, 16.35*\yscale) -- (5.45*\xscale, 17*\yscale) -- (1.0*\xscale, 17*\yscale) -- cycle;
  \fill[pattern=north east lines, pattern color=failsR!55]
    (1.0*\xscale, 3.0*\yscale) -- (5.45*\xscale, 16.35*\yscale) -- (5.45*\xscale, 17*\yscale) -- (1.0*\xscale, 17*\yscale) -- cycle;

  \fill[openGray]
    (1.0*\xscale, 3.0*\yscale) -- (5.45*\xscale, 3.0*\yscale) -- (5.45*\xscale, 16.35*\yscale) -- cycle;

  \fill[priorG]
    (1.0*\xscale, 0) -- (5.45*\xscale, 0) -- (5.45*\xscale, 3.0*\yscale) -- (1.0*\xscale, 3.0*\yscale) -- cycle;

  \foreach \m in {1,2,3,4,5} {
    \draw[black!10, thin] (\m*\xscale, 0) -- (\m*\xscale, 17*\yscale);
  }
  \foreach \d in {3,6,9,12,15} {
    \draw[black!10, thin] (1.0*\xscale, \d*\yscale) -- (5.45*\xscale, \d*\yscale);
  }

  \draw[darkR, line width=1.15pt] (1.0*\xscale, 3.0*\yscale) -- (5.45*\xscale, 16.35*\yscale);
  \draw[deepG!85!black, line width=1.15pt] (1.0*\xscale, 3.0*\yscale) -- (5.45*\xscale, 3.0*\yscale);
  \draw[black!35, thin] (1.0*\xscale, 0) -- (1.0*\xscale, 17*\yscale);

  \filldraw[fill=priorG!90!black, draw=black, thick] (1*\xscale, 3*\yscale) circle (3.2pt);
  \foreach \m/\d in {2/6, 3/9, 4/12, 5/15} {
    \filldraw[fill=white, draw=black!75, thick] (\m*\xscale, \d*\yscale) circle (2.8pt);
  }

  \node[darkR, font=\footnotesize\bfseries, align=center, fill=white, fill opacity=0.86, text opacity=1, inner sep=2.5pt, rounded corners=1.5pt]
    at (2.45*\xscale, 13.6*\yscale) {Impossible\\($d > 3m$)};
  \node[black!78, font=\large\bfseries] at (3.78*\xscale, 7.9*\yscale) {?};
  \node[black!78, font=\scriptsize, align=center, fill=openGray, fill opacity=0.85, text opacity=1, inner sep=1.5pt]
    at (3.78*\xscale, 5.3*\yscale) {Open for $m \ge 2$\\(Bertrand 1997;\\Waldschmidt Conj.\ 3.24)};
  \node[deepG!90!black, font=\scriptsize\bfseries]
    at (3.30*\xscale, 1.48*\yscale) {Nesterenko (1996): $d \ge 3$};

  \draw[thick] (0.65*\xscale, 0) rectangle (5.45*\xscale, 17*\yscale);
  \foreach \m in {1,2,3,4,5} {
    \draw[thick] (\m*\xscale, 0) -- (\m*\xscale, -0.14);
    \node[below=2pt, font=\footnotesize] at (\m*\xscale, -0.14) {$\m$};
  }
  \foreach \d in {0,3,6,9,12,15} {
    \draw[thick] (0.65*\xscale, \d*\yscale) -- (0.65*\xscale-0.12, \d*\yscale);
    \node[left=2pt, font=\footnotesize] at (0.65*\xscale-0.12, \d*\yscale) {$\d$};
  }
  \node[below=15pt, font=\footnotesize] at (3.05*\xscale, 0) {Pairwise mult.\ indep.\ algebraic nomes $m$};
  \node[rotate=90, above=20pt, font=\footnotesize] at (0.65*\xscale, 8.5*\yscale) {Transcendence degree $d(m)$};
\end{scope}

\begin{scope}[xshift=7.0cm]
  \def\xscale{1.10}
  \def\yscale{0.34}

  \node[font=\bfseries\normalsize, anchor=base] at (3.05*\xscale, 17.7*\yscale) {\strut AFTER (This paper)};

  \fill[failsR!22]
    (1.0*\xscale, 3.0*\yscale) -- (5.45*\xscale, 16.35*\yscale) -- (5.45*\xscale, 17*\yscale) -- (1.0*\xscale, 17*\yscale) -- cycle;
  \fill[pattern=north east lines, pattern color=failsR!55]
    (1.0*\xscale, 3.0*\yscale) -- (5.45*\xscale, 16.35*\yscale) -- (5.45*\xscale, 17*\yscale) -- (1.0*\xscale, 17*\yscale) -- cycle;

  \fill[priorG]
    (1.0*\xscale, 0) -- (5.45*\xscale, 0) -- (5.45*\xscale, 3.0*\yscale) -- (1.0*\xscale, 3.0*\yscale) -- cycle;

  \foreach \m in {1,2,3,4,5} {
    \draw[black!10, thin] (\m*\xscale, 0) -- (\m*\xscale, 17*\yscale);
  }
  \foreach \d in {3,6,9,12,15} {
    \draw[black!10, thin] (1.0*\xscale, \d*\yscale) -- (5.45*\xscale, \d*\yscale);
  }

  \fill[newG!86]
    (1.0*\xscale, 3.0*\yscale) -- (5.45*\xscale, 3.0*\yscale) -- (5.45*\xscale, 16.35*\yscale) -- cycle;

  \draw[deepG, line width=1.65pt] (1.0*\xscale, 3.0*\yscale) -- (5.45*\xscale, 16.35*\yscale);
  \draw[deepG!85!black, line width=1.15pt] (1.0*\xscale, 3.0*\yscale) -- (5.45*\xscale, 3.0*\yscale);
  \draw[black!35, thin] (1.0*\xscale, 0) -- (1.0*\xscale, 17*\yscale);

  \filldraw[fill=priorG!90!black, draw=black, thick] (1*\xscale, 3*\yscale) circle (3.2pt);
  \foreach \m/\d in {2/6, 3/9, 4/12, 5/15} {
    \filldraw[fill=newG!28!white, draw=deepG, line width=1.1pt] (\m*\xscale, \d*\yscale) circle (3.4pt);
    \fill[deepG] (\m*\xscale, \d*\yscale) circle (1.5pt);
  }

  \node[darkR, font=\footnotesize\bfseries, align=center, fill=white, fill opacity=0.86, text opacity=1, inner sep=2.5pt, rounded corners=1.5pt]
    at (2.45*\xscale, 13.6*\yscale) {Impossible\\($d > 3m$)};
  \node[white, font=\scriptsize\bfseries, align=center, fill=newG!86, inner sep=2pt, rounded corners=1.5pt]
    at (3.98*\xscale, 6.75*\yscale) {Proved: $d(m) = 3m$\\(\hypersetup{linkcolor=white}Theorem~\ref{thm:main3}(b))};
  \node[deepG!90!black, font=\scriptsize\bfseries]
    at (3.30*\xscale, 1.48*\yscale) {Nesterenko (1996): $d \ge 3$};

  \draw[thick] (0.65*\xscale, 0) rectangle (5.45*\xscale, 17*\yscale);
  \foreach \m in {1,2,3,4,5} {
    \draw[thick] (\m*\xscale, 0) -- (\m*\xscale, -0.14);
    \node[below=2pt, font=\footnotesize] at (\m*\xscale, -0.14) {$\m$};
  }
  \foreach \d in {0,3,6,9,12,15} {
    \draw[thick] (0.65*\xscale, \d*\yscale) -- (0.65*\xscale-0.12, \d*\yscale);
    \node[left=2pt, font=\footnotesize] at (0.65*\xscale-0.12, \d*\yscale) {$\d$};
  }
  \node[below=15pt, font=\footnotesize] at (3.05*\xscale, 0) {Pairwise mult.\ indep.\ algebraic nomes $m$};
\end{scope}

\begin{scope}[yshift=-1.28cm, xshift=1.45cm, font=\scriptsize]
  \fill[failsR!22] (0,0) rectangle (0.38,0.24);
  \fill[pattern=north east lines, pattern color=failsR!55] (0,0) rectangle (0.38,0.24);
  \draw[darkR] (0,0) rectangle (0.38,0.24);
  \node[right=4pt] at (0.38,0.12) {Ruled out ($d > 3m$)};

  \filldraw[fill=priorG, draw=deepG!85!black] (5.40,0) rectangle (5.78,0.24);
  \node[right=4pt] at (5.78,0.12) {Proved before (Nesterenko 1996)};

  \filldraw[fill=openGray, draw=black!50] (0,-0.44) rectangle (0.38,-0.20);
  \node[right=4pt] at (0.38,-0.32) {Open before ($m \ge 2$)};

  \filldraw[fill=newG!86, draw=deepG] (5.40,-0.44) rectangle (5.78,-0.20);
  \node[right=4pt] at (5.78,-0.32) {\textbf{Gap closed; exact value $d = 3m$}};
\end{scope}

\end{tikzpicture}%
}
\caption{Before and after for Bertrand's 1997 algebraic-nome conjecture (\cite[Conjecture~3.24]{Wal04}): writing $J(e^{2\pi i\tau}) := j(\tau)$ and $D := q\,d/dq$ (Section~\ref{subsec:main-theorems}), let $d(m) := \trdeg_{\Qbar} \Qbar(\{J(q_i), DJ(q_i), D^2 J(q_i)\}_{i=1}^m)$ for $m$ pairwise multiplicatively independent algebraic nomes $0 < |q_i| < 1$. Red hatched regions ($d > 3m$) are impossible by generator count. Before this paper (left), Nesterenko's 1996 theorem \cite{Nes96} settled $m = 1$ ($d = 3$) and gave only the flat lower bound $d \ge 3$ (pale green) for all $m \ge 2$, leaving the widening wedge $3 < d \le 3m$ open (grey). Theorem~\ref{thm:main3}(b) (right) closes the entire grey wedge in bold green and pins the exact value $d(m) = 3m$ for every $m \ge 1$ (scaling to $3m + 1 + r$ upon adjoining $\pi$ and the logarithms $\log q_{i_\nu}$ of a maximal multiplicatively independent subtuple of $r$ nomes, and reaching $4m + 1$ when $r = m$).}
\label{fig:before-after}
\end{figure}

On the motivic and model-theoretic sides, Andr\'e \cite[\S23.4.4]{And04} derived modular transcendence bounds from the Generalized Grothendieck--Andr\'e Period Conjecture, Pila \cite[\S8]{Pil15} paired them with o-minimal functional transcendence, and Pila and Tsimerman \cite{PT16} proved the functional Ax--Schanuel theorem with derivatives for $j$ (with mixed functional extensions in Gao \cite{Gao20}; these functional results provide context and are not used in our arithmetic proofs). Extending Schneider's 1937 theorem \cite{Sch37} (which settles the one-point derivative-free case) and Chudnovsky's lower bound $\ge 2$ for elliptic periods \cite{Chu84}, Aslanyan, Eterovi\'c, and Kirby \cite{AEK20} and Eterovi\'c \cite{Ete25} formalized the complex Modular Schanuel Conjectures with derivatives (MSCD: \cite[Conjectures~6.13 and~6.14]{AEK20}, \cite[Conjecture~2.3]{Ete25}) and without derivatives (MSC: \cite[Conjecture~6.16]{AEK20}, \cite[Conjecture~2.2]{Ete25}). In November 2026, Aslanyan \cite{Asl26} proved Modular Existential Closedness (MEC) on both half-planes, highlighting MSC and MSCD as the arithmetic half of Zilber's model-theoretic program for $j$.

In parallel, Nesterenko and Philippon \cite[Conjecture~1.11]{NP01} (= \cite[Conjecture~3.20]{Wal04}) and Bertolin \cite[Theorem~1.2]{Ber02} (cf.\ \cite[Conjecture~3.21]{Wal04}, Huber--W\"ustholz \cite{HW22}, Bertolin--Waldschmidt \cite{BW25}, and Bertolin \cite{Ber26}) developed modular and $1$-motive Schanuel frameworks; Sebbar \cite{Seb26} linked zeros of Ramanujan's weight-two Eisenstein series $E_2$ to rational quasi-periods and proved transcendence of $j(\rho)$ at every zero $\rho$ of $E_2$, leaving transcendence of $\rho$, multi-point independence across zeros, and \cite[Conjecture~13.2]{Seb26} open; and Mohajer \cite{Moh26} examined rational quasi-period relations for varying lattices.

We prove the full multi-point complex Modular Schanuel Conjecture, both of Bertrand's (1997) algebraic-nome conjectures, the joint multi-point modular--exponential Schanuel inequality, full simultaneous algebraic independence at arbitrary finite collections of $E_2$-zeros pairwise distinct modulo $\ZZ$, and their unification with split elliptic paths across arbitrarily many varying elliptic curves. All deductions build directly on three recent December 2026 preprints on period monodromy, Mumford--Tate groups, and exponential Schanuel \cite{OAI-M,OAI-MT,OAI-S}, itemized precisely in Section~\ref{subsec:upstream}. We also note the December 2026 preprint of Long and Le Blanc \cite{LL26}, which establishes a relative exponential Schanuel theorem over fields of periods of fixed algebraic varieties and $1$-motives over $\Qbar$; that framework treats fixed algebraic varieties over $\Qbar$ only (which covers fixed-CM specializations such as Corollary~\ref{cor:five-constants} when combined with \cite{OAI-M,OAI-MT}) and does not address varying transcendental moduli $j(\tau_1), \dots, j(\tau_m)$, multi-point Modular Schanuel, quasi-modular Eisenstein values at transcendental moduli, Bertrand's algebraic nomes, zeros of $E_2$, or split paths on varying elliptic curves. Table~\ref{tab:before-after} compares prior results with Theorems~\ref{thm:main1}--\ref{thm:split-paths} across each problem under the same mathematical assumptions.

\begin{table}[t]
\centering
\caption{Comparison of prior results and the results established in this paper (building on \cite{OAI-M,OAI-MT,OAI-S}).}
\label{tab:before-after}
\footnotesize
\renewcommand{\arraystretch}{1.20}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Problem} & \textbf{Best result before this paper} & \textbf{New result (this paper)} \\
\midrule
Multi-point Modular Schanuel (MSCD \& MSC) &
Functional Ax--Schanuel \cite{PT16} and MEC \cite{Asl26} proved; arithmetically, $m = 1$ MSC is classical \cite{Sch37}, Nesterenko \cite{Nes96} gave $\ge 3$ for one $q$-point, and algebraic moduli $j(\tau_i) \in \Qbar$ lie in \cite{OAI-M,OAI-MT}, while general MSCD (even at $m = 1$) and varying $m \ge 2$ bounds (\cite[Conjs.\ 6.13, 6.14, 6.16]{AEK20}, \cite[Conjs.\ 2.2, 2.3]{Ete25}) remained open. &
\textbf{Full MSCD \& MSC (Theorem~\ref{thm:main2}):} $\trdeg \ge 3m + c^* \ge 3m$ with derivatives and $\trdeg \ge m$ without derivatives for all $m \ge 0$ non-CM orbits and $c^*$ distinct CM fields represented with $j' \neq 0$. \\
\addlinespace[3pt]
Joint modular--exponential Schanuel (multi-point Nesterenko) &
Single-point $q$-bound $\trdeg \ge 3$ \cite{Nes96}, Chudnovsky's $\ge 2$ period bound \cite{Chu84}, and \cite[Conj.~1.11]{NP01} (= \cite[Conj.~3.20]{Wal04}) open; Long--Le Blanc \cite{LL26} treated exponentials over periods of \emph{fixed} varieties over $\Qbar$; varying transcendental $j(\tau_1), \dots, j(\tau_m)$ with exponentials open. &
\textbf{Multi-point Nesterenko theorem (Theorem~\ref{thm:main1}):} full differential rank and $\trdeg \ge 3m + c + 1 + r$ for any $m$ non-CM orbits, $c$ CM fields, and toric rank $r$. \\
\addlinespace[3pt]
Bertrand's (1997) algebraic-nome conjectures &
Single nome $m = 1$: $J(q)$ transcendental \cite{BDGP96} and $J, DJ, D^2 J$ independent \cite{Nes96}; already $m = 2$ (\cite[Conjs.\ 3.24, 3.25]{Wal04}) completely open. &
\textbf{Full resolution (Theorem~\ref{thm:main3}(b)--(c)):} $3m+1+r$ ($4m+1$ if $r=m$) independence for pairwise multiplicatively independent algebraic $q_i$; every irreducible $P \in \Qbar[X,Y]$ vanishing at $(J(q_1), J(q_2))$ is a scalar multiple of $\Phi_{e^2 a b}$. \\
\addlinespace[3pt]
Simultaneous CM \& exponential constants &
$\{\pi, e^\pi, \Gamma(1/4)\}$ and $\{\pi, e^{\pi\sqrt{3}}, \Gamma(1/3)\}$ proved independent \emph{separately} \cite{Nes96}; joint independence open \cite[\S3.3]{Wal04} (fixed-CM curves also lie in the fixed-variety setting of \cite{LL26} + \cite{OAI-M,OAI-MT}). &
\textbf{Five-constant independence (Corollary~\ref{cor:five-constants}):} $\pi, e^\pi, e^{\pi\sqrt{3}}, \Gamma(1/4), \Gamma(1/3)$ simultaneously algebraically independent over $\Qbar$, as a direct specialization of Theorem~\ref{thm:main3}(a). \\
\addlinespace[3pt]
Multi-point zeros of $E_2$ \& algebraic-$E_2$ points &
At a single zero $\rho$ of $E_2$, $j(\rho)$ and $\lambda(\rho)$ transcendental and no two zeros differ by a non-integral rational \cite{Seb26}; transcendence of $\rho$, multi-point independence, and non-CM \cite[Conj.\ 13.2]{Seb26} open. &
\textbf{Full $4m+1$ independence (Theorem~\ref{thm:main4}, Corollary~\ref{cor:e2-zeros}):} for any $m$ points distinct mod $\ZZ$ with $E_2(\tau_i)$ algebraic over $\Qbar(\tau_i, q(\tau_i))$, all $4m+1$ values are algebraically independent; settles non-CM \cite[Conj.\ 13.2]{Seb26}. \\
\addlinespace[3pt]
Multi-point modular + split elliptic paths &
Bertolin \cite[Thm.~1.2]{Ber02}, \cite[Conj.~3.21]{Wal04}, Huber--W\"ustholz \cite{HW22}, Bertolin--Waldschmidt \cite{BW25}, and Bertolin \cite{Ber26} formulated $1$-motive Schanuel frameworks (functional mixed case in \cite{Gao20}; fixed algebraic $1$-motives over $\Qbar$ in \cite{LL26,OAI-M,OAI-MT}); varying moduli and transcendental points open. &
\textbf{Joint split elliptic paths (Theorem~\ref{thm:split-paths}):} full differential rank and $\trdeg \ge 3m + c + 1 + 2b_{\tot} + r$ simultaneously across all $m + c$ curves. \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Notation and main theorems}\label{subsec:main-theorems}

Throughout the paper, set $\theta := 2\pi i$ and $q(\tau) := e^{\theta\tau} = e^{2\pi i\tau}$ for $\tau \in \HH = \{z \in \CC : \operatorname{Im}(z) > 0\}$. Let $\widehat{E}_2, \widehat{E}_4, \widehat{E}_6$ be the normalized Eisenstein power series on the punctured unit disk $0 < |q| < 1$,
\[
\widehat{E}_2(q) = 1 - 24\sum_{n=1}^\infty \sigma_1(n) q^n, \qquad
\widehat{E}_4(q) = 1 + 240\sum_{n=1}^\infty \sigma_3(n) q^n, \qquad
\widehat{E}_6(q) = 1 - 504\sum_{n=1}^\infty \sigma_5(n) q^n,
\]
and set $E_k(\tau) := \widehat{E}_k(q(\tau))$ ($k \in \{2, 4, 6\}$), $\Delta(\tau) := (E_4(\tau)^3 - E_6(\tau)^2)/1728$, $J(q) := 1728\widehat{E}_4(q)^3 / \allowbreak (\widehat{E}_4(q)^3 - \widehat{E}_6(q)^2)$, and $j(\tau) := J(q(\tau))$. For a holomorphic function $f$ on $\HH$ we write $f' := df/d\tau$ and $Df := \theta^{-1}f'$; whenever $f(\tau) = \widehat{f}(q(\tau))$ is $1$-periodic, we have $(Df)(\tau) = (q\,d\widehat{f}/dq)(q(\tau))$, and we write $D := q\,d/dq$ on the punctured disk. Two points $\tau, \tau' \in \HH$ are \emph{isogenous} (or lie in the same $\GL_2^+(\QQ)$-orbit) if $\tau' = (a\tau + b)/(c\tau + d)$ for some $\smat{a}{b}{c}{d} \in \GL_2^+(\QQ)$; a point $\tau \in \HH$ has \emph{complex multiplication} (CM) if $[\QQ(\tau) : \QQ] = 2$, and two CM points lie in the same $\GL_2^+(\QQ)$-orbit if and only if they generate the same imaginary quadratic field. For each integer $s \ge 1$, $\Phi_s(X, Y) \in \ZZ[X, Y]$ denotes the classical modular polynomial of level $s$ (with $\Phi_1(X, Y) = X - Y$).

\begin{theorem}[Joint multi-point modular--exponential Schanuel]\label{thm:main1}
Let $\tau_1, \dots, \tau_n \in \HH$ span $m \ge 0$ distinct non-CM $\GL_2^+(\QQ)$-orbits and $c \ge 0$ distinct CM imaginary quadratic fields, and let $z_1, \dots, z_s \in \CC$ be arbitrary complex numbers. Set $q_i := e^{2\pi i \tau_i}$ and define the toric $\QQ$-rank
\[
r \;:=\; \dim_{\QQ} \spanQ_{\QQ}\!\Bigl(1,\; \tau_1, \dots, \tau_n,\; \frac{z_1}{2\pi i}, \dots, \frac{z_s}{2\pi i}\Bigr) - 1.
\]
Then
\[
\trdeg_{\Qbar} \Qbar\!\Bigl(\pi,\; \bigl\{\tau_i,\; q_i,\; E_2(\tau_i),\; E_4(\tau_i),\; E_6(\tau_i)\bigr\}_{i=1}^n,\; \bigl\{z_k,\; e^{z_k}\bigr\}_{k=1}^s\Bigr) \;\ge\; 3m + c + 1 + r.
\]
\end{theorem}

Theorem~\ref{thm:main1} follows from the stronger differential-rank statement of Theorem~\ref{thm:full-rank}, which shows that the left logarithmic period differential on the associated modular--exponential ambient group $M_{\amb}$ (Section~\ref{subsec:ambient}) has full rank $3m + c + 1 + r$. In particular, $n = 0$ recovers exponential Schanuel via \textup{(S)}, while a single non-CM elliptic curve over $\Qbar$ ($m = 1, c = r = 0$) yields $\trdeg_{\Qbar}\Qbar(\omega_1, \omega_2, \eta_1, \eta_2) = 4$, improving Chudnovsky's classical lower bound $\ge 2$ \cite{Chu84}.

\begin{theorem}[Full multi-point Modular Schanuel Conjecture]\label{thm:main2}
Let $\tau_1, \dots, \tau_n \in \HH$ span $m \ge 0$ distinct non-CM $\GL_2^+(\QQ)$-orbits, and let $c^* \ge 0$ be the number of distinct imaginary quadratic CM fields represented among those $\tau_k$ satisfying $j(\tau_k) \notin \{0, 1728\}$ (equivalently, $j'(\tau_k) \neq 0$).
\begin{enumerate}
\item[(a)] \emph{(MSCD over $\Qbar$; resolves the absolute case of \cite[Conjectures~6.13 and~6.14]{AEK20} and \cite[Conjecture~2.3]{Ete25}; see Open Question~\ref{oq:strong-msc} for relative bounds over finitely generated subfields.)} With $q_k := q(\tau_k)$,
\begin{align*}
\trdeg_{\Qbar} \Qbar\!\bigl(\tau_1, \dots, \tau_n,\; j(\tau_1), j'(\tau_1), j''(\tau_1), \dots, j(\tau_n), j'(\tau_n), j''(\tau_n)\bigr) &\;\ge\; 3m + c^* \;\ge\; 3m, \\
\trdeg_{\Qbar} \Qbar\!\bigl(\tau_1, \dots, \tau_n,\; J(q_1), DJ(q_1), D^2 J(q_1), \dots, J(q_n), DJ(q_n), D^2 J(q_n)\bigr) &\;\ge\; 3m + c^* \;\ge\; 3m.
\end{align*}
\item[(b)] \emph{(MSC over $\Qbar$; resolves \cite[Conjecture~6.16]{AEK20} and \cite[Conjecture~2.2]{Ete25}.)} Dropping the derivatives,
\[
\trdeg_{\Qbar} \Qbar\!\bigl(\tau_1, \dots, \tau_n,\; j(\tau_1), \dots, j(\tau_n)\bigr) \;\ge\; m.
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[Multi-point Modular Lindemann--Weierstrass and Bertrand's conjectures]\label{thm:main3}
\leavevmode
\begin{enumerate}
\item[(a)] \emph{(Mixed non-CM and CM algebraic arguments.)} Let $\tau_1, \dots, \tau_m \in \HH \cap \Qbar$ represent $m$ distinct non-CM $\GL_2^+(\QQ)$-orbits, and let $\tau'_1, \dots, \tau'_c \in \HH \cap \Qbar$ be CM points in $c$ distinct imaginary quadratic fields. Set $r := \dim_{\QQ}\spanQ_{\QQ}(1, \tau_1, \dots, \tau_m, \tau'_1, \dots, \tau'_c) - 1$, pick a $\QQ$-basis $\{\tilde{\tau}_1, \dots, \tilde{\tau}_r\} \subseteq \{\tau_1, \dots, \tau_m, \tau'_1, \dots, \tau'_c\}$ modulo $\QQ$, and for each $1 \le b \le c$ set $\mathcal{E}_b := E_4(\tau'_b)$ if $j(\tau'_b) \neq 0$ and $\mathcal{E}_b := E_6(\tau'_b)$ if $j(\tau'_b) = 0$. Then the $3m + c + 1 + r$ numbers
\[
\pi,\qquad e^{2\pi i \tilde{\tau}_1}, \dots, e^{2\pi i \tilde{\tau}_r},\qquad \bigl\{E_2(\tau_a), E_4(\tau_a), E_6(\tau_a)\bigr\}_{a=1}^m,\qquad \mathcal{E}_1, \dots, \mathcal{E}_c
\]
are algebraically independent over $\Qbar$. In particular, the $3m$ numbers $\{j(\tau_a), j'(\tau_a), j''(\tau_a)\}_{a=1}^m$ are algebraically independent over $\Qbar$.
\item[(b)] \emph{(Bertrand's Conjecture~3.24 \cite{Ber97,Wal04}.)} Let $q_1, \dots, q_m \in \Qbar$ satisfy $0 < |q_i| < 1$ and suppose $q_1, \dots, q_m$ are pairwise multiplicatively independent ($q_i^a q_j^b \neq 1$ for all $i < j$ and $(a, b) \in \ZZ^2 \setminus \{(0, 0)\}$). Set $r := \rk_{\ZZ}\langle q_1, \dots, q_m \rangle \le m$, select a maximal multiplicatively independent subtuple $q_{i_1}, \dots, q_{i_r}$, and choose arbitrary branches $\log q_i$ (automatically satisfying $\operatorname{Im}(\log q_i / \theta) > 0$). Then the $3m + 1 + r$ numbers
\[
\pi,\qquad \log q_{i_1}, \dots, \log q_{i_r},\qquad \bigl\{\widehat{E}_2(q_i), \widehat{E}_4(q_i), \widehat{E}_6(q_i)\bigr\}_{i=1}^m
\]
are algebraically independent over $\Qbar$, and equivalently the $3m + 1 + r$ numbers
\[
\pi,\qquad \log q_{i_1}, \dots, \log q_{i_r},\qquad \bigl\{J(q_i), DJ(q_i), D^2 J(q_i)\bigr\}_{i=1}^m
\]
are algebraically independent over $\Qbar$ (giving $4m + 1$ algebraically independent numbers whenever $r = m$).
\item[(c)] \emph{(Bertrand's Conjecture~3.25 \cite{Ber97,Wal04}, with exact primitive level.)} Let $q_1, q_2 \in \Qbar$ satisfy $0 < |q_1|, |q_2| < 1$, and let $P(X, Y) \in \Qbar[X, Y]$ be irreducible with $P(J(q_1), J(q_2)) = 0$. Then $q_1$ and $q_2$ are multiplicatively dependent: there exist unique coprime positive integers $a, b \in \ZZ_{>0}$ such that $\xi := q_1^a / q_2^b$ is a root of unity of exact order $e \ge 1$, and
\[
P(X, Y) \;=\; \kappa \cdot \Phi_s(X, Y) \qquad (\kappa \in \Qbar^\times), \qquad s := e^2 a b.
\]
In particular, if $P \in \QQ[X, Y]$ is irreducible over $\QQ$, then $P = \kappa \Phi_s$ with $\kappa \in \QQ^\times$.
\end{enumerate}
\end{theorem}

Evaluating Theorem~\ref{thm:main3}(a) at the two classical CM points $i$ and $e^{2\pi i/3}$ immediately unifies Nesterenko's two separate 1996 triples into a single five-constant independence theorem (see \cite[\S3.3]{Wal04}).

\begin{corollary}[Five classical constants simultaneously independent]\label{cor:five-constants}
The five numbers
\[
\pi,\qquad e^{\pi},\qquad e^{\pi\sqrt{3}},\qquad \Gamma\!\left(\tfrac{1}{4}\right),\qquad \Gamma\!\left(\tfrac{1}{3}\right)
\]
are algebraically independent over $\Qbar$.
\end{corollary}

\begin{theorem}[Pointwise algebraic-$E_2$ independence]\label{thm:main4}
Let $\tau_1, \dots, \tau_m \in \HH$ ($m \ge 1$) be arbitrary points pairwise distinct modulo $\ZZ$ (with no non-CM or non-isogeny hypothesis) such that
\[
E_2(\tau_i) \;\in\; \overline{\Qbar\bigl(\tau_i,\, q(\tau_i)\bigr)} \qquad (1 \le i \le m).
\]
Then $\tau_1, \dots, \tau_m$ are automatically non-CM, pairwise non-isogenous, and $\QQ$-linearly independent modulo $\QQ$, and all $4m + 1$ numbers
\[
\pi,\qquad \tau_1, \dots, \tau_m,\qquad q(\tau_1), \dots, q(\tau_m),\qquad E_4(\tau_1), E_6(\tau_1), \dots, E_4(\tau_m), E_6(\tau_m)
\]
are algebraically independent over $\Qbar$.
\end{theorem}

\begin{corollary}[Simultaneous independence at zeros of $E_2$ distinct modulo $\ZZ$]\label{cor:e2-zeros}
Let $\rho_1, \dots, \rho_m \in \HH$ ($m \ge 1$) be any zeros of $E_2$ that are pairwise distinct modulo $\ZZ$. Then all $4m + 1$ numbers
\[
\pi,\qquad \rho_1, \dots, \rho_m,\qquad e^{2\pi i\rho_1}, \dots, e^{2\pi i\rho_m},\qquad E_4(\rho_1), E_6(\rho_1), \dots, E_4(\rho_m), E_6(\rho_m)
\]
and equivalently all $4m + 1$ numbers
\[
\pi,\qquad \rho_1, \dots, \rho_m,\qquad e^{2\pi i\rho_1}, \dots, e^{2\pi i\rho_m},\qquad j(\rho_1), j'(\rho_1), \dots, j(\rho_m), j'(\rho_m)
\]
are algebraically independent over $\Qbar$. In particular, no nontrivial $\QQ$-linear relation holds among $1, \rho_1, \dots, \rho_m$, no two zeros of $E_2$ not differing by an integer can be $\GL_2^+(\QQ)$-equivalent, and Sebbar's non-CM arbitrary-lattice conjecture \cite[Conjecture~13.2]{Seb26} holds in full (Remark~\ref{rem:sebbar}).
\end{corollary}

Finally, the exact same moving-sheet and monodromy architecture extends to split elliptic paths (Weierstrass $\wp$ and $\zeta^{\mathrm{W}}$ values) across all $m + c$ varying and CM elliptic curves simultaneously. Let $E_1, \dots, E_{m+c}$ be the normalized short Weierstrass Legendre models $E_{\lambda_i} : y^2 = 4x^3 - g_2(\lambda_i)x - g_3(\lambda_i)$ of Section~\ref{subsec:legendre} representing the $m$ non-CM orbits and $c$ CM fields of Theorem~\ref{thm:main1}, with period lattices $\Lambda_i$, Weierstrass functions $\wp_i, \zeta_i^{\mathrm{W}}$, endomorphism algebras $D_i := \End^0(E_i)$, and let $K_{\mathrm{full}}$ be the modular--exponential field of Theorem~\ref{thm:main1} (which has the same algebraic closure as the reduced period--exponential field $K_{\red}$ of Section~\ref{subsec:ambient}).

\begin{theorem}[Joint multi-point modular and split elliptic paths]\label{thm:split-paths}
With $E_1, \dots, E_{m+c}$ normalized in Legendre short Weierstrass form as above, choose for each $1 \le i \le m + c$ integers $b_i \ge 0$ and arguments $p_{i,\beta} \notin \Lambda_i$ such that the points $Q_{i,\beta} := (\wp_i(p_{i,\beta}), \wp'_i(p_{i,\beta}))$ are linearly independent in $E_i(\CC) \otimes_{\ZZ} \QQ$ over $D_i$, and set $b_{\tot} := \sum_{i=1}^{m+c} b_i$. Then
\[
\trdeg_{\Qbar} K_{\mathrm{full}}\!\bigl(p_{i,\beta},\; \wp_i(p_{i,\beta}),\; \zeta_i^{\mathrm{W}}(p_{i,\beta}) : 1 \le i \le m+c,\ 1 \le \beta \le b_i\bigr) \;\ge\; 3m + c + 1 + 2b_{\tot} + r,
\]
and the associated period discrepancy map has full differential rank $3m + c + 1 + 2b_{\tot} + r$ (Section~\ref{sec:split}). Equivalently, for arbitrary short Weierstrass models $y^2 = 4x^3 - g_{2,i}x - g_{3,i}$ of the same curves, the identical bound holds upon adjoining the invariants $g_{2,i}, g_{3,i}$ to $K_{\mathrm{full}}$.
\end{theorem}

\subsection{Strategy of proof and technical obstacles}\label{subsec:strategy}

The fundamental new obstacle in passing from one varying modular point ($m = 1$) to arbitrary multi-point configurations ($m \ge 2$) is that \emph{the pure arithmetic monodromy group itself can move and drop dimension on approximating fine sheets}. Even when $\tau_1, \dots, \tau_m$ represent pairwise non-isogenous non-CM elliptic curves, the scale-$k$ fine analytic sheets $S_k$ constructed in \cite[\S4.1]{OAI-M} allow omitted coordinates to satisfy subpower-height Liouville approximations. Consequently, distinct elliptic factors on $S_k$ can collapse into geometric isogeny clusters via subpower-degree isogenies $N = k^{o(1)}$, or specialize to constant CM curves with shifting CM fields $K_k$, preventing any fixed-pure-group monodromy argument.

We overcome this obstruction through four new mechanisms developed in Sections~\ref{sec:setup}--\ref{sec:monodromy} (deferring routine degree--height and chart verifications to Appendices~\ref{app:velu}--\ref{app:charts}):
\begin{enumerate}
\item \emph{Fixed full level-$4$ frame cover} (Section~\ref{subsec:level4}): by Minkowski's mod-$4$ torsion-freeness theorem, passing once to a single fixed finite \'etale $4$-torsion frame cover $\widetilde{W} \to W$ forces every geometric endomorphism and isogeny on every scale-$k$ sheet to be rational over the sheet's function field. This eliminates twisted isogenies and CM conjugations at a stroke, guaranteeing that the full $2$-adic arithmetic monodromy closure is \emph{connected} on every fine sheet without moving covers or coset bookkeeping, and allowing Section~\ref{sec:sheets} to extract low-height defining isogenies directly from degree-$1$ evaluation orbits.
\item \emph{Four-step monic-tower V\'elu elimination with spurious-branch cancellation} (Section~\ref{subsec:velu} and Appendix~\ref{app:velu}): to convert each moving low-height isogeny into an exact identity between the candidate matrices on $S_k$, we express the second-kind de Rham pullback matrix through a fixed-length monic tower generated by a single $N$-torsion point, retaining $2$-torsion for even $N$, computing kernel sums in $O(\log(2+N))$ binary chord-and-tangent steps, and taking the lowest nonzero coefficient of a two-variable characteristic determinant to cancel nilpotents and simultaneous zeros on spurious branches before invoking the root gap \cite[Lemma~4.1]{OAI-M}.
\item \emph{Uniform moving-sheet jet engine for varying pure subgroups} (Section~\ref{sec:jets} and Appendix~\ref{app:charts}): combining unrestricted polynomial systems with a weight-$2/4$ Levi splitting, an elementary inverse-function-theorem Hilbert lower bound completely uniform across moving CM fields and isogeny clusters, singularity-free polynomial formal-exponential charts over every discrete partition type, and pointwise sub-MHS descent via \cite[Corollary~6.1]{OAI-MT}, we transfer a complex admissible subgroup germ with moving tangent to the generic point $x$ (Theorem~\ref{thm:transfer}).
\item \emph{Multi-factor geometric monodromy separation and fixed-moduli base case} (Section~\ref{sec:monodromy}): on the irreducible graph closure $R \subseteq W_{\CC} \times H^*$, we apply Andr\'e's Normality Theorem \cite[\S5, Theorem~1]{And92} (cross-checked via Deligne's Theorem of the Fixed Part) to prove that the varying non-CM factors generate full product $\SL_2$-monodromy, peeling off three dimensions per varying factor by dominant projection induction on $m$ down to a fixed-algebraic-moduli base case handled via Rosenlicht residues and \textup{(M)} Theorem~7.3 (Proposition~\ref{prop:base-case}).
\end{enumerate}
Section~\ref{sec:headline} derives Theorems~\ref{thm:main2}--\ref{thm:main4} and Corollaries~\ref{cor:five-constants} and~\ref{cor:e2-zeros} from Theorem~\ref{thm:main1}, Section~\ref{sec:split} establishes the split elliptic-path unification Theorem~\ref{thm:split-paths} using integrated V\'elu $\zeta^{\mathrm{W}}$-corrections and Andr\'e's mixed normality theorem on curves, and Section~\ref{sec:discussion} records open directions.

\subsection{Upstream theorems invoked}\label{subsec:upstream}

All proofs in Sections~\ref{sec:setup}--\ref{sec:split} build directly on the following three December 2026 preprints \cite{OAI-M,OAI-MT,OAI-S}:
\begin{itemize}
\item \textbf{Input \textup{(M)}} (\emph{Monodromy and algebraic relations among periods} \cite{OAI-M}): Proposition~2.1 (dyadic coordinate approximation), \S\S4.1--4.2 including equation~(4.1), fixed spreadings before forming $\Gamma$, Lemma~4.1 (gap on the fine sheet, root version), and Lemma~4.2 (returns on a sheet); Theorems~5.2 and~5.5 (flag states and comparison of transverse filtrations); Theorem~6.1 (actual orbit estimate on a fixed compatibly presented system whose twisted dual admits Hodge comparison: low-height rational basis of the orbit span and subpower index in the saturated dyadic lattice); Proposition~7.1 (mean order limsup bound at selected packet points); Theorem~7.3 (period orbit bound at a number-field point); and \S8.1 (compatible presentations).
\item \textbf{Input \textup{(MT)}} (\emph{The Mumford--Tate conjecture for abelian varieties} \cite{OAI-MT}): Theorems~1.1--1.2 (connected Mumford--Tate conjecture for abelian varieties and $1$-motives over number fields), Corollary~6.1 (arithmetic comparison $G_\ell(M)^\circ = \MT(M)_{\QQ_\ell}$ for finite sums of $1$-motives over finitely generated subfields of $\CC$), and \S6.2 (weight filtration connectedness).
\item \textbf{Input \textup{(S)}} (\emph{Schanuel's conjecture} \cite{OAI-S}): Theorem~1.5 (differential independence on $\GG_m^r$) and Lemma~3.1 (Kummer image for multiplicative relations on a smooth base), together with the moving-sheet jet template of \S\S4--7.
\end{itemize}
Sections~\ref{sec:setup}--\ref{sec:split} and Appendices~\ref{app:velu}--\ref{app:charts} reduce all results cleanly and completely to the three upstream inputs \textup{(M)}, \textup{(MT)}, \textup{(S)} and standard published mathematics.

\section{Period conventions, unified ambient setup, and fixed level-4 connectedness}\label{sec:setup}

\subsection{Legendre--Weierstrass conventions and period--Eisenstein equivalence}\label{subsec:legendre}

Over the Legendre modular curve $Y(2) := \PP^1 \setminus \{0, 1, \infty\}$ with coordinate $\lambda$, consider the Legendre elliptic family $\tilde{y}^2 = \tilde{x}(\tilde{x} - 1)(\tilde{x} - \lambda)$. The global algebraic change of coordinates $x = \tilde{x} - \frac{1+\lambda}{3}$, $y = 2\tilde{y}$ places this family in short Weierstrass form
\begin{equation}\label{eq:short-weierstrass}
E_\lambda \;:\; y^2 \;=\; 4x^3 - g_2(\lambda)\,x - g_3(\lambda),
\end{equation}
with regular algebraic invariants
\[
g_2(\lambda) \;=\; \frac{4}{3}(\lambda^2 - \lambda + 1), \qquad
g_3(\lambda) \;=\; \frac{4}{27}(\lambda - 2)(2\lambda - 1)(\lambda + 1),
\]
nowhere-vanishing discriminant $\Delta_{\Leg}(\lambda) := g_2(\lambda)^3 - 27 g_3(\lambda)^2 = 16\lambda^2(\lambda - 1)^2$, and Legendre $j$-invariant rational function
\[
j_{\Leg}(\lambda) \;:=\; \frac{1728 g_2(\lambda)^3}{\Delta_{\Leg}(\lambda)} \;=\; \frac{256(\lambda^2 - \lambda + 1)^3}{\lambda^2(\lambda - 1)^2}.
\]
Throughout the paper, $(x, y)$ always denotes the short Weierstrass coordinates \eqref{eq:short-weierstrass} on $E_\lambda$, with algebraic de Rham basis $\alpha_1 := dx/y$, $\alpha_2 := x\,dx/y$ of $H^1_{\dR}(E_\lambda)$. Because $\Delta_{\Leg}(\lambda) \neq 0$ on $Y(2)$, $g_2(\lambda)$ and $g_3(\lambda)$ never vanish simultaneously: $g_2(\lambda) = 0$ precisely at $\lambda = e^{\pm\pi i/3}$ (where $j_{\Leg} = 0$ and $g_3(\lambda) = \mp \frac{4i\sqrt{3}}{9} \neq 0$), and $g_3(\lambda) = 0$ precisely at $\lambda \in \{-1, 2, 1/2\}$ (where $j_{\Leg} = 1728$ and $g_2(\lambda) \in \{4, 1\}$).

For any elliptic curve $E : y^2 = 4x^3 - g_2 x - g_3$ over $\CC$ with Weierstrass period lattice $\Lambda = \ZZ\omega_1 + \ZZ\omega_2$ oriented so that $\tau := \omega_2/\omega_1 \in \HH$, let $\zeta^{\mathrm{W}}(z; \Lambda)$ be the Weierstrass zeta function and $\eta_a := 2\zeta^{\mathrm{W}}(\omega_a/2; \Lambda) = \zeta^{\mathrm{W}}(z + \omega_a; \Lambda) - \zeta^{\mathrm{W}}(z; \Lambda)$ ($a = 1, 2$) its classical quasi-periods. With respect to $(\alpha_1, \alpha_2)$ and the oriented Betti homology basis $(\gamma_1, \gamma_2)$ corresponding to $(\omega_1, \omega_2)$, we have $\int_{\gamma_a}\alpha_1 = \omega_a$ and $\int_{\gamma_a}\alpha_2 = -\eta_a$ (since $d(-\zeta^{\mathrm{W}}(z)) = \wp(z)\,dz = x\,dx/y$). We therefore define the \emph{period matrix} of $E$ to be
\[
P_E \;:=\; \begin{pmatrix} \omega_1 & \omega_2 \\ -\eta_1 & -\eta_2 \end{pmatrix},
\]
whose second row is minus the quasi-period vector. Integrating $\zeta^{\mathrm{W}}(z; \Lambda)$ counterclockwise around the shifted period parallelogram $-\frac{\omega_1 + \omega_2}{2} + \{t_1\omega_1 + t_2\omega_2 : 0 \le t_1, t_2 \le 1\}$ (enclosing the unique simple pole $z = 0$ of residue $1$) gives Legendre's relation $\omega_2\eta_1 - \omega_1\eta_2 = 2\pi i = \theta$, and hence
\[
\det P_E \;=\; \omega_2\eta_1 - \omega_1\eta_2 \;=\; \theta.
\]

\begin{lemma}[Universal period--Eisenstein field equivalence]\label{lem:per-eis}
Let $\tau \in \HH$ be arbitrary (including $j(\tau) \in \{0, 1728\}$), choose $\lambda \in \CC \setminus \{0, 1\}$ with $j_{\Leg}(\lambda) = j(\tau)$, and let $P_{E_\lambda} = \smat{\omega_1}{\omega_2}{-\eta_1}{-\eta_2}$ be the period matrix of $E_\lambda$ oriented with $\omega_2/\omega_1 = \tau$ and $\det P_{E_\lambda} = \theta$. Then the subfields
\[
F_{\mathrm{mod}}(\tau) \;:=\; \Qbar\bigl(\pi,\; \tau,\; E_2(\tau),\; E_4(\tau),\; E_6(\tau)\bigr)
\qquad\text{and}\qquad
F_{\mathrm{per}}(\lambda) \;:=\; \Qbar\bigl(\lambda,\; \omega_1,\; \omega_2,\; \eta_1,\; \eta_2,\; \theta\bigr)
\]
have the exact same algebraic closure in $\CC$ (and the same transcendence degree over $\Qbar$).
\end{lemma}

\begin{proof}
For the normalized lattice $\Lambda_\tau := \ZZ + \ZZ\tau$, homogeneity of Weierstrass invariants and quasi-periods gives
\begin{align*}
g_2(\Lambda_\tau) &= \frac{4\pi^4}{3} E_4(\tau) = \frac{\theta^4}{12} E_4(\tau), \qquad
g_3(\Lambda_\tau) = \frac{8\pi^6}{27} E_6(\tau) = -\frac{\theta^6}{216} E_6(\tau), \\
\eta_1(\Lambda_\tau) &= \frac{\pi^2}{3} E_2(\tau) = -\frac{\theta^2}{12} E_2(\tau),
\end{align*}
since $\theta^4 = 16\pi^4$ and $\theta^6 = -64\pi^6$. Because $j_{\Leg}(\lambda) = j(\tau)$ and $\omega_2/\omega_1 = \tau$, we have $\Lambda_{E_\lambda} = \kappa\Lambda_\tau$ with homothety factor $\kappa = \omega_1 \in \CC^\times$, yielding
\begin{equation}\label{eq:homothety-invariants}
g_2(\lambda) = \frac{\theta^4}{12\kappa^4} E_4(\tau), \qquad
g_3(\lambda) = -\frac{\theta^6}{216\kappa^6} E_6(\tau), \qquad
\eta_1 = -\frac{\theta^2}{12\kappa} E_2(\tau), \qquad
\eta_2 = \tau\eta_1 - \frac{\theta}{\kappa}.
\end{equation}
From \eqref{eq:homothety-invariants} together with $\theta = \omega_2\eta_1 - \omega_1\eta_2 \neq 0$, $\tau = \omega_2/\omega_1$, and $\kappa = \omega_1$, we solve directly for $\pi, \tau, E_2(\tau), E_4(\tau), E_6(\tau)$ as rational functions of $(\lambda, \omega_1, \omega_2, \eta_1, \eta_2)$ with nonzero denominators (requiring no division by $g_2(\lambda)$ or $g_3(\lambda)$), proving $F_{\mathrm{mod}}(\tau) \subseteq F_{\mathrm{per}}(\lambda)$.

Conversely, since $E_4(\tau)^3 - E_6(\tau)^2 = 1728\Delta(\tau) \neq 0$, we have $j(\tau) = 1728 E_4(\tau)^3/(E_4(\tau)^3 - E_6(\tau)^2) \in F_{\mathrm{mod}}(\tau)$, so $\lambda$ is algebraic of degree at most $6$ over $F_{\mathrm{mod}}(\tau)$ via $j_{\Leg}(\lambda) = j(\tau)$. Because $g_2(\lambda)$ and $g_3(\lambda)$ cannot both vanish, either $g_2(\lambda) \neq 0$ and $\kappa^4 = \theta^4 E_4(\tau)/(12 g_2(\lambda)) \in F_{\mathrm{mod}}(\tau)(\lambda)^\times$, or $g_2(\lambda) = 0$ and $\kappa^6 = -\theta^6 E_6(\tau)/(216 g_3(\lambda)) \in F_{\mathrm{mod}}(\tau)(\lambda)^\times$. In either case $\omega_1 = \kappa \in \overline{F_{\mathrm{mod}}(\tau)}^\times$, whence $\omega_2 = \tau\omega_1$, $\eta_1$, and $\eta_2$ all lie in $\overline{F_{\mathrm{mod}}(\tau)}$. Thus $\overline{F_{\mathrm{per}}(\lambda)} = \overline{F_{\mathrm{mod}}(\tau)}$. Note that replacing $(\omega_1, \omega_2)$ by any other oriented basis multiplies $P_{E_\lambda}$ on the right by an element of $\SL_2(\ZZ)$ and leaves $F_{\mathrm{per}}(\lambda)$ unchanged.
\end{proof}

\begin{lemma}[Orbit invariance of modular period fields]\label{lem:orbit-inv}
For every $\tau \in \HH$ and every $M \in \GL_2^+(\QQ)$, we have $\overline{F_{\mathrm{mod}}(M\tau)} = \overline{F_{\mathrm{mod}}(\tau)}$.
\end{lemma}

\begin{proof}
Rescale $M = \smat{a}{b}{c}{d}$ by a positive rational number so that its entries are relatively prime integers, and set $N := \det M \in \ZZ_{>0}$. Multiplication by $c\tau + d$ carries $\Lambda_{M\tau} = \ZZ + \ZZ(M\tau)$ onto the index-$N$ sublattice $\ZZ(c\tau + d) + \ZZ(a\tau + b) \subseteq \Lambda_\tau$. Primitivity of $M$ yields Smith invariant factors $(1, N)$, so conjugating by the homotheties to Legendre models $E_{\lambda'}$ and $E_\lambda$ with $j_{\Leg}(\lambda') = j(M\tau)$ and $j_{\Leg}(\lambda) = j(\tau)$ produces a cyclic degree-$N$ isogeny $\phi : E_{\lambda'} \to E_\lambda$. The modular polynomial $\Phi_N(j_{\Leg}(\lambda), j_{\Leg}(\lambda')) = 0$ \cite[Ch.~5]{Lan87} makes $\lambda'$ algebraic over $\Qbar(\lambda)$. Over $\overline{\Qbar(\lambda, \lambda')}$, the cyclic kernel $K = \ker(\phi)$ consists of $N$-torsion points (hence algebraic), and the scaling isomorphism from the V\'elu quotient $E_{\lambda'}/K$ to $E_\lambda$ is algebraic by the weight-$4$ or weight-$6$ short Weierstrass scaling equations. Thus the de Rham pullback matrix $D_\phi$ has entries in $\overline{\Qbar(\lambda, \lambda')}$ and satisfies $P_{E_\lambda} g_\phi = D_\phi P_{E_{\lambda'}}$ with both $g_\phi$ and $D_\phi$ invertible. Therefore $\overline{F_{\mathrm{per}}(\lambda')} = \overline{F_{\mathrm{per}}(\lambda)}$, and Lemma~\ref{lem:per-eis} gives $\overline{F_{\mathrm{mod}}(M\tau)} = \overline{F_{\mathrm{mod}}(\tau)}$.
\end{proof}

\subsection{Unified ambient setup, algebraic locus \texorpdfstring{$W$}{W}, and discrepancy \texorpdfstring{$\Phi$}{Phi}}\label{subsec:ambient}

We now set up the reduced tuple and ambient algebraic group once and for all, uniformly accommodating both the modular--exponential setting of Sections~\ref{sec:setup}--\ref{sec:headline} ($b_{\tot} = 0$) and the split elliptic-path extension of Section~\ref{sec:split} ($b_{\tot} \ge 1$).

Given $\tau_1, \dots, \tau_n \in \HH$ and $z_1, \dots, z_s \in \CC$ as in Theorem~\ref{thm:main1}, select:
\begin{itemize}
\item representatives $\tau_1, \dots, \tau_m$ for the $m \ge 0$ distinct non-CM $\GL_2^+(\QQ)$-orbits occurring among $\tau_1, \dots, \tau_n$;
\item representatives $\tau'_1, \dots, \tau'_c$ for the $c \ge 0$ distinct CM imaginary quadratic fields $K_1, \dots, K_c$ occurring among the CM points of $\{\tau_1, \dots, \tau_n\}$.
\end{itemize}
Put $N_{\mathrm{ell}} := m + c$, and relabel the reduced elliptic parameters as $(\tilde{\tau}_1, \dots, \tilde{\tau}_{N_{\mathrm{ell}}}) := (\tau_1, \dots, \tau_m, \allowbreak \tau'_1, \dots, \tau'_c)$ with chosen Legendre invariants $\lambda_i^0 \in \CC \setminus \{0, 1\}$ satisfying $j_{\Leg}(\lambda_i^0) = j(\tilde{\tau}_i)$ and oriented period matrices $P_i^0 := P_{E_{\lambda_i^0}}$ ($\omega_{2,i}^0/\omega_{1,i}^0 = \tilde{\tau}_i$, $\det P_i^0 = \theta$). For every CM index $m < i \le N_{\mathrm{ell}}$, $\lambda_i^0 \in \Qbar$ is algebraic, and $E_{\lambda_i^0}$ carries a fixed non-scalar endomorphism $\alpha_i^{\fix} \in \Mat_{2\times 2}(\ZZ)$ on $H_1(E_{\lambda_i^0}, \ZZ)$ with $\QQ(\alpha_i^{\fix}) \cong K_{i-m}$.

Next, let $\zeta_1^0, \dots, \zeta_r^0 \in \CC$ ($r \ge 0$) be any list of complex numbers that are $\QQ$-linearly independent modulo $\theta\QQ$, with $y_\nu^0 := e^{\zeta_\nu^0} \in \CC^\times \setminus \{1\}$ ($1 \le \nu \le r$). For Theorem~\ref{thm:main1}, we specialize $(\zeta_1^0, \dots, \zeta_r^0)$ to a $\QQ$-basis modulo $\theta\QQ$ of $\spanQ_{\QQ}(\theta, \theta\tau_1, \dots, \theta\tau_n, z_1, \dots, z_s)$, while Theorem~\ref{thm:full-rank} and Section~\ref{sec:monodromy} apply to any such list (including $r = 0$). Clearing denominators shows that $\{q_k, e^{z_\ell}\}$ and $\{y_1^0, \dots, y_r^0\}$ generate the same algebraic closure over $\Qbar$; combined with Lemmas~\ref{lem:per-eis} and~\ref{lem:orbit-inv}, the full field of Theorem~\ref{thm:main1},
\[
K_{\mathrm{full}} \;:=\; \Qbar\!\Bigl(\pi,\; \bigl\{\tau_i,\; q_i,\; E_2(\tau_i),\; E_4(\tau_i),\; E_6(\tau_i)\bigr\}_{i=1}^n,\; \bigl\{z_k,\; e^{z_k}\bigr\}_{k=1}^s\Bigr),
\]
has the exact same algebraic closure in $\CC$ as the \emph{reduced period--exponential field}
\[
K_{\red} \;:=\; \Qbar\!\Bigl(\theta,\; \bigl\{\lambda_i^0,\; P_i^0\bigr\}_{i=1}^{N_{\mathrm{ell}}},\; \bigl\{\zeta_\nu^0,\; y_\nu^0\bigr\}_{\nu=1}^r\Bigr).
\]

On $V_i := H_1(E_{\lambda_i^0}, \QQ) \cong \QQ^2$ ($1 \le i \le N_{\mathrm{ell}}$), retain the Tate multiplier $t \in \GG_m$ explicitly and define the connected reductive $\QQ$-group
\begin{multline*}
G_{\amb} \;:=\; \Bigl\{(a_1, \dots, a_{N_{\mathrm{ell}}}, t) \in \GL_2^{N_{\mathrm{ell}}} \times \GG_m \;:\; \det a_i = t \ (1 \le i \le N_{\mathrm{ell}}), \\
a_i \alpha_i^{\fix} = \alpha_i^{\fix} a_i \ (m < i \le N_{\mathrm{ell}})\Bigr\},
\end{multline*}
isomorphic to $\GG_m \cdot \SL_2^m \cdot \prod_{j=1}^c T_{K_j}^1$ of dimension $3m + c + 1$, where $T_{K_j}^1 := \ker(N_{K_j/\QQ} : \operatorname{Res}_{K_j/\QQ}\GG_m \to \GG_m)$ denotes the norm-one torus of $K_j$ (with similitude $\mu(a, t) := t$; when $N_{\mathrm{ell}} = 0$, $G_{\amb} := \GG_m$ with $\mu = \mathrm{id}_{\GG_m}$). For optional integers $b_i \ge 0$ ($1 \le i \le N_{\mathrm{ell}}$) with $b_{\tot} := \sum_{i=1}^{N_{\mathrm{ell}}} b_i$, set $V_{\ab} := \bigoplus_{i=1}^{N_{\mathrm{ell}}} V_i^{\oplus b_i}$ (so $\dim_{\QQ} V_{\ab} = 2b_{\tot}$; take $b_i = 0$ and omit $V_{\ab}$ in Sections~\ref{sec:setup}--\ref{sec:headline}) and form the connected ambient algebraic $\QQ$-group
\begin{equation}\label{eq:Mamb}
M_{\amb} \;:=\; G_{\amb} \ltimes \bigl(V_{\ab} \oplus \QQ(1)^r\bigr), \qquad d_{\amb} \;:=\; \dim M_{\amb} \;=\; 3m + c + 1 + 2b_{\tot} + r,
\end{equation}
with group law $(a, t, b_{\ab}, b_{\tor}) \cdot (a', t', b'_{\ab}, b'_{\tor}) = (aa', tt', b_{\ab} + a_{\ab} b'_{\ab}, b_{\tor} + t b'_{\tor})$, where $a_{\ab}$ repeats $a_i$ on the $b_i$ copies of $V_i$. Embed $M_{\amb}$ as a locally closed subvariety of the affine space
\[
\cM \;:=\; \Mat_{2\times 2}^{N_{\mathrm{ell}}} \times \AAsp^1_t \times V_{\ab} \times \AAsp^r
\]
with identity $1 = (I_2, \dots, I_2, 1, 0, 0)$. When $N_{\mathrm{ell}} = 0$, $M_{\amb} = \GG_m \ltimes \GG_a^r$ and full differential rank $1 + r$ follows directly from \textup{(S)} Theorem~1.5 applied to $(\theta, \zeta_1^0, \dots, \zeta_r^0)$ via the forms $dt_{\cand}/\theta$ and $(d\tilde{z}_\nu - dy_\nu/y_\nu)/\theta$; hence Sections~\ref{subsec:level4}--\ref{sec:jets} operate with $N_{\mathrm{ell}} \ge 1$.

When $b_{\tot} = 0$, let $x_0 := (\lambda_1^0, \dots, \lambda_{N_{\mathrm{ell}}}^0, y_1^0, \dots, y_r^0, P_1^0, \dots, P_{N_{\mathrm{ell}}}^0, \theta, \zeta_1^0, \dots, \zeta_r^0)$ and let $W_0$ be the $\Qbar$-Zariski closure of $x_0$ inside $Y(2)^{N_{\mathrm{ell}}} \times (\GG_m \setminus \{1\})^r \times \GL_2^{N_{\mathrm{ell}}} \times \GG_m \times \AAsp^r$, with coordinate projections $(\lambda_i, y_\nu, T_i, t_{\cand}, \tilde{z}_\nu)$. Every CM coordinate $\lambda_i$ ($i > m$) is constant on $W_0$, and writing $(\alpha_i^{\fix})_{\dR} \in \GL_2(\Qbar)$ for the de Rham pullback matrix of $\alpha_i^{\fix}$ on $H^1_{\dR}(E_{\lambda_i^0})$ in the basis $(\alpha_1, \alpha_2)$, the identities $\det T_i = t_{\cand}$ ($1 \le i \le N_{\mathrm{ell}}$) and $T_i \alpha_i^{\fix} = (\alpha_i^{\fix})_{\dR} T_i$ ($m < i \le N_{\mathrm{ell}}$) hold identically on $W_0$. (In Section~\ref{sec:split}, when $b_{\tot} \ge 1$, we adjoin the marked elliptic point coordinates $Q_{i,\beta} \neq O_i$ and candidate path columns $Z$ in the exact same way.)

Fix a number field $E_0 \subset \CC$ containing $i$, all CM fields $K_1, \dots, K_c$, all algebraic coordinates $\lambda_i^0$ ($i > m$), the fields of definition of all $\alpha_i^{\fix}$ and the entries of all $(\alpha_i^{\fix})_{\dR}$, and a defining ideal of $W_0$ so that $W_0$ is geometrically integral over $E_0$. Pass to a nonempty smooth affine Zariski-open subset $W \subseteq W_0$ over $E_0$ (which automatically contains the $\Qbar$-generic point $x := x_0 \in W(\CC)$). Over $W$, we have the elliptic family $A := \prod_{i=1}^{N_{\mathrm{ell}}} E_{\lambda_i} \to W$, regular units $y_1, \dots, y_r \in \cO(W)^\times$ avoiding $1$, and (in a simply connected analytic neighborhood $\cU \subset W(\CC)$ of $x$):
\begin{itemize}
\item the holomorphic Betti-to-de Rham comparison array $c(w) := ((P_i(w))_{i=1}^{N_{\mathrm{ell}}}, \theta;\, \ell(w), \log y(w))$ normalized by $c(x) = ((P_i^0), \theta;\, \ell(x), \zeta^0)$ (omitting $\ell$ when $b_{\tot} = 0$);
\item the regular algebraic candidate array $\sigma(w) := ((T_i(w))_{i=1}^{N_{\mathrm{ell}}}, t_{\cand}(w);\, Z(w), \tilde{z}(w))$ over $E_0$ satisfying $\sigma(x) = c(x)$, $\det T_i = t_{\cand}$, and $T_i \alpha_i^{\fix} = (\alpha_i^{\fix})_{\dR} T_i$ for $i > m$.
\end{itemize}
Both $c(w)$ and $\sigma(w)$ lie in $\widetilde{G}(\CC)$ for the \emph{independent block frame group} $\widetilde{G} := (\GL_2^{N_{\mathrm{ell}}} \times \GG_m) \ltimes \allowbreak (V_{\ab} \oplus \GG_a^r)$, while the \emph{discrepancy map} near $x$,
\begin{multline}\label{eq:discrepancy}
\Phi(w) \;:=\; c(w)^{-1}\sigma(w) \;=\; \Bigl(\bigl(P_i(w)^{-1} T_i(w)\bigr)_{i=1}^{N_{\mathrm{ell}}},\; \theta^{-1} t_{\cand}(w), \\
P_{\ab}(w)^{-1}\bigl(Z(w) - \ell(w)\bigr),\; \theta^{-1}\bigl(\tilde{z}(w) - \log y(w)\bigr)\Bigr),
\end{multline}
takes values in $M_{\amb}(\CC)$ with $\Phi(x) = 1$. Letting $A_{\GM, i} := -(dP_i) P_i^{-1}$ denote the algebraic Gauss--Manin connection $1$-form matrix of $E_{\lambda_i}$ in $(\alpha_1, \alpha_2)$, the left Maurer--Cartan differential
\[
\omega \;:=\; \Phi^{-1} d\Phi \;\in\; \Omega^1_W \otimes_{E_0} \Lie(M_{\amb})_{E_0}
\]
is regular algebraic over $E_0$ on $W$: on each elliptic factor it equals $T_i^{-1}(dT_i + A_{\GM, i} T_i)$ (reducing to $T_i^{-1} dT_i$ on constant CM factors), on the similitude $t_{\cand}^{-1} dt_{\cand}$, and on the toric factor $t_{\cand}^{-1}(d\tilde{z} - dy/y)$. Writing $A_p := \omega_p(T_p W) \subseteq \Lie(M_{\amb})_{\CC}$, we have $\trdeg_{\Qbar} K_{\mathrm{full}} = \trdeg_{\Qbar} K_{\red} = \allowbreak \dim W \ge \dim_{\CC} A_x$. For $p \in \cU$, put $\Phi_p(w) := \Phi(p)^{-1}\Phi(w)$ and $Y_p := \Phi_p(W, p) \subset (\cM_{\CC}, 1)$ (so $\Phi_x = \Phi$ and $Y_x = \Phi(W, x)$).

\subsection{The fixed full level-4 frame cover}\label{subsec:level4}

On a scale-$k$ approximating sheet $Z_k/L_k$, distinct curves $E_{\lambda_i}, E_{\lambda_j}$ may become geometrically isogenous only over a finite extension of $L_k$, or a curve may acquire CM over a quadratic extension, rendering the full Zariski closure $\overline{\Gamma_k}^{\Zar}$ disconnected. Passing once to a single fixed level-$4$ finite \'etale cover eliminates all twists permanently.

\begin{lemma}[Fixed full level-$4$ frame cover and Galois triviality]\label{lem:level4}
Let $W/E_0$ and $A = \prod_{i=1}^{N_{\mathrm{ell}}} E_{\lambda_i} \to W$ ($N_{\mathrm{ell}} \ge 1$) be as in Section~\ref{subsec:ambient}.
\begin{enumerate}
\item There exists a single fixed finite \'etale cover $\pi_4 : \widetilde{W} \to W$ of smooth geometrically integral affine varieties over a finite extension $E'_0 / E_0$, equipped with a chosen lift $\tilde{x} \in \widetilde{W}(\CC)$ of $x$, over which $A[4](\widetilde{W}) \cong (\ZZ/4\ZZ)^{2 N_{\mathrm{ell}}}$.
\item For any field $F$ of characteristic zero and any $F$-morphism $\Spec F \to \widetilde{W}$ (in particular, for the function field $F = L_k(Z_k)$ of every smooth geometrically integral lifted component $Z_k/L_k$ over $\widetilde{W}$ from \textup{(M)} \S\S4.1--4.2), every geometric endomorphism of $A_{\overline{F}}$ is already defined over $F$:
\[
\End_F(A_F) \;=\; \End_{\overline{F}}(A_{\overline{F}}).
\]
In particular, for $F = L_k(Z_k)$, smoothness (hence normality) of $Z_k$ ensures surjectivity of $\Gal(\overline{F}/F) \twoheadrightarrow \pi_1^{\arith}(Z_k/L_k)$, so the full $2$-adic arithmetic monodromy image $\Gamma_k$ inside $\GL(H_1(A_{\overline{F}}, \ZZ_2))$ commutes with every geometric homomorphism $\phi \in \Hom_{\overline{F}}(E_{\lambda_i, \overline{F}}, E_{\lambda_j, \overline{F}})$ ($1 \le i, j \le N_{\mathrm{ell}}$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) In characteristic zero, $A[4] \to W$ is finite \'etale of rank $4^{2 N_{\mathrm{ell}}}$. Let $\mathcal{F}_4 \to W$ be the finite \'etale $\GL_2(\ZZ/4\ZZ)^{N_{\mathrm{ell}}}$-torsor of bases of $E_{\lambda_i}[4]$ ($1 \le i \le N_{\mathrm{ell}}$). Choose an irreducible (hence smooth connected) component $\widetilde{W}$ of $\mathcal{F}_{4,\Qbar}$ containing a lift $\tilde{x}$ of $x$, and enlarge $E_0$ to a finite extension $E'_0$ over which $\widetilde{W}$ and the trivializing $4$-torsion sections are defined and $\widetilde{W}$ is geometrically integral. Because $\pi_4$ is finite \'etale, $\widetilde{W}$ is smooth and affine, $\tilde{x}$ stays $\Qbar$-generic, $\Phi$ and $\omega$ pull back with identical germs $Y_p$ and images $A_p$, and replacing $W$ by $\widetilde{W}$ before forming any scale-$k$ cover is a single fixed spreading allowed by \textup{(M)} \S4.2.

(2) Recall Minkowski's mod-$4$ torsion-freeness (cf.\ Silverberg \cite{Sil92} for torsion-field rigidity of abelian-variety homomorphisms): for every $d \ge 1$, $K_d(4) := \ker(\GL_d(\ZZ) \to \GL_d(\ZZ/4\ZZ))$ is torsion-free. Indeed, if $M \in K_d(4) \setminus \{I_d\}$ had prime order $p$, write $M = I_d + 2^s B$ with $s \ge 2$ and $B \in \Mat_{d\times d}(\ZZ) \setminus 2\Mat_{d\times d}(\ZZ)$; then $M^p \equiv I_d + 2^s B \pmod{2^{s+1}}$ for odd $p$ and $M^2 \equiv I_d + 2^{s+1} B \pmod{2^{s+2}}$ for $p = 2$, contradicting $M^p = I_d$.

Now let $\Spec F \to \widetilde{W}$ be any field-valued point in characteristic zero. The ring $R := \End_{\overline{F}}(A_{\overline{F}})$ is a finitely generated free $\ZZ$-module of rank $d \le 4 N_{\mathrm{ell}}^2$, and $\rho_{\End} : \Gal(\overline{F}/F) \to \GL(R) \cong \GL_d(\ZZ)$ factors through a finite quotient. If $\phi \in R$ vanishes on $A[4](\overline{F}) = \ker([4]_{A_{\overline{F}}})$, then because $[4]_{A_{\overline{F}}}$ is a finite \'etale quotient in characteristic zero, $\phi = 4\psi$ for a unique $\psi \in R$; hence $R/4R \hookrightarrow \End(A[4](\overline{F}))$ is injective. By (1), $\Gal(\overline{F}/F)$ acts trivially on $A[4](\overline{F})$ and hence trivially on $R/4R$, so $\im(\rho_{\End})$ is a finite subgroup of $K_d(4)$, forcing $\im(\rho_{\End}) = \{1\}$. By Galois descent for morphisms of abelian varieties, every $\phi \in \End_{\overline{F}}(A_{\overline{F}})$ is defined over $F$. For $F = L_k(Z_k)$, normality of $Z_k$ yields surjectivity of $\Gal(\overline{F}/F) \twoheadrightarrow \pi_1^{\arith}(Z_k/L_k)$, so $\Gamma_k$ coincides with the Galois image on $A_{\overline{F}}$ and commutes with all geometric homomorphisms.
\end{proof}

Henceforth we replace $W/E_0$ by the fixed full level-$4$ frame cover $\widetilde{W}/E'_0$ of Lemma~\ref{lem:level4} and continue to denote it by $W/E_0$ (with lift $x$), combining this single cover with all fixed spreadings required by \textup{(M)} Theorem~5.5 and \S4.2 before forming any scale-$k$ component $Z_k/L_k$.

\section{Arithmetic groups and exact isogeny identities on approximating sheets}\label{sec:sheets}

On a scale-$k$ fine sheet $S_k$ approaching $x$, the isogeny classes of the elliptic factors can collapse. We determine the arithmetic monodromy group separately on each sheet, extract low-height integral defining homomorphisms from degree-$1$ evaluation orbits, and convert them into exact identities for the candidate matrices on $S_k$ via a bounded V\'elu tower.

\subsection{Pure groups, weight-2/4 Levi splitting, connectedness, and degree-one extraction}\label{subsec:arith-groups}

Write $V_i = H_1(E_i, \QQ)$ in a marked basis, always including the Tate line $\QQ(1)$ with multiplier $t$. For an empty product the pure group is $\GG_m$ acting on $\QQ(1)$.

\begin{lemma}[Pure Mumford--Tate group of a product of elliptic curves]\label{lem:pure-MT}
For any finite list of complex elliptic curves $E_1, \dots, E_{N_{\mathrm{ell}}}$, the pure Mumford--Tate group $G$ of $\bigoplus_i V_i \oplus \QQ(1)$ is cut out inside $\GL_2^{N_{\mathrm{ell}}} \times \GG_m$ by
\begin{equation}\label{eq:pure-group}
\det a_i = t, \qquad a_j g_{ij} = g_{ij} a_i, \qquad a_i \alpha_i = \alpha_i a_i, \qquad t \neq 0,
\end{equation}
where in each isogeny class we choose a representative $i$ and one nonzero homomorphism $g_{ij} : E_i \to E_j$ (written on homology) to each other member, and at each CM representative one nonscalar endomorphism $\alpha_i$. If there are $m'$ non-CM classes and $c'$ CM classes, then $G$ is connected of dimension $3m' + c' + 1$.
\end{lemma}

\begin{proof}
Polarizations give $\det a_i = t$, and homomorphisms of elliptic curves act as Hodge maps; conversely, clearing denominators turns any rational Hodge intertwiner on homology into an integral complex-linear map descending to a holomorphic, hence algebraic, homomorphism of complex elliptic curves. Eliminating nonrepresentative blocks by conjugation and noting that at a CM representative the centralizer is $\operatorname{Res}_{K_i/\QQ}\GG_m$ (with determinant the norm, and two CM curves are isogenous precisely when their imaginary quadratic fields coincide), the right-hand side of \eqref{eq:pure-group} is the image of $\GG_m \times \SL_2^{m'} \times \prod_{\sigma=1}^{c'} T_{K_\sigma}^1$ under a finite-kernel isogeny (taking a common square root of $t$ over $\CC$), hence is connected of dimension $3m' + c' + 1$.

For equality, the connected reductive group $G$ surjects onto each single-factor Mumford--Tate group. A non-CM factor has commutant $\QQ$, so its complexified standard module is irreducible and its derived Lie algebra is all of $\fsl_2$; together with weight scalars this gives $\GL_2$, while a CM factor yields the stated rational torus. A simple ideal of $\Lie(G^{\mathrm{der}})$ mapping nontrivially to a non-CM $\fsl_2$ maps isomorphically onto it, and if one simple ideal served two distinct representatives, the identity $\operatorname{Aut}_{\QQ}(\fsl_2) = \operatorname{PGL}_2(\QQ) = \GL_2(\QQ)/\QQ^\times$ would yield a nonzero rational intertwiner commuting with $G$ (as the connected center acts by the same scalar via $\det a_i = t$), forcing an isogeny. Finally, projecting to $t$ and the CM blocks, the rational cocharacter space of the torus quotient splits under the finite Galois group into the trivial line and one distinct quadratic character per distinct CM field $K_\sigma$; since $G$ projects nontrivially onto every summand, all pairwise non-isomorphic simple summands occur, giving equality of dimensions and hence of connected groups.
\end{proof}

We isolate the weight-$2/4$ Levi-splitting mechanism used throughout Sections~\ref{sec:sheets}, \ref{sec:jets}, and~\ref{sec:monodromy}.

\begin{lemma}[Weight-2/4 Levi splitting]\label{lem:levi}
Let $F \in \{\QQ, \CC\}$, let $H_{\pure} \subseteq G_{\amb, F}$ be a connected reductive $F$-subgroup containing the central weight dilation $c_0 := (2I_2, \dots, 2I_2, 4) \in Z(G_{\amb})(F)$, and let $H \subseteq H_{\pure} \ltimes (V_{\ab, F} \oplus F^r)$ be a connected algebraic $F$-subgroup surjecting onto $H_{\pure}$ with unipotent kernel $U_H := \ker(H \twoheadrightarrow H_{\pure}) \subseteq V_{\ab, F} \oplus F^r$. Then $U_H$ splits over $F$ as $U_H = U_{\ab} \oplus U_{\tor}$, where $U_{\ab} \subseteq V_{\ab, F}$ is $H_{\pure}$-invariant and $U_{\tor} \subseteq F^r$, and there exists $r_0 = (r_{\ab}, r_{\tor}) \in V_{\ab, F} \oplus F^r$ (unique modulo $U_H$) such that
\begin{equation}\label{eq:levi-split}
H \;=\; \bigl\{(a, t, b_{\ab}, b_{\tor}) \in H_{\pure} \ltimes (V_{\ab, F} \oplus F^r) \;:\; b_{\ab} - (a_{\ab} - I_{V_{\ab}}) r_{\ab} \in U_{\ab},\;\; b_{\tor} - (t - 1) r_{\tor} \in U_{\tor}\bigr\}.
\end{equation}
\end{lemma}

\begin{proof}
The fiber of $H \twoheadrightarrow H_{\pure}$ over $c_0$ is a torsor under the vector group $U_H$ over $F$, hence contains an $F$-rational point $h_0 = (c_0, v_0, w_0) \in H(F)$. Conjugating $(I, 1, u_{\ab}, u_{\tor}) \in U_H$ by $h_0$ yields $(I, 1, 2u_{\ab}, 4u_{\tor}) \in U_H$; since $2 \neq 4$ in characteristic zero, the eigenspaces separate over $F$, giving $U_H = U_{\ab} \oplus U_{\tor}$ with $U_{\ab}$ stable under $H_{\pure}$. Setting $r_{\ab} := v_0$ and $r_{\tor} := \frac{1}{3} w_0$, the group commutator $[h_0, h]$ for any $h = (a, t, b_{\ab}, b_{\tor}) \in H$ lies in $U_H$ and equals
\[
[h_0, h] \;=\; \bigl(I,\; 1,\; b_{\ab} - (a_{\ab} - I_{V_{\ab}}) v_0,\; 3 b_{\tor} - (t - 1) w_0\bigr) \;\in\; U_{\ab} \oplus U_{\tor}.
\]
Dividing the toric coordinate by $3$ yields containment in the right-hand side of \eqref{eq:levi-split}, and equality follows because both sides are connected algebraic $F$-subgroups of the same dimension $\dim H_{\pure} + \dim_F U_H$.
\end{proof}

Fix all spreadings of \textup{(M)} \S4.2, including the fixed level-$4$ frame cover of Lemma~\ref{lem:level4} and the systems needed in the chosen degrees in Section~\ref{sec:jets}, before forming the arithmetic image. At scale $k$, let $Z_k/L_k$ be the resulting smooth geometrically integral component, $S_k$ its fine sheet, and $\Gamma_k$ the arithmetic fundamental-group image on the marked $2$-adic realizations (held fixed across all orbit calculations). In what follows, allow optional split elliptic translation coordinates $V_{\ab}$ as in Section~\ref{subsec:ambient} (taking $V_{\ab} = 0$ in Sections~\ref{sec:sheets}--\ref{sec:headline}).

\begin{proposition}[Connectedness and translation equations on a fine sheet]\label{prop:sheet-group}
The full Zariski closure of $\Gamma_k$ equals $H_{k,\QQ_2}$ for a connected rational group $H_k \subseteq M_{\amb}$. Its pure projection $G_k$ is given by \eqref{eq:pure-group} for a complex fiber of $S_k$ generic over $L_k$, and at every $p \in S_k$ the Mumford--Tate group of the marked fiber in the sheet marking is contained in $H_k$. There exist rational subspaces $U_{\ab}, U_{\tor}$ ($U_{\ab}$ $G_k$-invariant) and rational vectors $r_{\ab}, r_{\tor}$ such that the remaining equations of $H_k$ are
\begin{equation}\label{eq:sheet-trans}
b_{\ab} - (a_{\ab} - I) r_{\ab} \in U_{\ab}, \qquad b_{\tor} - (t - 1) r_{\tor} \in U_{\tor}.
\end{equation}
Equivalently, the toric equations are
\begin{equation}\label{eq:toric-eq}
\mathbf{m} \cdot b_{\tor} = r_{\mathbf{m}}(t - 1), \qquad r_{\mathbf{m}} = \frac{\mathbf{m}\cdot \log y}{\theta}, \qquad \mathbf{m} \in \cL := \bigl\{\mathbf{m} \in \ZZ^r : y^{\mathbf{m}} \text{ is torsion in } L_k(Z_k)^\times\bigr\}.
\end{equation}
\end{proposition}

\begin{proof}
Pick a point of $S_k$ generic over $L_k$, embedding $L_k(Z_k) \hookrightarrow \CC$. By normality of $Z_k$, the Galois group of this embedded field has image $\Gamma_k$. The relative toric paths realize the marked $1$-motives by \textup{(S)} \S\S3.1--3.2 (and elliptic paths by Lemma~\ref{lem:rel-real} in Section~\ref{sec:split}). By \textup{(MT)} Corollary~6.1, the identity component of $\overline{\Gamma_k}^{\Zar}$ equals $\MT(M_{\mathrm{gen}})_{\QQ_2}$, whose pure projection is $G_k$ of Lemma~\ref{lem:pure-MT}. By Lemma~\ref{lem:level4}(2) (since torsion kernels and Weierstrass scaling factors are algebraic, every complex homomorphism descends to $\overline{L_k(Z_k)}$), every geometric homomorphism of the generic elliptic product is defined over $L_k(Z_k)$, so the full $2$-adic pure closure $G_{2}^{\mathrm{full}}$ satisfies all intertwining and determinant equations \eqref{eq:pure-group}, forcing $G_{k,\QQ_2} = (G_2^{\mathrm{full}})^\circ \subseteq G_2^{\mathrm{full}} \subseteq G_{k,\QQ_2}$. Thus the pure closure is connected, and the unipotent kernel over it is an algebraic subgroup of a vector group, hence connected in characteristic zero. Putting $H_k := \MT(M_{\mathrm{gen}})$ proves $\overline{\Gamma_k}^{\Zar} = H_{k,\QQ_2}$.

For any $p \in S_k$, the Galois action over the finitely generated field $L_k(p)$ factors through $\pi_1^{\arith}(Z_k/L_k)$, so comparing fibers along a path in $S_k$ and applying \textup{(MT)} Corollary~6.1 over $L_k(p)$ yields $\MT(M_p)_{\QQ_2} \subseteq H_{k,\QQ_2}$, hence $\MT(M_p) \subseteq H_k$ over $\QQ$. In particular, every integral Hodge homomorphism of the generic fiber stays a Hodge homomorphism throughout $S_k$. Since $c_0 = (2I_2, \dots, 2I_2, 4) \in Z(G_k)(\QQ)$, Lemma~\ref{lem:levi} gives \eqref{eq:sheet-trans}. Projecting to $(t, b_{\tor})$ preserves the toric cosets as $t$ varies over $\GG_m$, and \textup{(S)} Lemma~3.1 identifies this projection with \eqref{eq:toric-eq}.
\end{proof}

Following \textup{(M)} \S4.1, a rational number has \emph{low height} if its numerator and denominator in lowest terms have absolute value at most $k^{o(1)}$; for a rational subspace, this refers to a basis in the marked coordinates.

\begin{lemma}[Extracting defining equations in degree one]\label{lem:deg1}
For all sufficiently large $k$, the homomorphisms in \eqref{eq:pure-group} for $H_k$ can be chosen integral and primitive with entries of low height, and a bounded list of integral rows $\mathbf{m}$ in \eqref{eq:toric-eq} suffices with both $\mathbf{m}$ and $r_{\mathbf{m}}$ integral of low height. When $V_{\ab} \neq 0$, the first condition of \eqref{eq:sheet-trans} is cut out by a bounded list of equations
\begin{equation}\label{eq:ell-trans}
L b_{\ab} = (a_{\ab} - I) n_L, \qquad n_L = L r_{\ab}, \qquad \bigcap_L \ker L = U_{\ab},
\end{equation}
where $L$ commutes with $G_k$ on $V_{\ab}$ and $L, n_L$ have integral entries of low height (so each block of $L$ is a homomorphism of elliptic curves on the marked sheet).
\end{lemma}

\begin{proof}
Let $\cA_1$ be the space of affine linear polynomials in $(a_i, t, b_{\ab}, b_{\tor}, \mathbf{1})$ with left-translation action $(\rho(h) P)(u) := P(h^{-1}u)$ and identity evaluation row $e_0 : P \mapsto P(1)$ (the degree-$1$ compatibly presented system of Lemma~\ref{lem:Ad} below, built independently of $H_k$ with nonnegative Hodge indices). Applying \textup{(M)} Theorem~6.1 to $\cA_1^\vee$ and the $\{0, 1\}$-vector $e_0$ produces a low-height $\QQ$-basis of $\langle \Gamma_k e_0 \rangle_{\QQ}$---which by Zariski density of $\Gamma_k$ in $H_k$ annihilates precisely $I_1(H_k) := \{P \in \cA_1 : P|_{H_k} = 0\}$---and hence by fixed-size minors a low-height $\QQ$-basis of $I_1(H_k)$.

Projecting the small evaluation basis to the simultaneous matrix coordinates $(a_1, \dots, a_{N_{\mathrm{ell}}})$, linearity implies that testing $a_j g = g a_i$ on those finitely many tuples is equivalent to testing it on all of $H_k$. Fixed-size linear elimination therefore produces a low-height $\QQ$-basis of the rational intertwiner space (which equals $\Hom(E_i, E_j) \otimes \QQ$ by Proposition~\ref{prop:sheet-group}). Selecting a nonzero element per pair and a nonscalar one in each CM commutant, clearing denominators, and dividing by the entry gcd yields integral primitive homomorphisms of low height that remain Hodge maps throughout $S_k$.

For \eqref{eq:toric-eq}, intersect $I_1(H_k)$ with forms in $(t, b_{\tor}, \mathbf{1})$; by Proposition~\ref{prop:sheet-group} this intersection is the $\QQ$-span of $\mathbf{m}\cdot b_{\tor} - r_{\mathbf{m}}(t - 1)$. Clearing denominators in $(\mathbf{m}, r_{\mathbf{m}})$ simultaneously gives integral low-height pairs, and any integral row in $\spanQ_{\QQ}(\cL)$ lies in $\cL$ since a power of a monomial being torsion forces the monomial to be torsion.

For \eqref{eq:ell-trans}, the $b_{\ab}$-coefficients of $I_1(H_k)$ span $U_{\ab}^\perp$, giving a low-height basis of $U_{\ab}$. Solving $L U_{\ab} = 0$ and $L a_{\ab} = a_{\ab} L$ on the simultaneous evaluation tuples yields a low-height basis of $G_k$-equivariant matrices $L$ whose common kernel is $U_{\ab}$ (by reductivity of $G_k$). For each row of $L$, pick a small combination in $I_1(H_k)$ with that $b_{\ab}$-row and zero $b_{\tor}$-coefficients and evaluate at $(c_0, 0, 0)$ (multiplier $4$): since $(c_0, r_{\ab}, 3r_{\tor}) \in H_k$, the negative values equal the entries of $L r_{\ab}$. Clearing denominators in $L$ and $n_L$ together completes the proof.
\end{proof}

\subsection{V\'elu period pullback, monic-tower elimination, and fine-sheet inclusion}\label{subsec:velu}

For a nonzero integral homomorphism $g : E_i \to E_j$ written on homology, its determinant $N = \det g > 0$ is the index of the image lattice; if $g$ is primitive, its kernel $K = \ker(g)$ is cyclic of order $N$. For the low-height matrices of Lemma~\ref{lem:deg1},
\[
1 \;\le\; N \;\le\; 2\|g\|_\infty^2 \;=\; k^{o(1)}.
\]

\begin{lemma}[Period pullback matrix]\label{lem:pullback}
Let $\Lambda_i$ be the short Weierstrass period lattice of $E_i$, $\Lambda'$ the preimage of $K = \ker(g)$ in $\CC$, and $z \mapsto sz$ the analytic lift of $g$, so $\Lambda_j = s\Lambda'$. Setting $w_K := \sum_{Q \in K \setminus \{O\}} x(Q)$, we have
\begin{equation}\label{eq:pullback}
P_j g \;=\; D_g P_i, \qquad D_g \;=\; \begin{pmatrix} s & 0 \\ -w_K/s & N/s \end{pmatrix},
\end{equation}
where $s^4 = g_2(\Lambda')/g_{2,j}$ if $g_{2,j} \neq 0$, and $s^6 = g_3(\Lambda')/g_{3,j}$ otherwise.
\end{lemma}

\begin{proof}
With $q_Q$ any lift of $Q \in K \setminus \{O\}$ and $\wp_i = \wp_{\Lambda_i}$, V\'elu's quotient identity reads
\begin{equation}\label{eq:velu-wp}
\wp_{\Lambda'}(z) \;=\; \wp_i(z) + \sum_{Q \in K \setminus \{O\}} \bigl(\wp_i(z + q_Q) - x(Q)\bigr),
\end{equation}
since the right-hand side is $\Lambda'$-periodic with the exact double poles and zero constant term at $0$. The first differential pulls back to $s\,dz$ and the second to $s^{-1}\wp_{\Lambda'}(z)\,dz$ by homogeneity. Translating integration paths off poles (all residues vanish) and using quasi-periodicity of $\zeta_i^{\mathrm{W}}$, each shifted $\wp_i(z + q_Q)\,dz$ has the same periods as $\wp_i(z)\,dz$, so integrating \eqref{eq:velu-wp} yields \eqref{eq:pullback}. Homogeneity of $g_2, g_3$ gives the scale equations, and nonsingularity ensures a nonzero denominator also at $j \in \{0, 1728\}$.
\end{proof}

In the fixed marking on $S_k$, $D_g = P_j g P_i^{-1}$ is holomorphic with $\|D_g\| = O(\|g\|_\infty)$ uniformly (from bounded period matrices and inverses near $x$). Denote by $\mathbf{A}$ the independent coordinates of \textup{(M)} \S4.1 and by $D_{\mathrm{poly}}$ its polydisk. Following \textup{(M)} \S4.1, a polynomial in a fixed number of variables over $E_0$ has \emph{low bit size} if its degree and the absolute logarithmic heights of its coefficients are $k^{o(1)}$.

\begin{lemma}[Monic-tower elimination with spurious-branch cancellation]\label{lem:elim}
Over $F = E_0(\mathbf{A})$, form a fixed-length tower $B_0 = F$, $B_\nu = B_{\nu-1}[X_\nu]/(f_\nu(X_\nu))$, where each $f_\nu$ is monic of positive subpower degree whose lower coefficients are low-bit-size polynomials in the preceding variables and $\mathbf{A}$ divided by nonzero low-bit-size polynomials in $\mathbf{A}$ alone. Let $B$ be the final finite $F$-algebra, suppose $B$ maps over $F$ into the field of meromorphic germs on $D_{\mathrm{poly}}$, and let $B_*, C_* \in B$ be fractions of low-bit-size polynomials in the tower generators and $\mathbf{A}$ over nonzero low-bit-size polynomials in $\mathbf{A}$, with $C_*$ mapping to a nonzero germ. Then the image $R = B_*/C_*$ satisfies a nonzero low-bit-size polynomial equation $Q(\mathbf{A}, R) = 0$ ($0 \neq Q \in E_0[\mathbf{A}, U]$), even if $B$ has nilpotents or $B_*, C_*$ vanish simultaneously on other branches.
\end{lemma}

\begin{proof}
Let $b = \dim_F B = k^{o(1)}$ and let $M_a$ denote multiplication by $a$ on $B$ in the successive power basis. By the recursive denominator and log-norm accounting carried out in Appendix~\ref{app:velu}, the matrix entries of $M_{B_*}$ and $M_{C_*}$ (after clearing a common denominator in $\mathbf{A}$) and all coefficients of the two-variable determinant
\begin{equation}\label{eq:fake-branch}
\det\bigl(V I_b + U M_{C_*} - M_{B_*}\bigr)
\end{equation}
have low bit size. Take the coefficient of the \emph{lowest power of $V$ with nonzero coefficient in $F[U]$}. Over $\overline{F}$, \eqref{eq:fake-branch} factors as $\prod_\xi (V + U C_*(\xi) - B_*(\xi))^{e_\xi}$ over the geometric points $\xi$ of $\Spec B$ with local lengths $e_\xi$ (by triangularizing each local factor along its maximal ideal filtration). The lowest nonzero $V$-coefficient is therefore the product of all nonzero factors $U C_*(\xi) - B_*(\xi)$ with multiplicities; the chosen meromorphic branch has $C_*(\xi_0) \neq 0$, so its factor survives. Clearing the ground denominator in $\mathbf{A}$ yields the required nonzero low-bit-size polynomial $Q(\mathbf{A}, U)$.
\end{proof}

By the identity theorem and the root assertion of \textup{(M)} Lemma~4.1, any holomorphic expression on $S_k$ satisfying Lemma~\ref{lem:elim} that is nonzero somewhere on $S_k$ has modulus at least $\exp(-k^\gamma)$ eventually for the fixed sheet exponent $\gamma < 1$.

\begin{lemma}[Four-step bounded tower for V\'elu pullbacks]\label{lem:velu-tower}
For a bounded list of primitive homomorphisms $g$ as in Lemma~\ref{lem:deg1}, the entries of $D_g$ together with the original affine coordinates of $W$ and all nonzero kernel point coordinates admit simultaneous representations as fractions $B_*/C_*$ in a tower satisfying Lemma~\ref{lem:elim}.
\end{lemma}

\begin{proof}[Proof (details in Appendix~\ref{app:velu})]
The tower has four bounded-length stages: (i) adjoin the remaining base coordinates $b_j$ of $W$ via their low-bit-size polynomials $P_j(\mathbf{A}, b_j)$ from \textup{(M)} \S4.1; (ii) for each $g$ with $N > 1$, select an analytic cyclic generator $Q = (x, y)$ of $K$ and adjoin $x$ by the monic degree-$(N^2-1)$ division polynomial $\psi_N^2/N^2$ (keeping $2$-torsion for even $N$) and $y$ by $y^2 = 4x^3 - g_{2,i}x - g_{3,i}$; (iii) compute every $[a]Q$ ($1 \le a < N$) via $O(\log(2+N))$ binary chord-and-tangent steps (never hitting zero denominators on the chosen branch) to obtain $w_K$ and the quotient invariants $g_2(\Lambda'), g_3(\Lambda')$ via the $z^2, z^4$ Laurent coefficients of \eqref{eq:velu-wp}; and (iv) write the applicable scale equation of Lemma~\ref{lem:pullback} as $s^e = B/C$ ($e \in \{4, 6\}$) and adjoin $v = Cs$ via the monic equation $v^e = B C^{e-1}$. The complete degree and logarithmic-height verification showing that all bounds remain $(2+N)^{O(1)} = k^{o(1)}$ is carried out in Appendix~\ref{app:velu}.
\end{proof}

\begin{proposition}[Fine-sheet inclusion]\label{prop:sheet-incl}
For all sufficiently large $k$, the discrepancy map \eqref{eq:discrepancy} satisfies
\begin{equation}\label{eq:sheet-incl}
\Phi(S_k) \;\subset\; H_k(\CC), \qquad \Phi_p(S_k, p) \;\subset\; (H_{k,\CC}, 1) \quad \text{for every } p \in S_k.
\end{equation}
When additional split elliptic paths are present ($b_{\tot} \ge 1$), the same proof establishes all pure and toric equations of $H_k$.
\end{proposition}

\begin{proof}
The determinant equations hold by construction. For each primitive homomorphism $g : E_i \to E_j$ (including CM endomorphisms $j = i$) from Lemma~\ref{lem:deg1}, consider
\[
T_j g - D_g T_i \;=\; (T_j - P_j) g - D_g(T_i - P_i).
\]
Since $T_i - P_i$ is analytic near $x$ and vanishes at $x$, the fine-sheet estimate \textup{(M)} \S4.1 and $\|D_g\| = O(\|g\|_\infty) = k^{o(1)}$ imply that the right-hand side is $o(e^{-Ck})$ uniformly on $S_k$ for every fixed $C > 0$. By Lemmas~\ref{lem:elim} and~\ref{lem:velu-tower} (applied first on the dense open where the tower denominators are nonzero and extended by holomorphy of $T_j g - D_g T_i$), every entry satisfies a low-bit-size polynomial equation over $E_0[\mathbf{A}]$. Because the number of tests is bounded independently of $k$, the root gap \textup{(M)} Lemma~4.1 forces $T_j g - D_g T_i \equiv 0$ on $S_k$. Multiplying on the left by $P_j^{-1}$ and using \eqref{eq:pullback} yields $(P_j^{-1} T_j) g = g (P_i^{-1} T_i)$.

For each integral toric row $(\mathbf{m}, r_{\mathbf{m}})$ from Lemma~\ref{lem:deg1}, using $\mathbf{m}\cdot\log y = r_{\mathbf{m}}\theta$ on $S_k$, we form
\[
\mathbf{m}\cdot \tilde{z} - r_{\mathbf{m}} t_{\cand} \;=\; \mathbf{m}\cdot(\tilde{z} - \log y) + r_{\mathbf{m}}(\theta - t_{\cand}).
\]
The right-hand side is $o(e^{-Ck})$ uniformly on $S_k$ for every fixed $C > 0$, while the left-hand side is a low-bit-size polynomial in the base coordinates; \textup{(M)} Lemma~4.1 forces it to vanish identically. Dividing by $\theta$ and subtracting $\mathbf{m}\cdot\log y/\theta = r_{\mathbf{m}}$ establishes \eqref{eq:toric-eq} for $\Phi$. Left translation by $\Phi(p)^{-1}$ gives $\Phi_p(S_k, p) \subset (H_{k,\CC}, 1)$.
\end{proof}

\section{Uniform moving-sheet jet engine for varying pure subgroups}\label{sec:jets}

We now establish the uniform subgroup-inclusion and constructible transfer theorem (Theorem~\ref{thm:transfer}) for products of varying and constant Legendre elliptic families with toric---and optionally split elliptic---translation coordinates, allowing the pure projection of $H_k$ to vary freely across fine sheets.

\subsection{Unrestricted polynomial systems \texorpdfstring{$\cA_d$}{Ad}}\label{subsec:Ad}

Keep the smooth affine base $W/E_0$ (equipped with the fixed level-$4$ cover of Lemma~\ref{lem:level4}), the generic point $x \in W(\CC)$, a distinguished regular coordinate $f \in E_0[W]$ with $f(x) \notin \Qbar$ (chosen as one of the independent polydisk coordinates $\mathbf{A}$ in \textup{(M)} \S4.1), and the unified ambient group $M_{\amb} = G_{\amb} \ltimes (V_{\ab} \oplus \QQ(1)^r) \subset \cM$ of Section~\ref{subsec:ambient} ($N_{\mathrm{ell}} \ge 1$, $b_{\tot} \ge 0$).

To realize left translation on polynomials of degree $\le d$ inside the compatibly presented category of \textup{(M)} \S8.1 with a single constant coordinate $\mathbf{1}$, note that for each $1 \le i \le N_{\mathrm{ell}}$ and $1 \le \beta \le b_i$, $\{O_i, Q_{i,\beta}\} \subset E_{\lambda_i}$ is a smooth disconnected relative divisor in relative dimension $1$, as is $\{1, y_\nu\} \subset \GG_{m, W}$. Each relative $H^1$ carries a canonical boundary inclusion $\iota : \QQ(0) \hookrightarrow H^1$. Define the \emph{equal-boundary combined path dual} $B^\vee$:
\begin{itemize}
\item if $b_{\tot} + r \ge 1$, quotient $\bigoplus_{i=1}^{N_{\mathrm{ell}}}\bigoplus_{\beta=1}^{b_i} H^1(E_{\lambda_i}/W, \{O_i, Q_{i,\beta}\}) \oplus \bigoplus_{\nu=1}^r H^1(\GG_{m, W}/W, \{1, y_\nu\})$ by all pairwise differences $\iota_\alpha(1) - \iota_{\alpha'}(1)$, identifying all boundary lines into a single constant line $\QQ(0) = \QQ\cdot\mathbf{1} \subset B^\vee$;
\item if $b_{\tot} = r = 0$, set $B^\vee := \QQ(0) = \QQ\cdot\mathbf{1}$.
\end{itemize}
Define the \emph{unrestricted polynomial systems}
\[
\cA_1 \;:=\; \bigoplus_{i=1}^{N_{\mathrm{ell}}} H^1(E_{\lambda_i}/W)^{\oplus 2} \;\oplus\; \QQ(-1) \;\oplus\; B^\vee, \qquad
\cA_d \;:=\; \Sym^d(\cA_1) \quad (d \ge 1),
\]
where the two copies of $H^1(E_{\lambda_i}/W)$ carry the two columns of $a_i$, $\QQ(-1)$ carries $t$, and $B^\vee$ carries $(b_{\ab}, b_{\tor}, \mathbf{1})$.

\begin{lemma}[Compatible presentation, block action, weights, and lattices on $\cA_d$]\label{lem:Ad}
\leavevmode
\begin{enumerate}
\item The independent block group $\widetilde{G}$ acts linearly on $\cA_1$ by left translation $(\rho(\tilde{g}) p)(u) := p(\tilde{g}^{-1} u)$:
\[
a_i \mapsto (a'_i)^{-1} a_i,\quad t \mapsto (t')^{-1} t,\quad b_{i,\beta} \mapsto (a'_i)^{-1}(b_{i,\beta} - b'_{i,\beta}\mathbf{1}),\quad b_{\tor,\nu} \mapsto (t')^{-1}(b_{\tor,\nu} - b'_{\tor,\nu}\mathbf{1}),\quad \mathbf{1} \mapsto \mathbf{1}.
\]
Setting $\mathbf{1} \mapsto 1$ identifies $\cA_d \cong \QQ[\cM]_{\le d}$, recovering the left-translation representation of $M_{\amb}$, while $c(w), \sigma(w) \in \widetilde{G}(\CC)$ act linearly with $e_0(\rho(c)^{-1} p) = p(c)$.
\item Every $\cA_d$ ($d \ge 1$) is a compatibly presented system in the sense of \textup{(M)} \S8.1 whose dual $\cA_d^\vee$ admits the Hodge comparison of \textup{(M)} Theorem~5.5, with all mixed Hodge weights in $[0, 2d]$ and all Hodge indices in $[0, d]$ (bounded by $a^* := 2d$). Consequently, \textup{(M)} Theorem~6.1 applies directly to $\cA_d^\vee$ with $Y = (\cA_d^\vee)^\vee = \cA_d$ and no further Tate twist.
\item On the induced monomial quotient lattice $\Lambda_{\cA_d} = \Sym^d(\Lambda_{\cA_1}) \subset \cA_d$ (from saturated integral cohomology lattices on the summands of $\cA_1$), $2$-adic arithmetic monodromy preserves $\Lambda_{\cA_d} \otimes \ZZ_2$, and identity evaluation $e_0 : p \mapsto p(1)$ lies in $\Lambda_{\cA_d}^\vee$ with entries in $\{0, 1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Inverse multiplication in $\widetilde{G}$ acts by the displayed linear formulas fixing $\mathbf{1}$, inducing $\rho$ on $\cA_d = \Sym^d(\cA_1) \cong \QQ[\cM]_{\le d}$, and $e_0(\rho(c)^{-1} p) = (\rho(c)^{-1} p)(1) = p(c)$.

(2) Each summand $H^1(E_{\lambda_i}/W)$ (weight $1$, Hodge indices $\{0, 1\}$), $\QQ(-1)$ (weight $2$, index $\{1\}$), $H^1(E_{\lambda_i}/W, \{O_i, Q_{i,\beta}\})$ (weights $\{0, 1\}$, indices $\{0, 1\}$), and $H^1(\GG_{m, W}/W, \{1, y_\nu\})$ (weights $\{0, 2\}$, indices $\{0, 1\}$) lies directly in \textup{(M)} \S8.1. The boundary quotient $B^\vee$ and symmetric power $\cA_d$ are defined by canonical rational maps commuting with Betti, de Rham, and $2$-adic realizations. By strictness of morphisms of mixed Hodge structures \cite[Theorem~2.3.5(ii)--(iii)]{Del71}, weights on $\cA_d$ lie in $[0, 2d]$ and Hodge indices in $[0, d]$, so \textup{(M)} Theorem~6.1 applies directly to $\cA_d^\vee$.

(3) Arithmetic monodromy preserves the saturated integral cohomology lattices of each summand of $\cA_1$, hence $\Lambda_{\cA_d} \otimes \ZZ_2$ and $\Lambda_{\cA_d}^\vee \otimes \ZZ_2$. Evaluating any monomial in $(a_i, t, b_{\ab}, b_{\tor}, \mathbf{1})$ at $(I_2, \dots, I_2, 1, 0, 0)$ gives $1$ or $0$, so $e_0 \in \Lambda_{\cA_d}^\vee$ has entries in $\{0, 1\}$.
\end{proof}

\subsection{Admissible moving subgroups, local ideal generation, and uniform Hilbert bound}\label{subsec:admissible}

\begin{definition}[Admissible subgroup]\label{def:admissible}
Let $F \in \{\QQ, \CC\}$. A connected algebraic subgroup $H \subseteq M_{\amb, F}$ defined over $F$ is \emph{admissible} if its pure projection $H_{\pure} := \pr_{\pure}(H) \subseteq G_{\amb, F}$ is cut out inside $\GL_{2, F}^{N_{\mathrm{ell}}} \times \GG_{m, F}$ by:
\begin{itemize}
\item a partition $\Pi$ of $\{1, \dots, N_{\mathrm{ell}}\}$ into $m'$ non-CM clusters $\cC_1, \dots, \cC_{m'} \subseteq \{1, \dots, m\}$ (with roots $i_\rho \in \cC_\rho$) and $c'$ CM clusters $\cD_1, \dots, \cD_{c'}$ covering $\{m+1, \dots, N_{\mathrm{ell}}\}$ and all remaining indices of $\{1, \dots, m\}$ (with roots $j_\sigma \in \cD_\sigma$);
\item matrices $g_i \in \GL_2(F)$ ($1 \le i \le N_{\mathrm{ell}}$, with $g_{i_\rho} = g_{j_\sigma} = I_2$) imposing $a_i g_i = g_i a_{\mathrm{root}(i)}$;
\item for each CM cluster $\cD_\sigma$, a traceless matrix $\beta_\sigma \in \fsl_2(F)$ with $\det(\beta_\sigma) \neq 0$, imposing $a_{j_\sigma}\beta_\sigma = \beta_\sigma a_{j_\sigma}$, and satisfying $g_i \beta_\sigma g_i^{-1} \alpha_i^{\fix} = \alpha_i^{\fix} g_i \beta_\sigma g_i^{-1}$ for every fixed CM index $i \in \cD_\sigma \cap \{m+1, \dots, N_{\mathrm{ell}}\}$;
\item common determinant $\det(a_i) = t$ for all $1 \le i \le N_{\mathrm{ell}}$.
\end{itemize}
\end{definition}

Because two commuting regular semisimple elements in $\Mat_{2\times 2}(\overline{F})$ share the same centralizer in $\GL_2$, every admissible subgroup lies in $M_{\amb, F}$. Moreover, every connected sheet group $H_k$ supplied by Proposition~\ref{prop:sheet-group} is admissible over $\QQ$, taking $\beta_\sigma := \alpha_\sigma - \frac{1}{2}\tr(\alpha_\sigma)I_2 \in \fsl_2(\QQ)$ (whose determinant is $-\frac{1}{4}\disc(\alpha_\sigma) > 0$). For any subgroup $H \subseteq M_{\amb, F}$, put $\cA_{d, F} := \cA_d \otimes_{\QQ} F = F[\cM]_{\le d}$,
\[
I_{d, F}(H) := \{p \in \cA_{d, F} : p|_H = 0\}, \quad Q_{d, F}(H) := \cA_{d, F} / I_{d, F}(H), \quad q(H, d) := \dim_F Q_{d, F}(H).
\]

\begin{lemma}[Local ideal generation for $d \ge 2$ and uniform Hilbert bound]\label{lem:hilbert}
Let $F \in \{\QQ, \CC\}$ and let $H \subseteq M_{\amb, F}$ be an admissible subgroup of dimension $h := \dim H = 3m' + c' + 1 + \dim_F U_H$.
\begin{enumerate}
\item $H$ admits the weight-$2/4$ Levi splitting \eqref{eq:levi-split} of Lemma~\ref{lem:levi} over $F$ (with $U_H = U_{\ab} \oplus U_{\tor}$ and $r_0 = (r_{\ab}, r_{\tor})$).
\item Let $\cO := \cO_{\cM_{\CC}, 1}$ be the convergent local analytic ring with maximal ideal $\fm$, and let $J_H \subset \cO$ be the ideal of the smooth germ $(H_{\CC}, 1)$. For every $d \ge 2$, $I_{d, \CC}(H_{\CC})$ generates $J_H$ as an ideal of $\cO$ (and when $F = \QQ$, $I_d(H)$ generates $J_H$ over $\cO$).
\item With $C_0 := (d_{\amb}!)^{-1} > 0$, for every integer $d \ge 1$,
\[
q(H, d) \;\ge\; \binom{d + h}{h} \;\ge\; \frac{d^h}{h!} \;\ge\; C_0 \, d^h.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The central weight dilation $c_0 = (2I_2, \dots, 2I_2, 4)$ commutes with all $g_i$ and $\beta_\sigma$, so $c_0 \in Z(H_{\pure})(F)$ and Lemma~\ref{lem:levi} applies verbatim.

(2) Pass to $F = \CC$. We exhibit $\dim\cM - h$ polynomials in $I_{2, \CC}(H_{\CC})$ whose differentials at $1 = (I_2, \dots, I_2, 1, 0, 0)$ are linearly independent:
\begin{itemize}
\item \emph{Cluster intertwiners (degree $1$):} for each non-root index $i$, the four entries of $a_i g_i - g_i a_{\mathrm{root}(i)} = 0$ give $4(N_{\mathrm{ell}} - m' - c')$ independent differentials.
\item \emph{CM centralizers (degree $1$):} for each CM root $j_\sigma$, $X \mapsto X\beta_\sigma - \beta_\sigma X$ on $\Mat_{2\times 2}(\CC)$ has rank $2$ (since $\beta_\sigma$ has distinct eigenvalues), giving $2c'$ independent linear equations on $a_{j_\sigma}$.
\item \emph{Determinants (degree $2$):} for each of the $m' + c'$ cluster roots $k$, $\det(a_k) - t = 0$ has differential $\tr(da_k) - dt$ at $1$; evaluating on the scalar tangent directions $da_k = s_k I_2$ (which lie in every Cartan subalgebra $\CC I_2 \oplus \CC\beta_\sigma$) yields $m' + c'$ further independent differentials.
\item \emph{Translations (degree $1$):} fixing linear projections $\Lambda_{\ab} : V_{\ab,\CC} \twoheadrightarrow V_{\ab,\CC}/U_{\ab}$ and $\Lambda_{\tor} : \CC^r \twoheadrightarrow \CC^r/U_{\tor}$, the affine-linear equations $\Lambda_{\ab}(b_{\ab} - (a_{\ab} - I) r_{\ab}) = 0$ and $\Lambda_{\tor}(b_{\tor} - (t - 1) r_{\tor}) = 0$ have $(2b_{\tot} - \dim U_{\ab}) + (r - \dim U_{\tor})$ independent differentials in $(b_{\ab}, b_{\tor})$.
\end{itemize}
The total rank is $4(N_{\mathrm{ell}} - m' - c') + 2c' + (m' + c') + (2b_{\tot} - \dim U_{\ab}) + (r - \dim U_{\tor}) = \dim\cM - h$. In the regular local ring $\cO$, these elements of $I_{2, \CC}(H_{\CC})$ form part of a regular system of parameters and therefore generate the prime ideal $J_H$ of the smooth $h$-dimensional germ $(H_{\CC}, 1)$.

(3) Since $(H_{\CC}, 1)$ is smooth of dimension $h$ in $\cM_{\CC}$, choose $h$ standard affine coordinates $u_1, \dots, u_h \in \cA_{1, \CC}$ whose differentials restrict to a basis of $T_1^* H_{\CC}$. By the holomorphic inverse function theorem, $(v_1, \dots, v_h) := (u_1 - u_1(1), \dots, u_h - u_h(1))$ form local analytic coordinates on $(H_{\CC}, 1)$. Every nonzero polynomial of degree $\le d$ in $(u_1, \dots, u_h)$ rewrites as a nonzero polynomial of degree $\le d$ in $(v_1, \dots, v_h)$ and hence cannot vanish identically on $(H_{\CC}, 1)$. Thus the $\binom{d+h}{h}$ monomials of degree $\le d$ in $(u_1, \dots, u_h)$ stay linearly independent in $Q_{d, \CC}(H_{\CC})$, giving $q(H, d) \ge \binom{d+h}{h} \ge d^h/h! \ge C_0 d^h$.
\end{proof}

\subsection{Uniform order of contact and constructibility over \texorpdfstring{$E_0$}{E0}}\label{subsec:contact}

\begin{lemma}[Uniform order of contact and constructibility]\label{lem:contact}
After shrinking $W$ once to a nonempty smooth affine open over $E_0$ (still containing $x$) admitting \'etale coordinates $\xi$ over $E_0$ and constant rank $\rk(\omega_p)$ (so each $\Phi_p : (W, p) \twoheadrightarrow Y_p$ is a submersion), there exists a constant $C_1 > 0$ such that for every $p \in W(\CC)$ and every complex admissible subgroup $H \subseteq M_{\amb, \CC}$ of dimension $h = \dim H$ (with ideals $J_H, J_{Y_p} \subset \cO$ of $(H, 1)$ and $Y_p = \Phi_p(W, p)$):
\begin{enumerate}
\item If $(H, 1) \not\subseteq Y_p$, then for every integer $j \ge 1$,
\[
\dim_{\CC} \cO / (J_H + J_{Y_p} + \fm^j) \;\le\; C_1 \, j^{h - 1}.
\]
\item The locus $\cC \subseteq W$ of points $p \in W$ admitting a complex admissible subgroup $H \subseteq M_{\amb, \CC}$ and a tangent vector $v \in T_p W$ with
\[
(H, 1) \subseteq Y_p, \qquad \omega_p(v) \in \Lie(H), \qquad df_p(v) \neq 0
\]
is constructible over $E_0$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof (details in Appendix~\ref{app:charts})]
Shrinking $W$ once so that it admits \'etale coordinates $\xi$ over $E_0$ and constant rank $\rho_0 = \rk(\omega_p)$ with a unit $\rho_0 \times \rho_0$ minor, the local graph equations $G_1, \dots, G_\nu$ of $Y_p$ have Taylor coefficients in $E_0[W]$. Over each of the finitely many discrete combinatorial types $\ft = (\Pi, m', c', u_{\ab}, u_{\tor})$ and pivot minor charts, we construct an affine parameter variety $\cP_{\ft}$ over $E_0$ and a singularity-free formal-exponential parametrization $\gamma_H : (\CC^h, 0) \xrightarrow{\sim} (H, 1)$ with Taylor coefficients in $E_0[\cP_{\ft}]$. Hilbert's Basis Theorem on the Noetherian ring $E_0[W \times \cP_{\ft}]$ stabilizes the ideal of Taylor coefficients of $G_a \circ \gamma_H$ at a uniform finite order $C \ge 1$, yielding both the contact bound~(1) and constructibility~(2) via Chevalley's theorem. The complete proof is given in Appendix~\ref{app:charts}.
\end{proof}

\subsection{Algebraic transverse jet filtration and constructible transfer}\label{subsec:transfer}

\begin{proposition}[Transverse jet filtration and uniform mean-order bound]\label{prop:jet-bound}
Let $(W, x, f)$ be the fixed smooth affine base over $E_0$ (with the level-$4$ cover of Lemma~\ref{lem:level4} and \'etale coordinates $\xi$ of Lemma~\ref{lem:contact}), and let $0 < \gamma, \alpha_0 < 1$ be the exponents from \textup{(M)} Proposition~2.1 and \S\S4.1--4.2. Fix once and for all
\[
\alpha_0 < \alpha < 1, \qquad \max\bigl\{\gamma,\; \tfrac{7}{10},\; \tfrac{1+\alpha}{2}\bigr\} < \beta_- < \beta_+ < 1,
\]
giving the rank-independent active-length bound $\eta_0 = \eta_0(\beta_+) > 0$ of \textup{(M)} Theorem~5.2. Fix integers $d \ge 2$ and $n_0 \ge 1$, let $\cT$ be the set of monomials of degree $< n_0$ in $\xi$, form the fixed compatibly presented system $\cU_{\mathrm{jet}} := \cA_d \oplus \cA_d^{\cT}$ with direct-sum saturated Betti lattice, and in the algebraic candidate frame $\rho(\sigma)$ define the regular algebraic functional
\[
\Lambda_w\bigl(P,\, (P_T)_{T \in \cT}\bigr) \;:=\; P(1) + \sum_{T \in \cT} T(w)\, P_T(1).
\]
For $1 \le j \le n_0$, let $F^j(p) \subseteq \cU_{\mathrm{jet}, \dR, p}$ consist of vectors whose local horizontal extension paired with $\Lambda_w$ vanishes to order $\ge j$ at $w = p$ (with $F^j = \cU_{\mathrm{jet}, \dR}$ for $j \le 0$ and $F^j = 0$ for $j > n_0$).
\begin{enumerate}
\item $F^\bullet$ is an algebraic Griffiths-transverse subbundle filtration over $E_0$ on $W$. For any admissible $\QQ$-subgroup $H \subseteq M_{\amb}$, setting $I_d := I_d(H)$, $Q_d := Q_d(H)$, and $B_0 := I_d \oplus I_d^{\cT} \subseteq B_1 := \cA_d \oplus I_d^{\cT} \subseteq \cU_{\mathrm{jet}}$ ($B_1/B_0 = Q_d$), the induced filtration $(F'_p)^j$ on $Q_{d, \CC}$ satisfies
\[
(F'_p)^j \;=\; \ker\Bigl(Q_{d, \CC} \longrightarrow \cO / (J_H + J_{Y_p} + \fm^j)\Bigr) \qquad (1 \le j \le n_0),
\]
and in particular $(F'_p)^1 = \ker(e_0)$ on $Q_{d, \CC}$.
\item Pass to one common fixed spreading of $W/E_0$ supporting $\cA_1, \cA_d, (\cU_{\mathrm{jet}}, F)$, the Hodge comparisons of \textup{(M)} Theorem~5.5, \textup{(M)} Theorem~6.1 on $\cA_1^\vee$ and $\cA_d^\vee$, and the level-$4$ data. At scale $k \to \infty$, let $Z_k/L_k$, $S_k$, $\Gamma_k$, and $H_k \subseteq M_{\amb}$ be as in Proposition~\ref{prop:sheet-group}, suppose $\Phi(S_k) \subseteq H_k(\CC)$ for all sufficiently large $k$, and set $q_k := q(H_k, d)$ and $h(F'_p) := \sum_{j=1}^{n_0} \dim(F'_p)^j$. Then for all sufficiently large $k$ and every $p \in S_k$,
\[
\frac{h(F'_p)}{q_k} \;\le\; \frac{3 - \eta_0}{\eta_0}\, d.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) A horizontal section of $\cA_d$ with $\sigma$-frame coordinate $P$ at $p$ has $\sigma$-frame coordinate $\rho(\Phi(w)^{-1}\Phi(p)) P$ at $w$, whose value at $1$ is $P(\Phi_p(w))$. Hence $(P, (P_T)) \in F^j(p)$ if and only if $P \circ \Phi_p + \sum_{T \in \cT} T \cdot (P_T \circ \Phi_p) \in \fm_p^j$. The defining rows are the dual covariant derivatives of $\Lambda_w$ through order $j - 1$ (algebraic over $E_0$), varying constant $P_T$ with $P = 0$ surjects onto $\cO_{W, p}/\fm_p^j$ (so each $F^j$ is a subbundle), and differentiating pairing identities gives Griffiths transversality $\nabla(F^j) \subseteq F^{j-1} \otimes \Omega^1_W$. Because $d \ge 2$, Lemma~\ref{lem:hilbert}(2) guarantees that $I_{d, \CC}$ generates $J_H$ in $\cO$. Writing any $P \in J_H + J_{Y_p} + \fm^j$ as $\sum_a h_a q_a + g + r$ ($q_a \in I_{d, \CC}$, $g \in J_{Y_p}$, $r \in \fm^j$), composing with $\Phi_p$ and expanding $h_a \circ \Phi_p \bmod \fm_p^j$ in $\cT$ produces $-P_T \in I_{d, \CC}$ placing $(P, (P_T)) \in F^j(p) \cap B_{1, \CC}$; conversely, pulling back along a local analytic section of the submersion $(W, p) \twoheadrightarrow Y_p$ shows $P \in J_H + J_{Y_p} + \fm^j$. At $j = 1$, $\cO/(J_H + J_{Y_p} + \fm) = \CC$ via evaluation at $1$, giving $(F'_p)^1 = \ker(e_0)$.

(2) We verify every hypothesis of \textup{(M)} Proposition~7.1 for the fixed system $(\cU_{\mathrm{jet}}, F)$, moving chain $B_0 \subset B_1 \subset \cU_{\mathrm{jet}}$ with quotient $Q_d(H_k)$ of rank $q_k > 0$, and integral row $e_0$. Note that $\eta_0 = \eta_0(\beta_+) > 0$ is independent of the rank of $\cU_{\mathrm{jet}}$ (chosen before fixing $d$ and $n_0$), and by hypothesis $\Phi(S_k) \subseteq H_k(\CC)$ for all sufficiently large $k$, so $\rho(\Phi(p))$ preserves $B_0$ and $B_1$ identically on $S_k$.

\emph{Step 1 (Low-height $\Gamma_k$-stable sub-MHS chain and saturated lattices).} By Proposition~\ref{prop:sheet-group}, $\overline{\Gamma_k}^{\Zar} = H_{k, \QQ_2}$ is connected on the fixed spreading $Z_k/L_k$, so $\langle \Gamma_k e_0 \rangle_{\QQ_2} = Q_d(H_k)^\vee \otimes \QQ_2$. Applying \textup{(M)} Theorem~6.1 to $\cA_d^\vee$ (admissible by Lemma~\ref{lem:Ad}(2)) with $e_0$ produces a low-height $\QQ$-basis of $Q_d(H_k)^\vee$ and the subpower dyadic index bound
\[
\bigl[(Q_d(H_k)^\vee \otimes \QQ_2) \cap (\Lambda_{\cA_d}^\vee \otimes \ZZ_2) \;:\; \langle \Gamma_k e_0 \rangle_{\ZZ_2}\bigr] \;\le\; k^{o(1)}.
\]
By Cramer's rule in fixed dimension $\dim \cA_d$, $I_d(H_k)$ and hence $B_0 \subset B_1 \subset \cU_{\mathrm{jet}}$ admit low-height $\QQ$-bases and are $\Gamma_k$-stable. At every complex point $p \in S_k$, Proposition~\ref{prop:sheet-group} (via \textup{(MT)} Corollary~6.1 over $L_k(p)$) gives $\MT(M_p) \subseteq H_k$, so $I_d(H_k)$ is $\MT(M_p)$-invariant and defines a flat sub-mixed Hodge structure of $\cA_{d, p}$ throughout $S_k$, with all weights and Hodge indices bounded by $a^* = 2d$ (Lemma~\ref{lem:Ad}(2)). Fixed-rank integral elimination provides low-height weight-adapted integral bases on $B_0, B_1$, and the saturated quotient lattice $L_Q$.

\emph{Step 2 (Dormant frame and $\exp(O(k^\gamma))$ simultaneous active frame).} On the dormant side, the mixed Hodge structures on $\cU_{\mathrm{jet}}$ converge on $S_k$ to the fiber at $x$ with constant weight filtration and graded Hodge numbers; by \textup{(M)} \S5.2b, Deligne's functorial splitting $I^{p,q}$ varies continuously near $x$ and respects $B_0 \subset B_1$, giving a tempered dormant frame (norms $\le k^{o(1)}$ on $S_k$).

On the active side, $F \subset \cU_{\mathrm{jet}, \dR}$ is represented in the algebraic de Rham frame, so $F_{\mathrm{std}} := \rho(\sigma)^{-1} F$ is its expression in the $\sigma$-frame (regular over $E_0[W]$) and its Betti pullback is $\rho(c)^{-1} F = \rho(\Phi) F_{\mathrm{std}}$. Since $\Phi(x) = 1$ and $\sup_{p \in S_k} \|p - x\| = o(e^{-Ck})$ for every fixed $C > 0$, $\rho(c)^{-1} F = \rho(\Phi) F_{\mathrm{std}}$ differs from $F_{\mathrm{std}}$ on $\cU_{\mathrm{jet}}$ by $o(e^{-Ck})$ for every fixed $C > 0$; moreover, because $\Phi(S_k) \subseteq H_k(\CC)$ implies that $\rho(\Phi(p))$ preserves $B_0 \subset B_1$ identically on $S_k$, applying $\rho(\Phi(p))$ carries any $(B_0, B_1)$-adapted frame of $F_{\mathrm{std}}$ directly to one of $\rho(c)^{-1} F$ with identical intersection dimensions. Setting $0 = B_{-1} \subseteq B_0 \subseteq B_1 \subseteq B_2 = \cU_{\mathrm{jet}}$, every minor testing $\dim(F_{\mathrm{std}}^j(p) \cap B_\epsilon)$ is a low-bit-size polynomial in $E_0[W]$ after clearing fixed denominators. By \textup{(M)} Lemma~4.1 on the connected sheet $S_k$, each such minor either vanishes identically on $S_k$ or has modulus $\ge \exp(-k^\gamma)$ everywhere on $S_k$. Hence every intersection dimension $\dim(F_{\mathrm{std}}^j(p) \cap B_\epsilon)$ is constant across $S_k$. Pivoting on nonzero minors $M_{j,\epsilon}(p)$ to build a common adapted basis of $F_{\mathrm{std}}^\bullet(p)$ and $B_0 \subset B_1 \subset \cU_{\mathrm{jet}}$ and scaling each column by its pivot minor produces a nonsingular polynomial matrix $\widetilde{P}_{\mathrm{frame}}(p)$ of fixed size $R_U \times R_U$ ($R_U := \rk \cU_{\mathrm{jet}}$) with low-bit-size entries and low-bit-size nonzero determinant, so $\|\widetilde{P}_{\mathrm{frame}}(p)\|, \|\widetilde{P}_{\mathrm{frame}}(p)^{-1}\| \le \exp(O(k^\gamma))$ everywhere on $S_k$ ($\gamma < \beta_-$) by \textup{(M)} Lemma~4.1 and Cramer's rule. By (1), the induced flag on $Q_d(H_k)$ is $F'_p$, with constant step dimensions across $S_k$.

\emph{Step 3 (Nakayama translates, marking-cover packets, and uniformity).} The low-height integral row $e_0$ kills $(F'_p)^1$ on $S_k$. By Step~1 and Nakayama's lemma modulo $2$, select $q_k$ translates $e_i = e_0 \circ \rho(g_i)$ ($g_i \in \Gamma_k$) generating $\langle \Gamma_k e_0 \rangle_{\ZZ_2}$ (index $\le k^{o(1)}$ in $L_Q^\vee \otimes \ZZ_2$). Choose $\varepsilon > 0$ with $\varepsilon R_U^2 < \alpha - \alpha_0$ and put $m_k := \lfloor \varepsilon \log_2 k \rfloor$; the $\Gamma_k$-orbit of a marked lattice basis of $\cU_{\mathrm{jet}}$ modulo $2^{m_k}$ yields a connected finite \'etale cover of $Z_k/L_k$ of degree $D \le k^{\varepsilon R_U^2}$. By \textup{(M)} Lemma~4.2, one closed point supplies packets $0, 1, \dots, q_k$ on $S_k$ whose height and spacing parameters $(h_{\mathrm{pt}}, \delta_{\mathrm{pt}})$ satisfy $(1 + h_{\mathrm{pt}} + \log k)/\delta_{\mathrm{pt}} \le D k^{\alpha_0 + o(1)} \le k^\alpha$ for large $k$. Applying \textup{(M)} Proposition~7.1 with $a^* = 2d$ gives points $b \in S_k$ in packet $0$ satisfying
\[
\limsup_{k \to \infty} \frac{h(F'_b)}{q_k} \;\le\; \frac{3 - \eta_0}{2\eta_0}(2d) \;=\; \frac{3 - \eta_0}{\eta_0}\, d.
\]
Since $(q_k, \dim(F'_p)^1, \dots, \dim(F'_p)^{n_0})$ is constant on $S_k$ (Step~2) and ranges over a finite set of integer tuples for fixed $(d, n_0)$, the inequality $h(F'_p)/q_k \le \frac{3-\eta_0}{\eta_0} d$ holds uniformly on $S_k$ for all sufficiently large $k$.
\end{proof}

\begin{theorem}[Constructible transfer of an admissible subgroup germ]\label{thm:transfer}
In the setting of Sections~\ref{subsec:Ad}--\ref{subsec:transfer}, suppose that for all sufficiently large $k$ the fine sheet $S_k$ satisfies $\Phi(S_k) \subseteq H_k(\CC)$ (hence $\Phi_p(S_k, p) \subseteq (H_{k,\CC}, 1)$ for every $p \in S_k$), where $H_k \subseteq M_{\amb}$ is the connected admissible $\QQ$-subgroup with $H_{k,\QQ_2} = \overline{\Gamma_k}^{\Zar}$ from Proposition~\ref{prop:sheet-group}. Then there exist a complex admissible subgroup $H^* \subseteq M_{\amb, \CC}$ and a tangent vector $v \in T_x W$ such that
\[
(H^*, 1) \;\subseteq\; \Phi(W, x), \qquad \omega_x(v) \;\in\; \Lie(H^*), \qquad df_x(v) \;\neq\; 0.
\]
\end{theorem}

\begin{proof}
Fix $\gamma, \alpha_0, \alpha, \beta_-, \beta_+, \eta_0$ as in Proposition~\ref{prop:jet-bound}, and let $C_0 = (d_{\amb}!)^{-1}$ and $C_1$ be the uniform constants of Lemmas~\ref{lem:hilbert}(3) and~\ref{lem:contact}(1). Choose an integer $L_0 > \frac{3 - \eta_0}{\eta_0}$, then fix an integer $d \ge 2$ such that
\[
\Bigl(L_0 - \frac{3 - \eta_0}{\eta_0}\Bigr) d \;>\; \max_{1 \le h \le d_{\amb}} \frac{C_1}{C_0} L_0^h,
\]
and put $n_0 := L_0 d$. By Proposition~\ref{prop:jet-bound}(2), for all sufficiently large $k$ every $p \in S_k$ satisfies both $\Phi_p(S_k, p) \subseteq (H_{k,\CC}, 1)$ and $h(F'_p)/q_k \le \frac{3 - \eta_0}{\eta_0} d$.

If $(H_{k,\CC}, 1) \not\subseteq Y_p$ at some $p \in S_k$ (with $h := \dim H_k \in [1, d_{\amb}]$), then Lemma~\ref{lem:contact}(1), Proposition~\ref{prop:jet-bound}(1), and Lemma~\ref{lem:hilbert}(3) together with $\sum_{j=1}^{n_0} j^{h-1} \le n_0^h = (L_0 d)^h$ yield
\[
\frac{h(F'_p)}{q_k} \;=\; \frac{1}{q_k} \sum_{j=1}^{n_0} \dim(F'_p)^j \;\ge\; n_0 - \frac{C_1}{q_k}\sum_{j=1}^{n_0} j^{h-1} \;\ge\; L_0 d - \frac{C_1}{C_0} L_0^h \;>\; \frac{3 - \eta_0}{\eta_0}\, d,
\]
contradicting Proposition~\ref{prop:jet-bound}(2). Therefore $(H_{k,\CC}, 1) \subseteq Y_p$ for every $p \in S_k$.

Since $f$ is one of the polydisk coordinates parametrizing $S_k$ (\textup{(M)} \S4.1), $f|_{S_k}$ is a submersion. Picking $p_k \in S_k$ and $v_k \in T_{p_k} S_k \subseteq T_{p_k} W$ with $df_{p_k}(v_k) \neq 0$, differentiating $\Phi_{p_k}(S_k, p_k) \subseteq (H_{k,\CC}, 1)$ gives $\omega_{p_k}(v_k) \in \Lie(H_{k,\CC})$, placing $p_k \in \cC$ in the $E_0$-constructible set of Lemma~\ref{lem:contact}(2). As $k \to \infty$, $p_k \to x$ analytically, so the $E_0$-Zariski closure of $\cC$ contains $x$ and hence equals all of $W$ by $\Qbar$-genericity of $x$. Being constructible over $E_0$, $\cC$ contains a nonempty $E_0$-Zariski open subset of $W$, hence contains $x$ itself. Since $Y_x = \Phi(W, x)$, this gives $(H^*, v)$ as claimed.
\end{proof}

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\small, >=Stealth]

\begin{scope}[xshift=0cm]
  \node[font=\bfseries\small, align=center, anchor=south] at (3.65, 6.02)
    {(a) Isogeny clusters on fine sheets $S_k \to x$};

  \draw[navyB, thick, rounded corners=12pt, fill=sheetB!42] (0, 0.20) rectangle (7.30, 5.65);
  \node[navyB, font=\scriptsize\bfseries, anchor=north west] at (0.22, 5.52)
    {Fixed full level-$4$ frame cover $\widetilde{W} \to W$};

  \draw[navyB!55, thick, fill=sheetB] (1.25, 4.10) ellipse (0.68 and 0.27);
  \node[navyB!85, font=\scriptsize] at (1.25, 4.10) {$S_{k_1}$};

  \draw[navyB!85, thick, fill=sheetB!95] (3.00, 4.30) ellipse (0.68 and 0.27);
  \node[navyB, font=\scriptsize\bfseries] at (3.00, 4.30) {$S_k$};

  \filldraw[fill=black, draw=black] (6.15, 4.55) circle (2.6pt);
  \node[right=4pt, font=\footnotesize\bfseries] at (6.15, 4.55) {$x$};
  \node[below=4pt, font=\scriptsize, align=center] at (6.15, 4.45) {$m$ non-CM\\[-1pt]$c$ CM};

  \draw[->, thick, navyB, dashed] (3.74, 4.36) -- (6.00, 4.53)
    node[midway, above=2pt, font=\scriptsize, navyB] {$k \to \infty$};

  \draw[navyB!60, thin, rounded corners=4pt, fill=white] (0.26, 0.42) rectangle (7.04, 3.45);
  \node[font=\scriptsize\bfseries, anchor=north] at (3.65, 3.38)
    {Partition $\Pi$ on $S_k$ ($\overline{\Gamma_k}^{\Zar} = H_{k,\QQ_2}$)};

  \draw[deepG, thick, rounded corners=4pt, fill=clusterG] (0.46, 1.26) rectangle (3.54, 2.74);
  \node[deepG, font=\scriptsize\bfseries, anchor=north] at (2.00, 2.68) {Non-CM cluster $\cC_\rho$};
  \filldraw[fill=deepG, draw=black] (0.96, 1.81) circle (2.3pt) node[below=2pt, font=\scriptsize] {$i_\rho$};
  \filldraw[fill=white, draw=deepG, thick] (3.02, 1.81) circle (2.3pt) node[below=2pt, font=\scriptsize] {$i$};
  \draw[->, deepG, thick] (1.10, 1.81) -- (2.88, 1.81)
    node[midway, above=1.5pt, font=\scriptsize] {$g_i,\ N = k^{o(1)}$};

  \draw[deepA, thick, rounded corners=4pt, fill=cmA] (3.76, 1.26) rectangle (6.84, 2.74);
  \node[deepA, font=\scriptsize\bfseries, anchor=north] at (5.30, 2.68) {CM cluster $\cD_\sigma$};
  \filldraw[fill=deepA, draw=black] (4.28, 1.81) circle (2.3pt) node[below=2pt, font=\scriptsize] {$j_\sigma$};
  \draw[->, deepA, thick] (4.37, 1.89) arc[start angle=-30, end angle=235, radius=0.17];
  \node[right=1pt, font=\scriptsize, deepA, align=left] at (4.49, 1.86) {$\alpha_\sigma$\\[-1pt]$a_{j_\sigma}\alpha_\sigma = \alpha_\sigma a_{j_\sigma}$};

  \node[font=\scriptsize, navyB, align=center] at (3.65, 0.84)
    {Minkowski mod-$4$ kills twisted isogenies\\[-1pt]$\implies H_k \subseteq M_{\amb}$ connected};
\end{scope}

\draw[->, very thick, navyB] (7.52, 3.00) -- (8.85, 3.00)
  node[midway, above=3pt, font=\scriptsize\bfseries, align=center] {Jet\\[-1pt]transfer};

\begin{scope}[xshift=9.25cm]
  \node[font=\bfseries\small, align=center, anchor=south] at (3.55, 6.02)
    {(b) Graph $R \subseteq W_{\CC} \times H^*$ and projection};

  \draw[thick, ->] (0.55, 2.25) -- (6.85, 2.25) node[right, font=\scriptsize\bfseries] {$W_{\CC}$};
  \draw[thick, ->] (0.55, 2.25) -- (0.55, 5.55) node[above, font=\scriptsize\bfseries] {$H^*$};

  \fill[clusterG!75, opacity=0.88]
    (1.25, 2.95) .. controls (2.55, 3.25) and (4.20, 3.70) .. (6.15, 4.25)
    -- (5.90, 5.30) .. controls (3.95, 4.80) and (2.30, 4.30) .. (1.05, 3.95) -- cycle;
  \draw[deepG, thick]
    (1.25, 2.95) .. controls (2.55, 3.25) and (4.20, 3.70) .. (6.15, 4.25)
    -- (5.90, 5.30) .. controls (3.95, 4.80) and (2.30, 4.30) .. (1.05, 3.95) -- cycle;
  \node[deepG, font=\scriptsize\bfseries] at (1.55, 4.30) {$R$};

  \draw[navyB, line width=1.4pt]
    (1.45, 3.28) .. controls (2.35, 3.52) and (3.25, 3.75) .. (4.05, 3.98);
  \node[navyB, font=\scriptsize\bfseries] at (3.62, 4.18) {$\Gamma_B$};

  \filldraw[fill=black, draw=black] (2.65, 3.60) circle (2.6pt);
  \node[above left=1pt, font=\scriptsize\bfseries] at (2.65, 3.60) {$(x, 1)$};
  \draw[black!45, densely dotted] (2.65, 3.60) -- (2.65, 2.25);
  \draw[black!45, densely dotted] (2.65, 3.60) -- (0.55, 3.60);
  \filldraw[fill=black] (2.65, 2.25) circle (1.8pt) node[below=1pt, font=\scriptsize] {$x$};
  \filldraw[fill=black] (0.55, 3.60) circle (1.8pt) node[left=1pt, font=\scriptsize] {$1$};
  \draw[navyB, line width=2.0pt] (1.60, 2.25) -- (3.80, 2.25);
  \node[navyB, font=\scriptsize, below=1pt] at (3.35, 2.25) {$B$};

  \draw[peelR, line width=1.15pt, ->]
    (4.35, 4.35) .. controls (4.10, 4.90) and (5.35, 5.05) .. (5.45, 4.55)
    .. controls (5.52, 4.15) and (4.60, 4.05) .. (4.40, 4.30);
  \filldraw[fill=peelR, draw=black] (4.35, 4.35) circle (2.0pt);
  \node[peelR, font=\scriptsize\bfseries, above=2pt] at (4.92, 5.10) {$\gamma \in \pi_1(R^\circ)$};
  \node[deepG, font=\scriptsize\bfseries, align=center] at (5.35, 3.30)
    {$J_{\var} = \prod_{i \in I_{\var}} \SL_2^{(i)}$};

  \draw[->, very thick, peelR] (3.60, 2.02) -- (3.60, 1.18);
  \node[right=6pt, font=\scriptsize\bfseries, peelR, align=left] at (3.60, 1.60)
    {$\pr : W \to W'$\\[-1pt]peels off $\mathfrak{s}_{\var}$ ($3|I_{\var}|$ dims)};

  \draw[navyB, thick, rounded corners=8pt, fill=sheetB!65] (0.10, 0.15) rectangle (7.20, 1.12);
  \node[font=\scriptsize, align=center] at (3.65, 0.82)
    {$\bullet\ x' \in W'$ with $m' = m - |I_{\var}| < m$ ($c, r$ fixed)};
  \node[deepA, font=\scriptsize\bfseries, align=center] at (3.65, 0.38)
    {Induct on $m$ to algebraic moduli $\lambda_i \in \Qbar$};
\end{scope}

\end{tikzpicture}%
}
\caption{Geometric overview of the multi-point proof mechanism (Sections~\ref{sec:sheets}--\ref{sec:monodromy}). Left: on scale-$k$ fine sheets $S_k \to x$, distinct non-isogenous curves may collapse into moving isogeny clusters $\cC_\rho$ and CM clusters $\cD_\sigma$ of subpower degree $N = k^{o(1)}$; the fixed full level-$4$ cover $\widetilde{W} \to W$ eliminates twisted isogenies so $\overline{\Gamma_k}^{\Zar} = H_{k,\QQ_2}$ stays connected, and Theorem~\ref{thm:transfer} transfers a complex admissible subgroup germ $(H^*, 1) \subseteq \Phi(W, x)$ to $x$. Right: inside $W_{\CC} \times H^*$, loops $\gamma \in \pi_1(R^\circ)$ on the Zariski closure $R$ of the analytic graph $\Gamma_B$ generate full product monodromy $J_{\var} = \prod_{i \in I_{\var}} \SL_2^{(i)}$ by Andr\'e's Normality Theorem, peeling off $\mathfrak{s}_{\var}$ under the dominant projection $\pr : W \to W'$ (matching $\pi_{\red} : M_{\amb} \twoheadrightarrow M'_{\amb}$) down to the algebraic-moduli base case (Proposition~\ref{prop:base-case}).}
\label{fig:sheet-monodromy}
\end{figure}

\section{Multi-factor geometric monodromy and proof of Theorem~\ref{thm:main1}}\label{sec:monodromy}

Throughout this section we work in the modular--exponential setting ($b_{\tot} = 0$) of Section~\ref{subsec:ambient}, with $m \ge 0$ non-CM representatives $\tau_1, \dots, \tau_m$ (Legendre moduli $\lambda_1, \dots, \lambda_m$), $c \ge 0$ CM representatives $\tau'_1, \dots, \tau'_c$ (algebraic moduli $\lambda'_j := \lambda_{m+j} \in \Qbar \setminus \{0, 1\}$, fixed endomorphisms $\alpha_j := \alpha_{m+j}^{\fix}$), and any $r \ge 0$ complex numbers $\zeta_1^0, \dots, \zeta_r^0$ linearly independent over $\QQ$ modulo $\theta\QQ$ (with $y_\nu^0 := e^{\zeta_\nu^0}$). Shrinking $W$ once over $E_0$ (retaining $x$), the subspaces $A_p = \omega_p(T_p W) \subseteq \Lie(M_{\amb})_{\CC}$ have constant dimension on $W$, so $\Phi$ maps $(W, x)$ submersively onto the smooth analytic germ $Y_x = \Phi(W, x)$.

\subsection{The graph variety \texorpdfstring{$R$}{R}, constant image \texorpdfstring{$D \subseteq A_x$}{D in Ax}, and monodromy commutators}\label{subsec:graph}

\begin{lemma}[Graph variety $R$ and algebraic connection form $\Omega$]\label{lem:graph}
Suppose $f \in \cO(W)$ is a regular function for which Theorem~\ref{thm:transfer} supplies an algebraic subgroup $H^* \subseteq M_{\amb, \CC}$ with $(H^*, 1) \subseteq Y_x$ and a tangent vector $v \in T_x W$ satisfying $\omega_x(v) \in \Lie(H^*)$ and $df_x(v) \neq 0$. Replacing $H^*$ by its identity component, assume $H^*$ is connected. Let $B \subseteq W(\CC)$ be a sufficiently small connected analytic open neighborhood of $x$ in $\Phi^{-1}(H^*)$, and let $R \subseteq W_{\CC} \times H^*$ be the complex Zariski closure of the analytic graph $\Gamma_B := \{(p, \Phi(p)) : p \in B\}$, with projections $\pi_W : R \to W_{\CC}$ and $u : R \to H^*$. Then:
\begin{enumerate}
\item $B$ is a smooth connected complex manifold through $x$ with $v \in T_x B$, and $\Phi|_B : B \to H^*$ is a holomorphic submersion onto an open neighborhood of $1 \in H^*$.
\item $R$ is an irreducible complex algebraic variety, every nonempty analytic open subset of $\Gamma_B$ is Zariski dense in $R$, and $f \circ \pi_W$ is nonconstant on $R$.
\item The $\Lie(M_{\amb})_{\CC}$-valued $1$-form $\Omega := \Ad(u)(\pi_W^*\omega - u^{-1}du)$ is algebraic on $R_{\sm}$. On any analytic open $V_{\an} \subseteq R_{\sm}$ with a holomorphic branch of $\Phi \circ \pi_W$, the map $\Psi := (\Phi \circ \pi_W) u^{-1} : V_{\an} \to M_{\amb}(\CC)$ satisfies $\Psi^{-1} d\Psi = \Omega|_{V_{\an}}$, and for the defining branch along $\Gamma_B$ we have $\Psi \equiv 1$ on $\Gamma_B$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\Phi : (W, x) \to Y_x$ is a holomorphic submersion onto $Y_x \supseteq (H^*, 1)$ with $\Phi(x) = 1$, $B = \Phi^{-1}(H^*)$ is smooth near $x$ with $T_x B = \omega_x^{-1}(\Lie H^*) \ni v$ and $\Phi|_B$ submersive onto a neighborhood of $1$ in $H^*$. By the identity theorem on the connected manifold $\Gamma_B$, the ideal of $\Gamma_B$ in $\CC[W_{\CC} \times H^*]$ is prime, so $R$ is irreducible, every nonempty analytic open of $\Gamma_B$ is Zariski dense in $R$, and $df_x(v) \neq 0$ makes $f \circ \pi_W$ nonconstant on $\Gamma_B$, hence on $R$. Algebraicity of $\omega$ and $u^{-1}du$ makes $\Omega$ algebraic on $R_{\sm}$, and differentiating $\Psi = (\Phi \circ \pi_W)u^{-1}$ gives
\[
d\Psi \;=\; (\Phi \circ \pi_W)\bigl(\pi_W^*\omega - u^{-1}du\bigr) u^{-1} \;\Longrightarrow\; \Psi^{-1} d\Psi \;=\; \Ad(u)\bigl(\pi_W^*\omega - u^{-1}du\bigr) \;=\; \Omega|_{V_{\an}},
\]
with $\Psi \equiv 1$ on $\Gamma_B$ where $u = \Phi \circ \pi_W$.
\end{proof}

\begin{lemma}[Constancy of $D = \im(\Omega)$ and inclusion $D \subseteq A_x$]\label{lem:const-D}
Let $d_0 := \max_{q \in R_{\sm}} \rk(\Omega_q)$ and let $R^\circ \subseteq R_{\sm}$ be the nonempty Zariski open locus where $\rk(\Omega_q) = d_0$. Then there exists a fixed $d_0$-dimensional Lie subalgebra $D \subseteq \Lie(M_{\amb})_{\CC}$ such that $\Omega_q(T_q R) = D$ for every $q \in R^\circ$, and $D \subseteq A_x$.
\end{lemma}

\begin{proof}
By Zariski density of $\Gamma_B$ in $R$, pick $q_0 = (p_0, u_0) \in R^\circ \cap \Gamma_B$. On a small connected neighborhood $V_{\an} \subseteq R^\circ$ of $q_0$, $d\Psi_q = (L_{\Psi(q)})_* \Omega_q$ has constant rank $d_0$, so by the holomorphic constant-rank theorem $N := \Psi(V_{\an})$ is a smooth $d_0$-dimensional submanifold of $M_{\amb}(\CC)$ through $\Psi(q_0) = 1$. Put $D := T_1 N$. For every $q \in V_{\an} \cap \Gamma_B$, $\Psi(q) = 1$ gives $\Omega_q(T_q R) = d\Psi_q(T_q R) = D$, so the algebraic Gauss map $q \mapsto \Omega_q(T_q R)$ into $\Gr(d_0, \Lie(M_{\amb})_{\CC})$ is constant on $V_{\an} \cap \Gamma_B$ and therefore constant on all of $R^\circ$. Since $T_y N = (L_y)_*(D)$ for all $y \in N$, left-invariant vector fields in $D$ are tangent to $N$ everywhere, so their Lie brackets stay tangent to $N$ at $1$, proving that $D$ is a Lie subalgebra.

For every $q = (p, u) \in R^\circ \cap \Gamma_B$, submersivity of $\Phi|_B$ gives $u^{-1}du(T_q R) \subseteq \Lie(H^*) \subseteq A_p$ and $\pi_W^*\omega_p(T_q R) \subseteq A_p$, whence $\Ad(u)^{-1}(D) \subseteq A_p$. Choosing a sequence $q_n = (p_n, u_n) \in R^\circ \cap \Gamma_B$ converging to $(x, 1)$ gives $\Ad(u_n)^{-1}(D) \to D$ and $A_{p_n} \to A_x$ in the Grassmannian, yielding $D \subseteq A_x$ by closedness of incidence.
\end{proof}

\begin{lemma}[Monodromy commutator inclusion]\label{lem:mon-comm}
Fix $q_0 = (p_0, u_0) \in R^\circ \cap \Gamma_B$. Analytic continuation of $P_1(\lambda_1), \dots, P_m(\lambda_m)$ and $\log y_1, \dots, \log y_r$ around loops $\gamma \in \pi_1(R^\circ, q_0)$ defines a monodromy representation
\[
\rho : \pi_1(R^\circ, q_0) \longrightarrow \Bigl(\prod_{i=1}^m \SL_2^{(i)}(\ZZ) \times \{I_2\}^c\Bigr) \times \ZZ^r \;\subseteq\; M_{\amb}(\QQ)
\]
via $\gamma^* P_i = P_i \rho_i(\gamma)$, $\gamma^* P'_j = P'_j$, and $\gamma^*(\log y) = \log y + \theta\, n(\gamma)$ (with $t(\rho(\gamma)) = 1$). Let $J \subseteq M_{\amb, \QQ}$ be the identity component of $\overline{\rho(\pi_1(R^\circ, q_0))}^{\Zar}$. Then
\[
[\Lie J,\, \Lie J]_{\CC} \;\subseteq\; [D,\, D] \;\subseteq\; D \;\subseteq\; A_x.
\]
\end{lemma}

\begin{proof}
On the universal cover $\widetilde{R^\circ} \to R^\circ$ based at $q_0$, let $\widetilde{\Phi}$ be the analytic continuation of $\Phi \circ \pi_W$ from $\widetilde{\Phi}(q_0) = u_0$. Since $t(\rho(\gamma)) = 1$, deck transformation gives $\gamma^*\widetilde{\Phi} = \rho(\gamma)^{-1}\widetilde{\Phi}$; because $u$ is single-valued on $R^\circ$, $\widetilde{\Psi} := \widetilde{\Phi}\cdot (u \circ \pr)^{-1}$ satisfies $\widetilde{\Psi}(q_0) = 1$, $\gamma^*\widetilde{\Psi} = \rho(\gamma)^{-1}\widetilde{\Psi}$, and $\widetilde{\Psi}^{-1} d\widetilde{\Psi} = \pr^*\Omega$. Let $K_D \subseteq M_{\amb}(\CC)$ be the connected analytic Lie subgroup generated by $\exp(D)$. Integrating $\beta(t)^{-1}\beta'(t) \in D$ along any path from $q_0$ by partitioning into local integral plaques of the involutive distribution $(L_g)_*(D)$ yields $\widetilde{\Psi}(\widetilde{R^\circ}) \subseteq K_D$, hence $\rho(\pi_1(R^\circ, q_0)) \subseteq K_D$.

Let $L := \overline{K_D}^{\Zar} \subseteq M_{\amb, \CC}$. We verify Chevalley's commutator identity $[\Lie L, \Lie L] \subseteq [D, D]$ directly: the Zariski-closed subgroup $C_L := \{g \in L : \Ad(g)(v) - v \in [D, D] \text{ for all } v \in D\}$ contains $\exp(D)$ (since $\ad(X)^k(v) \in [D, D]$ for $k \ge 1$), hence contains $K_D$ and equals $L$, giving $[\Lie L, D] \subseteq [D, D]$. Similarly $C'_L := \{g \in L : \Ad(g)(w) - w \in [D, D] \text{ for all } w \in \Lie L\}$ is a Zariski-closed subgroup of $L$ containing $\exp(D)$, hence equals $L$, giving $[\Lie L, \Lie L] \subseteq [D, D]$. Since $J_{\CC} \subseteq L$, Lemma~\ref{lem:const-D} yields $[\Lie J, \Lie J]_{\CC} \subseteq [\Lie L, \Lie L] \subseteq [D, D] \subseteq D \subseteq A_x$.
\end{proof}

\subsection{Multi-factor geometric monodromy and inductive elimination}\label{subsec:andre-induct}

Suppose $m \ge 1$ and at least one non-CM modulus is transcendental; relabeling, assume $\lambda_1 \notin \Qbar$. Apply Theorem~\ref{thm:transfer} with $f = \lambda_1$ (via Proposition~\ref{prop:sheet-incl}) and form $R, R^\circ, \Omega, D, J$ via Lemmas~\ref{lem:graph}--\ref{lem:mon-comm}. Put
\[
I_{\var} \;:=\; \bigl\{i \in \{1, \dots, m\} : \lambda_i \circ \pi_W \text{ is nonconstant on } R^\circ\bigr\}, \qquad I_{\const} \;:=\; \{1, \dots, m\} \setminus I_{\var}.
\]
By Lemma~\ref{lem:graph}(2), $1 \in I_{\var}$, so $|I_{\var}| \ge 1$.

\begin{lemma}[Full product geometric monodromy on varying non-CM factors]\label{lem:andre}
Let $J_{\var} \subseteq \prod_{i \in I_{\var}} \SL_2^{(i)}$ be the projection of $J$ to the varying non-CM blocks. Then $J_{\var} = \prod_{i \in I_{\var}} \SL_2^{(i)}$, and
\[
\mathfrak{s}_{\var} \;:=\; \bigoplus_{i \in I_{\var}} \fsl_2^{(i)} \;\times\; \{0\}^{I_{\const}} \;\times\; \{0\}^c \;\times\; \{0\}^r \;\subseteq\; A_x.
\]
\end{lemma}

\begin{proof}
For $i \in I_{\const}$ and all CM factors, the elliptic curves are constant on $R^\circ$, so $\rho_i = I_2$ and $\rho'_j = I_2$, while $\GG_a^r$ is abelian and commutes with all elliptic factors (as $t(\rho(\gamma)) = 1$). Taking commutators gives $[\Lie J, \Lie J] = [\Lie J_{\var}, \Lie J_{\var}] \times \{0\}^{I_{\const}} \times \{0\}^c \times \{0\}^r$, so once $J_{\var} = \prod_{i \in I_{\var}} \SL_2^{(i)}$ is proved, perfection $[\fsl_2, \fsl_2] = \fsl_2$ and Lemma~\ref{lem:mon-comm} yield $\mathfrak{s}_{\var} \subseteq D \subseteq A_x$.

\emph{Step 1 (Each factor projection equals $\SL_2$).} Fix $i \in I_{\var}$. The nonconstant morphism $\lambda_i \circ \pi_W : R^\circ \to \PP^1 \setminus \{0, 1, \infty\}$ maps onto a Zariski open $U_i$. Picking a smooth curve $C \subseteq R^\circ$ on which $h := \lambda_i \circ \pi_W|_C$ stays nonconstant and deleting the finite branch and boundary image from $U_i$ leaves a Zariski open $U'_i$ over which $h$ is finite \'etale. Thus $(\lambda_i \circ \pi_W)_*(\pi_1(R^\circ, q_0))$ has finite index in $\pi_1(\PP^1 \setminus \{0, 1, \infty\})$. Because the local monodromies of the Legendre family around $\lambda = 0$ and $\lambda = 1$ are opposite elementary unipotents $\smat{1}{2}{0}{1}$ and $\smat{1}{0}{-2}{1}$ in a suitable oriented basis \cite[\S4, p.~386]{LPU08}, every finite-index subgroup contains positive powers of both, whose Zariski closure contains both opposite unipotent one-parameter subgroups and therefore equals $\SL_2$. Hence $\pr_i(J_{\var}) = \SL_2$ for all $i \in I_{\var}$.

\emph{Step 2 (Derived generic Mumford--Tate group on $R^\circ$).} Consider the polarized integral variation of pure Hodge structures $\mathbb{V}_{\var} := \bigoplus_{i \in I_{\var}} \mathcal{H}_1(E_{\lambda_i}, \ZZ)$ on $R^\circ$. For each $i \in I_{\var}$, $j_{\Leg}(\lambda_i)$ is nonconstant on $R^\circ$ and hence avoids the countable set of CM $j$-invariants at a very general point. For distinct $i \neq i'$ in $I_{\var}$ and each $N \ge 1$, the regular function $\Phi_N(j_{\Leg}(\lambda_i), j_{\Leg}(\lambda_{i'}))$ cannot vanish identically on $R^\circ$, else by density it would vanish at $(x, 1) \in \Gamma_B \subseteq R$, contradicting that $\tau_1, \dots, \tau_m$ represent distinct $\GL_2^+(\QQ)$-orbits. Hence at a very general point $q \in R^\circ$, the curves $\{E_{\lambda_i(q)}\}_{i \in I_{\var}}$ are non-CM and pairwise non-isogenous, so by Lemma~\ref{lem:pure-MT} the generic Mumford--Tate group $M_{\var}$ of $\mathbb{V}_{\var}$ has derived subgroup $M_{\var}^{\mathrm{der}} = \prod_{i \in I_{\var}} \SL_2^{(i)}$.

\emph{Step 3 (Normality).} By Andr\'e's Normality Theorem \cite[\S5, Theorem~1]{And92}, the connected algebraic monodromy group $J_{\var}$ is normal in $M_{\var}^{\mathrm{der}} = \prod_{i \in I_{\var}} \SL_2^{(i)}$. Since each factor $\SL_2^{(i)}$ is geometrically almost simple and $\pr_i(J_{\var}) = \SL_2^{(i)}$ by Step~1, we obtain $J_{\var} = \prod_{i \in I_{\var}} \SL_2^{(i)}$. (Independently, by Goursat's lemma and Deligne's Theorem of the Fixed Part, any proper connected subdirect product would produce a $1$-dimensional weight-$0$ Hodge intertwiner between two distinct factors over a dense open of $R^\circ$, contradicting Step~2.)
\end{proof}

\begin{lemma}[Dominant projection and dimension reduction]\label{lem:dim-red}
In the setting of Lemma~\ref{lem:andre}, set $m' := m - |I_{\var}| < m$, delete the varying non-CM blocks $I_{\var}$ while keeping $I_{\const}$, all $c$ CM blocks, $\theta$, and all $r$ toric basis elements $\zeta_1^0, \dots, \zeta_r^0$, and form the projected reduced tuple $x'$, its locus $W'$, ambient group $M'_{\amb}$, and differential image $A'_{x'} \subseteq \Lie(M'_{\amb})_{\CC}$. Then
\[
\dim_{\CC} A_x \;=\; 3|I_{\var}| + \dim_{\CC} A'_{x'}.
\]
\end{lemma}

\begin{proof}
Forgetting $(a_i)_{i \in I_{\var}}$ while retaining $t$, $(a_i)_{i \in I_{\const}}$, $(a'_j)_{j=1}^c$, and $b_{\tor} \in \GG_a^r$ defines a surjective $\QQ$-group homomorphism $\pi_{\red} : M_{\amb} \twoheadrightarrow M'_{\amb}$ with Lie algebra kernel $\mathfrak{s}_{\var}$ of dimension $3|I_{\var}|$. Shrinking $W$ over $E_0$, the dominant coordinate projection $\pr : W \to W'$ in characteristic zero is smooth at the generic point $x$, so $d(\pr)_x : T_x W \twoheadrightarrow T_{x'} W'$ is surjective. By functoriality $d(\pi_{\red})_1 \circ \omega_x = \omega'_{x'} \circ d(\pr)_x$, $d(\pi_{\red})_1$ maps $A_x$ surjectively onto $A'_{x'}$ with kernel $\mathfrak{s}_{\var} \subseteq A_x$ (Lemma~\ref{lem:andre}), giving $\dim_{\CC} A_x = 3|I_{\var}| + \dim_{\CC} A'_{x'}$.
\end{proof}

\subsection{Fixed-algebraic-moduli base case}\label{subsec:base-case}

\begin{proposition}[Fixed-algebraic-moduli base case]\label{prop:base-case}
Suppose all moduli $\lambda_1, \dots, \lambda_m, \lambda'_1, \dots, \lambda'_c \in \Qbar \setminus \{0, 1\}$ are algebraic (with $m, c, r \ge 0$ and $\theta, \zeta_1^0, \dots, \zeta_r^0$ linearly independent over $\QQ$). Then $\dim_{\CC} A_x = 3m + c + 1 + r = \dim M_{\amb}$.
\end{proposition}

\begin{proof}
When $m = c = 0$, $\dim_{\CC} A_x = 1 + r$ is \textup{(S)} Theorem~1.5 applied to $(\theta, \zeta_1^0, \dots, \zeta_r^0)$. Assume henceforth $N_{\mathrm{ell}} = m + c \ge 1$, so $A := \prod_{i=1}^m E_{\lambda_i} \times \prod_{j=1}^c E_{\lambda'_j}$ is a fixed abelian variety over a number field $E_0$ with $\MT(A) = G_{\amb}$ by Lemma~\ref{lem:pure-MT}. We induct on $r \ge 0$.

\emph{Case 1: All toric endpoints $y_1^0, \dots, y_r^0 \in \Qbar^\times$ are algebraic (including $r = 0$).} Enlarge $E_0$ so $y_1^0, \dots, y_r^0 \in E_0^\times$, and form the split $1$-motive $M := [0 \to A] \oplus M_{\tor}$ over $E_0$, where $M_{\tor} := [\ZZ^r \xrightarrow{\phi} \GG_m]$, $\phi(e_\nu) = y_\nu^0$. On $\operatorname{gr}^W H_1(M)$, $\MT(M)$ projects onto $\MT(A) = G_{\amb}$, and on $M_{\tor}$, multiplicative independence of $y_\nu^0$ modulo torsion gives $\MT(M_{\tor}) = \GG_m \ltimes \GG_a^r$ via \textup{(S)} Lemma~3.1 and \textup{(MT)} Theorem~1.2. Since $M$ is a direct sum, $K := \ker(\MT(M) \to G_{\amb}) \subseteq \GG_a^r$. By Lemma~\ref{lem:levi} applied to $\MT(M) \subseteq G_{\amb} \ltimes \GG_a^r$, the quotient image of $G_{\amb}$ in $\GG_m \ltimes (\QQ^r/K)$ is conjugate to the $1$-dimensional subgroup $\GG_m$; since $\MT(M)$ surjects onto $\MT(M_{\tor}) = \GG_m \ltimes \GG_a^r$, this forces $\QQ^r/K = 0$, hence $\MT(M) = G_{\amb} \ltimes \GG_a^r = M_{\amb}$. By \textup{(MT)} Theorem~1.2, the connected $2$-adic Galois image $G_2(M)$ on $H_1(M)_{\QQ_2}$ has dimension $3m + c + 1 + r$.

Realize the compatibly presented dual system at $\Spec E_0$,
\[
\mathcal{H}_0 \;:=\; H^1(A) \;\oplus\; \QQ(-1) \;\oplus\; \bigoplus_{\nu=1}^r H^1\bigl(\GG_m, \{1, y_\nu^0\}\bigr),
\]
in \textup{(M)} \S8.1. As $\mathcal{H}_0^\vee$ and $H_1(M)$ record the exact same pure blocks, multiplier, and $r$ Kummer translations faithfully, they have identical $2$-adic Galois-image dimension $3m + c + 1 + r$ and comparison field generated over $\Qbar$ by $(P_1^0, \dots, P_m^0, (P'_1)^0, \dots, (P'_c)^0, \theta, \zeta_1^0, \dots, \zeta_r^0)$. Applying \textup{(M)} Theorem~7.3 to $\mathcal{H}_0$ over $E_0$ yields $\trdeg_{\Qbar} \Qbar((P_i^0), \allowbreak ((P'_j)^0), \theta, (\zeta_\nu^0)) \ge 3m + c + 1 + r$. Because all $\lambda_i, \lambda'_j, y_\nu$ are constant on $W_0$, $\Phi : W_0 \to M_{\amb}(\CC)$ is an affine-linear embedding (and remains a local immersion on the finite \'etale level-$4$ cover $W$), so $\dim_{\CC} A_x = \dim W \ge 3m + c + 1 + r = \dim M_{\amb}$, proving equality.

\emph{Case 2: At least one $y_\nu^0$ is transcendental ($r \ge 1$).} Assume for contradiction that $\dim_{\CC} A_x < 3m + c + 1 + r$ for a minimal $r \ge 1$, and relabel so $y_1^0 \notin \Qbar$.

\emph{Step 2a.} We claim $(0, \mathbf{m}) \notin A_x$ for every $\mathbf{m} \in \QQ^r \setminus \{0\}$. Otherwise choose an $(r-1) \times r$ integer matrix $L$ of rank $r - 1$ with $L\mathbf{m} = 0$, and project to $(\tilde{\zeta}^0, \tilde{y}^0) := (L\zeta^0, (y^0)^L)$. The entries $\theta, \tilde{\zeta}_1^0, \dots, \tilde{\zeta}_{r-1}^0$ remain $\QQ$-linearly independent, and the dominant projection $\pi_L : M_{\amb} \twoheadrightarrow G_{\amb} \ltimes \GG_a^{r-1}$ has differential kernel $\CC \cdot (0, \mathbf{m}) \subseteq A_x$. Generic smoothness of $W \to W_L$ yields $\dim_{\CC} A_{L, x_L} \le \dim_{\CC} A_x - 1 < 3m + c + 1 + (r - 1)$, contradicting Case~1 (if every $\tilde{y}_\mu^0 \in \Qbar^\times$, in particular when $r = 1$) or minimality of $r$ in Case~2.

\emph{Step 2b.} Applying Proposition~\ref{prop:sheet-incl} and Theorem~\ref{thm:transfer} with $f = y_1$ yields $(H^*, v)$ and the graph closure $R \subseteq W_{\CC} \times H^*$, open $R^\circ$, form $\Omega$, and constant subspace $D \subseteq A_x$ (Lemmas~\ref{lem:graph}--\ref{lem:const-D}). Write $u = (g_u, b_u) : R \to H^*$ with determinant $t_u = t(g_u)$. Because all moduli $\lambda_i, \lambda'_j$ are constant on $W$, the period block $P_A$ and $\theta$ are constants on $W_{\CC} \times H^*$. Equality $\Phi = u$ on the Zariski-dense manifold $\Gamma_B \subseteq R$ therefore forces $T = P_A g_u$ and $t_{\cand} = \theta t_u$ identically on $R$. Hence the pure components of $\pi_W^*\omega$ and $u^{-1}du$ cancel on $R_{\sm}$, and since $\Ad(g_u, b_u)$ acts on $\{0\} \times \CC^r$ as multiplication by $t_u$, we obtain
\[
\Omega \;=\; \Ad(u)\bigl(\pi_W^*\omega - u^{-1}du\bigr) \;=\; \Bigl(0,\; \frac{d\tilde{z} - dy/y}{\theta} - db_u\Bigr).
\]
Let $\overline{R}$ be a normal projective model of $R$. Since $y_1 \circ \pi_W$ is nonconstant on $R$ (Lemma~\ref{lem:graph}(2)), there exists a prime divisor $\Sigma \subset \overline{R}$ with $\ord_\Sigma(y_1) \neq 0$; set $\mathbf{m} := (\ord_\Sigma(y_\nu))_{\nu=1}^r \in \ZZ^r \setminus \{0\}$. Along a smooth complex disk $\mathbb{D} \subset \overline{R}$ meeting $\Sigma$ transversely at a general smooth point with local coordinate $\xi$ ($\xi = 0$ on $\Sigma$), $d\tilde{z}_\nu$ and $db_{u,\nu}$ are exact meromorphic differentials with zero residue at $\xi = 0$, whereas $\Res_{\xi = 0}((dy_\nu/y_\nu)|_{\mathbb{D}}) = m_\nu$. Hence
\[
\Res_{\xi = 0}\bigl(-\theta\,\Omega|_{\mathbb{D}}\bigr) \;=\; (0, \mathbf{m}).
\]
Every linear functional on $\Lie(M_{\amb})_{\CC}$ annihilating $D$ kills $-\theta\,\Omega$ on $R^\circ$ (Lemma~\ref{lem:const-D}), hence on $\mathbb{D}$, and therefore annihilates $(0, \mathbf{m})$. Thus $(0, \mathbf{m}) \in D \subseteq A_x$, contradicting Step~2a.
\end{proof}

\subsection{Completion of the proof of Theorem~\ref{thm:main1}}\label{subsec:proof-main1}

\begin{theorem}[Full differential rank]\label{thm:full-rank}
Let $(\tau_1, \dots, \tau_m;\allowbreak \tau'_1, \dots, \tau'_c;\allowbreak \zeta_1^0, \dots, \zeta_r^0)$ be any reduced tuple ($m, c, r \ge 0$, with $\zeta_1^0, \dots, \zeta_r^0$ linearly independent over $\QQ$ modulo $\theta\QQ$, including $r = 0$). Then the left logarithmic differential $\omega_x : T_x W \to \Lie(M_{\amb})_{\CC}$ is surjective:
\[
\dim_{\CC} A_x \;=\; 3m + c + 1 + r \;=\; \dim M_{\amb}.
\]
Equivalently, the $3m + c + 1 + r$ coordinate $1$-forms of $\omega_x$ are $\CC$-linearly independent in $\Omega^1_{\CC/\Qbar}$.
\end{theorem}

\begin{proof}
Induct on $m \ge 0$ (for arbitrary $c, r \ge 0$). If $m = 0$, or if all non-CM moduli $\lambda_1, \dots, \lambda_m$ are algebraic, Proposition~\ref{prop:base-case} gives $\dim_{\CC} A_x = 3m + c + 1 + r$. Otherwise, relabeling so $\lambda_1 \notin \Qbar$, Lemma~\ref{lem:andre} gives $|I_{\var}| \ge 1$ and Lemma~\ref{lem:dim-red} yields $\dim_{\CC} A_x = 3|I_{\var}| + \dim_{\CC} A'_{x'}$ with $m' = m - |I_{\var}| < m$. The induction hypothesis gives $\dim_{\CC} A'_{x'} = 3m' + c + 1 + r$, whence $\dim_{\CC} A_x = 3m + c + 1 + r$. Equivalence with $\CC$-linear independence in $\Omega^1_{\CC/\Qbar}$ follows because $\CC/E_0(x)$ is separable, so tangent vectors in $T_x W$ are precisely restrictions of $\Qbar$-derivations of $\CC$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main1}]
Given arbitrary $\tau_1, \dots, \tau_n \in \HH$ and $z_1, \dots, z_s \in \CC$, form the reduced tuple $x$ and its $E_0$-locus $W$ of Section~\ref{subsec:ambient}. Since $\overline{K_{\mathrm{full}}} = \overline{K_{\red}}$ (by Lemmas~\ref{lem:per-eis} and~\ref{lem:orbit-inv}), Theorem~\ref{thm:full-rank} yields
\[
\trdeg_{\Qbar} K_{\mathrm{full}} \;=\; \trdeg_{\Qbar} K_{\red} \;=\; \dim W \;=\; \dim_{\CC} T_x W \;\ge\; \dim_{\CC} A_x \;=\; 3m + c + 1 + r. \qedhere
\]
\end{proof}

\section{Multi-point Modular Schanuel, Bertrand's conjectures, and pointwise algebraic \texorpdfstring{$E_2$}{E2}}\label{sec:headline}

We now deduce Theorems~\ref{thm:main2}--\ref{thm:main4} and Corollaries~\ref{cor:five-constants} and~\ref{cor:e2-zeros} from Theorem~\ref{thm:main1} (and Theorem~\ref{thm:full-rank}).

\subsection{Ramanujan derivative conversion and modular polynomials for \texorpdfstring{$F_M$}{FM}}\label{subsec:ramanujan}

\begin{lemma}[Exact Ramanujan derivative conversion]\label{lem:ramanujan}
Whenever $\tau \in \HH$ satisfies $j(\tau) \notin \{0, 1728\}$ (equivalently, $j'(\tau) \neq 0$, which holds at every non-CM point), set $\mu_j := -j'(\tau)/j(\tau) = \theta E_6(\tau)/E_4(\tau) \neq 0$ and $\nu_j := -Dj(\tau)/j(\tau) = E_6(\tau)/\allowbreak E_4(\tau) \neq 0$. Then
\[
\theta^2 E_4(\tau) = \frac{\mu_j^2 j(\tau)}{j(\tau) - 1728}, \qquad
\theta^3 E_6(\tau) = \mu_j\bigl(\theta^2 E_4(\tau)\bigr), \qquad
\theta E_2(\tau) = \frac{6 j''(\tau)}{j'(\tau)} + \frac{3\theta^2 E_4(\tau)}{\mu_j} + 4\mu_j,
\]
and identically with $(j, j', j'', \mu_j, \theta)$ replaced by $(J(q(\tau)), DJ(q(\tau)), D^2 J(q(\tau)), \nu_j, 1)$. Consequently,
\begin{align*}
\QQ\bigl(j(\tau), j'(\tau), j''(\tau)\bigr) &= \QQ\bigl(\theta E_2(\tau), \theta^2 E_4(\tau), \theta^3 E_6(\tau)\bigr), \\
\QQ\bigl(J(q(\tau)), DJ(q(\tau)), D^2 J(q(\tau))\bigr) &= \QQ\bigl(E_2(\tau), E_4(\tau), E_6(\tau)\bigr).
\end{align*}
\end{lemma}

\begin{proof}
Ramanujan's differential system reads $DE_2 = (E_2^2 - E_4)/12$, $DE_4 = (E_2 E_4 - E_6)/3$, $DE_6 = (E_2 E_6 - E_4^2)/2$, whence $D\Delta = E_2\Delta$. Away from $j = 0$ ($E_4 = 0$) and $j = 1728$ ($E_6 = 0$), logarithmic differentiation of $j = E_4^3/\Delta$ (recalling $\Delta = (E_4^3 - E_6^2)/1728$) gives $Dj/j = 3DE_4/E_4 - D\Delta/\Delta = -E_6/E_4 \neq 0$, confirming $\nu_j = E_6/E_4$ and $\mu_j = \theta\nu_j$. Since $j/(j - 1728) = E_4^3/E_6^2$, we obtain $E_4 = \nu_j^2 j/(j - 1728)$ and $E_6 = \nu_j E_4$. Differentiating $Dj = -j E_6/E_4$ logarithmically yields
\[
\frac{D^2 j}{Dj} \;=\; -\frac{E_6}{E_4} + \frac{E_2 E_6 - E_4^2}{2 E_6} - \frac{E_2 E_4 - E_6}{3 E_4} \;=\; \frac{1}{6} E_2 - \frac{1}{2}\frac{E_4}{\nu_j} - \frac{2}{3}\nu_j,
\]
solving for $E_2$ and (multiplying by $\theta$) for $\theta E_2$. The reverse rational inclusions follow immediately from $j = 1728 E_4^3/(E_4^3 - E_6^2)$ and the displayed derivative formulas.
\end{proof}

\begin{lemma}[Modular polynomial for $F_M$ and CM $E_2$-algebraicity]\label{lem:FM}
Let $M = \smat{a}{b}{c_M}{d} \in \GL_2^+(\QQ)$ have determinant $\det M = ad - b c_M > 0$, and define on $\HH$ the holomorphic function
\[
F_M(\tau) \;:=\; \frac{(\det M)\, E_2(M\tau)}{(c_M\tau + d)^2} - E_2(\tau) - \frac{12 c_M}{\theta(c_M\tau + d)}.
\]
\begin{enumerate}
\item $F_M(\tau) = \theta^{-1}\frac{d}{d\tau}\log((\Delta|_{12} M)(\tau)/\Delta(\tau))$, where $(\Delta|_{12} M)(\tau) := (\det M)^6 (c_M\tau + d)^{-12}\Delta(M\tau)$. For every $\gamma \in \SL_2(\ZZ)$, $F_M|_2 \gamma = F_{M\gamma}$, and for every $\delta \in \SL_2(\ZZ)$ and $\alpha \in \QQ_{>0}$, $F_{\alpha\delta M} \equiv F_M$.
\item Let $\Gamma_M := M^{-1}\SL_2(\ZZ)M \cap \SL_2(\ZZ)$ (of finite index $D := [\SL_2(\ZZ) : \Gamma_M]$) with right coset representatives $\gamma_1, \dots, \gamma_D \in \SL_2(\ZZ)$ ($\gamma_1 = I$). Then $F_{M\gamma_\ell}$ depends only on $\Gamma_M\gamma_\ell$, and
\[
P_M(X; \tau) \;:=\; \prod_{\ell=1}^D \bigl(X - F_{M\gamma_\ell}(\tau)\bigr) \;=\; X^D + \sum_{k=1}^D (-1)^k e_k\bigl(E_4(\tau), E_6(\tau)\bigr)\, X^{D-k}
\]
has coefficients $e_k \in \Qbar[Y_4, Y_6]$ weighted homogeneous of weight $2k$ (with $\deg Y_4 = 4, \deg Y_6 = 6$). In particular, $e_k(0, 0) = 0$ for all $1 \le k \le D$, and $F_M(\tau) \in \overline{\Qbar(E_4(\tau), E_6(\tau))}$.
\item If $\tau \in \HH$ is a CM point, then $\trdeg_{\Qbar}\Qbar(E_4(\tau), E_6(\tau)) \le 1$, and $E_2(\tau) \in \overline{\Qbar(\pi, E_4(\tau), E_6(\tau))}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\Delta'/\Delta = \theta E_2$ and $d(M\tau)/d\tau = (\det M)/(c_M\tau + d)^2$, applying $\theta^{-1} d/d\tau$ to $\log(f_M(\tau))$ with $f_M := (\Delta|_{12} M)/\Delta$ yields $F_M$. Modularity of $\Delta$ gives $f_M(\gamma\tau) = f_{M\gamma}(\tau)$, so the chain rule gives $F_M|_2 \gamma = F_{M\gamma}$, and $\Delta|_{12}(\alpha\delta M) = \Delta|_{12} M$ gives $F_{\alpha\delta M} \equiv F_M$.

(2) For $\gamma' \in \Gamma_M$, writing $M\gamma' = \delta M$ with $\delta \in \SL_2(\ZZ)$ gives $F_{M\gamma'\gamma} = F_{M\gamma}$ by (1). Each $F_{M\gamma_\ell}$ is holomorphic on $\HH$; rescaling by $\alpha \in \QQ_{>0}$ into $\Mat_{2\times 2}(\ZZ)$ and left-reducing by $\delta \in \SL_2(\ZZ)$ to upper-triangular form $\smat{a'}{b'}{0}{d'}$ ($a', d' \in \ZZ_{>0}$) yields
\[
F_{M\gamma_\ell}(\tau) \;=\; \frac{a'}{d'} E_2\!\left(\frac{a'\tau + b'}{d'}\right) - E_2(\tau) \;=\; \left(\frac{a'}{d'} - 1\right) - 24\frac{a'}{d'}\sum_{n\ge 1} \sigma_1(n)\xi_{d'}^{b'n} q(\tau)^{a'n/d'} + 24\sum_{n\ge 1}\sigma_1(n) q(\tau)^n,
\]
with $\xi_{d'} = e^{2\pi i/d'} \in \Qbar$. Right multiplication by $\SL_2(\ZZ)$ permutes the cosets, so each elementary symmetric function $e_k(\tau)$ is a holomorphic modular form of weight $2k$ for $\SL_2(\ZZ)$ with algebraic $q$-expansion at $\infty$. By $M_*(\SL_2(\ZZ)) = \CC[E_4, E_6]$ and the $q$-expansion principle, $e_k \in \Qbar[E_4, E_6]$ is weighted homogeneous of weight $2k > 0$, giving $e_k(0, 0) = 0$ and integrality of $F_M(\tau)$ over $\Qbar[E_4(\tau), E_6(\tau)]$.

(3) At a CM point $\tau$ with minimal polynomial $\tau^2 + u\tau + v = 0$ ($u, v \in \QQ$, $v > 0$), $j(\tau) \in \Qbar$ immediately gives $\trdeg_{\Qbar}\Qbar(E_4(\tau), E_6(\tau)) \le 1$. Taking $M = \smat{-u}{-v}{1}{0} \in \GL_2^+(\QQ)$ ($\det M = v$, $c_M = 1$, $M\tau = \tau$) in (2) gives
\[
F_M(\tau) \;=\; \left(\frac{v}{\tau^2} - 1\right) E_2(\tau) - \frac{12}{\theta\tau} \;\in\; \overline{\Qbar\bigl(E_4(\tau), E_6(\tau)\bigr)}.
\]
Since $\tau \notin \RR$ and $v > 0$, $v/\tau^2 - 1 \in \Qbar^\times$ is nonzero, placing $E_2(\tau) \in \overline{\Qbar(\pi, E_4(\tau), E_6(\tau))}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main2} (Full multi-point MSCD and MSC)}\label{subsec:proof-main2}

\begin{proof}[Proof of Theorem~\ref{thm:main2}]
If $m = c^* = 0$, both assertions are trivial. Assume $m + c^* \ge 1$ and extract a subtuple consisting of $m$ non-CM orbit representatives $\tau_1, \dots, \tau_m$ and $c^*$ CM field representatives $\tau'_1, \dots, \tau'_{c^*}$ with $j(\tau'_b) \notin \{0, 1728\}$. Applying Theorem~\ref{thm:full-rank} with empty toric list ($r = 0$) and Lemma~\ref{lem:per-eis} gives
\[
\trdeg_{\Qbar} \Qbar\!\Bigl(\pi,\; \bigl\{\tau_a, E_2(\tau_a), E_4(\tau_a), E_6(\tau_a)\bigr\}_{a=1}^m,\; \bigl\{\tau'_b, E_2(\tau'_b), E_4(\tau'_b), E_6(\tau'_b)\bigr\}_{b=1}^{c^*}\Bigr) \;\ge\; 3m + c^* + 1.
\]
Since every representative has $j(\tau) \notin \{0, 1728\}$, Lemma~\ref{lem:ramanujan} shows that the field $L_{\mathrm{MSCD}} := \allowbreak \Qbar(\{\tau_a,\allowbreak j(\tau_a),\allowbreak j'(\tau_a),\allowbreak j''(\tau_a)\}_{a=1}^m,\allowbreak \{\tau'_b,\allowbreak j(\tau'_b),\allowbreak j'(\tau'_b),\allowbreak j''(\tau'_b)\}_{b=1}^{c^*})$ contains $\theta E_2(\tau), \theta^2 E_4(\tau), \theta^3 E_6(\tau)$ for every representative $\tau$. Adjoining the single generator $\pi$ recovers all $E_2, E_4, E_6$, so $\trdeg_{\Qbar} L_{\mathrm{MSCD}}(\pi) \ge 3m + c^* + 1$ and therefore $\trdeg_{\Qbar} L_{\mathrm{MSCD}} \ge 3m + c^*$. The $q$-derivative inequality follows identically from $\QQ(J, DJ, D^2 J) = \QQ(E_2, E_4, E_6)$ in Lemma~\ref{lem:ramanujan}.

For (b), apply part~(a) to the $m$ non-CM representatives alone ($c^* = 0$) to obtain
\[
\trdeg_{\Qbar}\Qbar\bigl(\{\tau_a, j(\tau_a), j'(\tau_a), j''(\tau_a)\}_{a=1}^m\bigr) \;\ge\; 3m,
\]
and drop the $2m$ derivatives $\{j'(\tau_a), j''(\tau_a)\}_{a=1}^m$ to conclude $\trdeg_{\Qbar}\Qbar(\tau_1, \dots, \tau_n, j(\tau_1), \dots, j(\tau_n)) \ge 3m - 2m = m$.
\end{proof}

\begin{remark}[Relation to Modular Existential Closedness]\label{rem:mec}
Theorem~\ref{thm:main2} supplies the arithmetic half of Zilber's model-theoretic program for the modular $j$-function, complementing Aslanyan's proof of reflected-graph Modular Existential Closedness \cite{Asl26} on $\HH \cup \HH^-$ (for explicit relative bounds over arbitrary finitely generated subfields $F \subset \CC$, see Open Question~\ref{oq:strong-msc}).
\end{remark}

\subsection{Proof of Theorem~\ref{thm:main3} and Corollary~\ref{cor:five-constants} (Bertrand's conjectures and five constants)}\label{subsec:proof-main3}

\begin{proof}[Proof of Theorem~\ref{thm:main3}]
\emph{(a)} By Theorem~\ref{thm:main1} applied to $(\tau_1, \dots, \tau_m, \tau'_1, \dots, \tau'_c)$ with toric rank $r$, the field
\[
L := \Qbar\Bigl(\pi,\; \bigl\{\tau_a, q(\tau_a), E_2(\tau_a), E_4(\tau_a), E_6(\tau_a)\bigr\}_{a=1}^m,\; \bigl\{\tau'_b, q(\tau'_b), E_2(\tau'_b), E_4(\tau'_b), E_6(\tau'_b)\bigr\}_{b=1}^c\Bigr)
\]
has $\trdeg_{\Qbar} L \ge 3m + c + 1 + r$. Since every $\tau_a, \tau'_b \in \Qbar$, every $q(\tau_a), q(\tau'_b)$ is algebraic over $\Qbar(e^{2\pi i\tilde{\tau}_1},\allowbreak \dots,\allowbreak e^{2\pi i\tilde{\tau}_r})$, and for each CM point $\tau'_b$ Lemma~\ref{lem:FM}(3) shows $E_4(\tau'_b), E_6(\tau'_b) \in \overline{\Qbar(\mathcal{E}_b)}$ and $E_2(\tau'_b) \in \overline{\Qbar(\pi, \mathcal{E}_b)}$. Hence $L$ is algebraic over the subfield generated by the $3m + c + 1 + r$ listed numbers, forcing them to be algebraically independent over $\Qbar$. The final claim for $\{j(\tau_a), j'(\tau_a), j''(\tau_a)\}_{a=1}^m$ follows directly from Theorem~\ref{thm:main2}(a) (with $c^* = 0$) since $\tau_1, \dots, \tau_m \in \Qbar$.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\small]

\begin{scope}[xshift=0cm]
  \def\s{1.22}
  \node[font=\bfseries\small, align=center, anchor=south] at (2.0*\s, 4.55*\s)
    {(a) Positive log-modulus quadrant\\[-1pt]{\scriptsize $(x_1, x_2) = (-\log|q_1|, -\log|q_2|)$}};

  \fill[indepG] (0,0) rectangle (4*\s, 4*\s);

  \draw[twistR, line width=1.55pt] (0,0) -- (4*\s, 4*\s);
  \draw[rayB, line width=1.05pt] (0,0) -- (4*\s, 2*\s);
  \draw[rayB, line width=1.05pt] (0,0) -- (2*\s, 4*\s);
  \draw[rayB!80, line width=0.85pt] (0,0) -- (4*\s, 1.333*\s);
  \draw[rayB!80, line width=0.85pt] (0,0) -- (1.333*\s, 4*\s);
  \draw[rayB!75, line width=0.8pt] (0,0) -- (4*\s, 2.667*\s);
  \draw[rayB!75, line width=0.8pt] (0,0) -- (2.667*\s, 4*\s);

  \node[rayB!90, font=\scriptsize, rotate=71.5, anchor=south] at (0.85*\s, 2.55*\s) {$3x_1=x_2$};
  \node[rayB, font=\scriptsize, rotate=63.4, anchor=south] at (1.35*\s, 2.72*\s) {$2x_1=x_2$};
  \node[rayB!85, font=\scriptsize, rotate=56.3, anchor=south] at (1.92*\s, 2.90*\s) {$3x_1=2x_2$};
  \node[twistR, font=\scriptsize\bfseries, rotate=45, anchor=south] at (2.55*\s, 2.58*\s) {$x_1=x_2\ (\text{see (b)})$};

  \node[rayB, font=\scriptsize, anchor=west] at (4*\s+0.08, 2.667*\s) {$2x_1=3x_2\ (s=6e^2)$};
  \node[rayB, font=\scriptsize, anchor=west] at (4*\s+0.08, 2.00*\s) {$x_1=2x_2\ (s=2e^2)$};
  \node[rayB, font=\scriptsize, anchor=west] at (4*\s+0.08, 1.333*\s) {$x_1=3x_2\ (s=3e^2)$};

  \draw[thick, -{Stealth[length=5pt]}] (0,0) -- (4.22*\s, 0) node[right, font=\footnotesize] {$x_1$};
  \draw[thick, -{Stealth[length=5pt]}] (0,0) -- (0, 4.22*\s) node[above, font=\footnotesize] {$x_2$};
  \draw[thick] (0,0) rectangle (4*\s, 4*\s);
  \foreach \k in {1,2,3,4} {
    \draw[thick] (\k*\s, 0) -- (\k*\s, -0.09) node[below, font=\scriptsize] {$\k$};
    \draw[thick] (0, \k*\s) -- (-0.09, \k*\s) node[left, font=\scriptsize] {$\k$};
  }

  \node[deepG, font=\scriptsize\bfseries, align=center, anchor=north] at (2.0*\s, -0.48)
    {Off rational rays ($x_2/x_1 \notin \QQ$): $J(q_1), J(q_2)$ always alg.\ independent\\[-1pt]
     {\normalfont\color{black!75}On ray $ax_1=bx_2$: unique relation $\Phi_{e^2 ab}(X,Y)=0$ iff $\xi=q_1^a/q_2^b$ has exact order $e$}};
\end{scope}

\begin{scope}[xshift=11.95cm, yshift=2.45cm]
  \def\R{1.72}
  \node[font=\bfseries\small, align=center, anchor=south] at (0, 3.12)
    {(b) Phase $\xi = q_1^a/q_2^b \in S^1$\\[-1pt]{\scriptsize on ray $a x_1 = b x_2$ (shown for $a=b=1$, \textcolor{twistR}{$x_1=x_2$})}};

  \draw[black!25, thin] (-\R-0.20, 0) -- (-\R, 0) (\R, 0) -- (\R+0.20, 0);
  \draw[black!25, thin] (0, -\R-0.20) -- (0, -\R) (0, \R) -- (0, \R+0.20);

  \fill[indepG!55] (0,0) circle (\R);
  \draw[deepG, line width=2.0pt] (0,0) circle (\R);

  \filldraw[fill=twistR, draw=black, thick] (\R, 0) circle (3.4pt);
  \node[right=5pt, font=\scriptsize, align=left] at (\R, 0) {$\xi = 1\ (e=1)$\\[-1pt]$\Phi_1(X,Y)=X-Y=0$};

  \filldraw[fill=twistR, draw=black, thick] (-\R, 0) circle (3.4pt);
  \node[left=5pt, font=\scriptsize, align=right] at (-\R, 0) {$\xi = -1\ (e=2)$\\[-1pt]$\Phi_4(X,Y)=0$};

  \filldraw[fill=twistR, draw=black, thick] (120:\R) circle (3.4pt);
  \node[anchor=east, font=\scriptsize, align=right] at ($(120:\R)+(-0.18,0.14)$) {$\xi = e^{2\pi i/3}\ (e=3)$\\[-1pt]$\Phi_9(X,Y)=0$};

  \filldraw[fill=twistR, draw=black, thick] (240:\R) circle (3.4pt);
  \node[anchor=east, font=\scriptsize, align=right] at ($(240:\R)+(-0.18,-0.14)$) {$\xi = e^{4\pi i/3}\ (e=3)$\\[-1pt]$\Phi_9(X,Y)=0$};

  \filldraw[fill=twistR, draw=black, thick] (90:\R) circle (3.4pt);
  \node[above=5pt, font=\scriptsize, align=center] at (90:\R) {$\xi = i\ (e=4)$\\[-1pt]$\Phi_{16}(X,Y)=0$};

  \filldraw[fill=twistR, draw=black, thick] (270:\R) circle (3.4pt);
  \node[below=5pt, font=\scriptsize, align=center] at (270:\R) {$\xi = -i\ (e=4)$\\[-1pt]$\Phi_{16}(X,Y)=0$};

  \node[deepG, font=\scriptsize\bfseries, align=center] at (0, 0)
    {Non-torsion $\xi \notin \mu_\infty$:\\[-1pt]$J(q_1), J(q_2)$ still\\[-1pt]alg.\ independent};

  \node[font=\scriptsize, anchor=north] at (0, -2.93)
    {\textcolor{deepG}{\textbf{Green}} = alg.\ independent \quad \textcolor{twistR}{\textbf{Crimson}} = $\Phi_{e^2 ab}(X,Y)=0$};
\end{scope}

\end{tikzpicture}%
}
\caption{Exact classification of algebraic relations $P(J(q_1), J(q_2)) = 0$ for algebraic nomes $0 < |q_1|, |q_2| < 1$ (Theorem~\ref{thm:main3}(c), Bertrand's Conjecture~3.25 \cite{Wal04}). Left: in the positive log-modulus quadrant $(x_1, x_2) = (-\log|q_1|, -\log|q_2|)$, every off-ray point ($x_2/x_1 \notin \QQ$) gives full algebraic independence. Right: along a rational ray $a x_1 = b x_2$ ($\gcd(a, b) = 1$), $J(q_1)$ and $J(q_2)$ remain algebraically independent whenever $\xi = q_1^a/q_2^b \in S^1$ is not a root of unity, and satisfy the unique irreducible relation $\Phi_{e^2 a b}(J(q_1), J(q_2)) = 0$ when $\xi$ has exact multiplicative order $e \ge 1$ (illustrated for $a = b = 1$, where $q_2 = -q_1$ jumps to level $s = 4$ and $q_2 = e^{2\pi i/3} q_1$ jumps to $s = 9$).}
\label{fig:bertrand-quadrant}
\end{figure}

\emph{(b)} Set $\tau_i := \log q_i / \theta \in \HH$ ($1 \le i \le m$), so $q(\tau_i) = q_i$ and $\widehat{E}_k(q_i) = E_k(\tau_i)$. We first deduce from \textup{(S)} Theorem~1.5 that $\tau_1, \dots, \tau_m$ are automatically non-CM and pairwise non-isogenous:
\begin{itemize}
\item Since $0 < |q_i| < 1$, $\theta$ and $\log q_i$ are $\QQ$-linearly independent with algebraic exponentials $1, q_i \in \Qbar^\times$; \textup{(S)} Theorem~1.5 gives $\trdeg_{\Qbar}\Qbar(\theta, \log q_i) = 2$, so $\tau_i = \log q_i / \theta$ is transcendental (hence non-CM).
\item For any $i < j$, pairwise multiplicative independence of $q_i, q_j$ forces $\theta, \log q_i, \log q_j$ to be $\QQ$-linearly independent, so \textup{(S)} Theorem~1.5 yields $\trdeg_{\Qbar}\Qbar(\theta, \log q_i, \log q_j) = 3$. Dropping $\theta$ leaves $\trdeg_{\Qbar}\Qbar(\tau_i, \tau_j) \ge 2$, precluding any M\"obius relation $\tau_j = M\tau_i$ ($M \in \GL_2^+(\QQ)$).
\end{itemize}
Furthermore, $\dim_{\QQ}\spanQ_{\QQ}(1, \tau_1, \dots, \tau_m) - 1 = \rk_{\ZZ}\langle q_1, \dots, q_m\rangle = r$, and every $\tau_j = \log q_j/\theta$ lies in $\QQ(\theta, \log q_{i_1}, \dots, \log q_{i_r})$ while $q_1, \dots, q_m \in \Qbar$. Theorem~\ref{thm:main1} (with $m$ non-CM orbits, $c = 0$, toric rank $r$) therefore yields transcendence degree at least $3m + 1 + r$ for the $3m + 1 + r$ listed numbers, proving their algebraic independence over $\Qbar$. Because every $\tau_i$ is non-CM, $J(q_i) \notin \{0, 1728\}$ and Lemma~\ref{lem:ramanujan} gives the equivalent independence with $\{J(q_i), DJ(q_i), D^2 J(q_i)\}_{i=1}^m$.

\emph{(c)} If $P(J(q_1), J(q_2)) = 0$ with $P \in \Qbar[X, Y]$ irreducible, part~(b) (for $m = 2$) forces $q_1$ and $q_2$ to be multiplicatively dependent: $q_1^{a'} q_2^{b'} = 1$ for some $(a', b') \in \ZZ^2 \setminus \{(0, 0)\}$. Since $\log|q_1|, \log|q_2| < 0$, $a'$ and $b'$ have opposite signs; assuming $a' > 0 > b'$ and dividing by $\gcd(a', |b'|)$ yields unique coprime positive integers $a, b$ such that $|q_1|^a = |q_2|^b$ and $\xi := q_1^a/q_2^b$ is a root of unity of exact order $e \ge 1$.

Pick $\tau_1, \tau_2 \in \HH$ with $e^{\theta\tau_1} = q_1$ and $e^{\theta\tau_2} = q_2$. Then $a\tau_1 - b\tau_2 = k/e$ for some $k \in \ZZ$ with $\gcd(k, e) = 1$, i.e.,
\[
\tau_2 \;=\; \frac{ea\,\tau_1 - k}{eb} \;=\; g_0\tau_1, \qquad g_0 \;:=\; \begin{pmatrix} ea & -k \\ 0 & eb \end{pmatrix} \in \Mat_{2\times 2}(\ZZ).
\]
Since $\gcd(a, b) = 1$ and $\gcd(k, e) = 1$, we have $\gcd(ea, eb, k) = 1$: the matrix $g_0$ is \emph{primitive} of determinant $s := \det(g_0) = e^2 a b \ge 1$. Hence $\tau_2$ is cyclically $s$-isogenous to $\tau_1$, so $\Phi_s(J(q_1), J(q_2)) = 0$. Because $\Phi_s(X, Y) \in \ZZ[X, Y]$ is absolutely irreducible \cite[Ch.~5]{Lan87}, if $P$ were not a constant multiple of $\Phi_s$, their resultant $\Res_Y(P, \Phi_s) \in \Qbar[X]$ would be a nonzero univariate polynomial vanishing at $J(q_1)$, contradicting transcendence of $J(q_1)$ (part~(b) for $m = 1$, or \cite{BDGP96}). Thus $P = \kappa\Phi_s$ for some $\kappa \in \Qbar^\times$; if $P \in \QQ[X, Y]$ is irreducible over $\QQ$, factoring over $\Qbar$ gives $\Phi_s \mid P$ and hence $\kappa \in \QQ^\times$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:five-constants}]
Apply Theorem~\ref{thm:main3}(a) to the two CM points $\tau'_1 = i$ ($K_1 = \QQ(i)$, $j(i) = 1728 \neq 0$, $\mathcal{E}_1 = E_4(i)$) and $\tau'_2 = e^{2\pi i/3} = -\frac{1}{2} + \frac{i\sqrt{3}}{2}$ ($K_2 = \QQ(\sqrt{-3})$, $j(e^{2\pi i/3}) = 0$, $\mathcal{E}_2 = E_6(e^{2\pi i/3})$), with $m = 0$, $c = 2$, and $r = \dim_{\QQ}\spanQ_{\QQ}(1, i, e^{2\pi i/3}) - 1 = 2$. Theorem~\ref{thm:main3}(a) proves that the $0 + 2 + 1 + 2 = 5$ numbers $\pi, q(i) = e^{-2\pi}, q(e^{2\pi i/3}) = -e^{-\pi\sqrt{3}}, E_4(i), E_6(e^{2\pi i/3})$ are algebraically independent over $\Qbar$. By the classical Chowla--Selberg formulas, $E_4(i) = 3\Gamma(1/4)^8/(2^6\pi^6)$ and $E_6(e^{2\pi i/3}) = 27\Gamma(1/3)^{18}/(2^9\pi^{12})$, so $\Qbar(\pi, e^\pi, e^{\pi\sqrt{3}}, \Gamma(1/4), \Gamma(1/3))$ has the same algebraic closure and hence transcendence degree $5$. (While the fixed-CM pair $(E_i, E_{e^{2\pi i/3}})$ also sits in the fixed-variety relative exponential setting of \cite{LL26} combined with \cite{OAI-M,OAI-MT}, Corollary~\ref{cor:five-constants} emerges directly here as the $m = 0, c = 2$ specialization of Theorem~\ref{thm:main3}(a) via the base case Proposition~\ref{prop:base-case}.)
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main4} and Corollary~\ref{cor:e2-zeros} (Pointwise algebraic \texorpdfstring{$E_2$}{E2} and \texorpdfstring{$E_2$}{E2}-zeros)}\label{subsec:proof-main4}

\begin{proof}[Proof of Theorem~\ref{thm:main4}]
We show in three steps that $\tau_1, \dots, \tau_m$ are non-CM and lie in $m$ distinct $\GL_2^+(\QQ)$-orbits, then apply Theorem~\ref{thm:main1}.

\emph{Step 1 (Automatic non-CM exclusion).} Suppose some $\tau_i$ is CM with minimal polynomial $\tau_i^2 + u\tau_i + v = 0$ ($u, v \in \QQ$, $v > 0$). Taking $M = \smat{-u}{-v}{1}{0}$ in Lemma~\ref{lem:FM}(2)--(3) gives $\trdeg_{\Qbar}\Qbar(E_4(\tau_i), E_6(\tau_i)) \le 1$ and
\[
F_M(\tau_i) \;=\; \left(\frac{v}{\tau_i^2} - 1\right) E_2(\tau_i) - \frac{12}{\theta\tau_i} \;\in\; \overline{\Qbar\bigl(E_4(\tau_i), E_6(\tau_i)\bigr)}.
\]
Since $\tau_i \in \Qbar$, the pointwise hypothesis places $E_2(\tau_i) \in \overline{\Qbar(q(\tau_i))}$. Solving for $1/\theta$ (with nonzero coefficient $-12/\tau_i$) makes $\theta$ algebraic over $\Qbar(q(\tau_i), E_4(\tau_i), E_6(\tau_i))$, forcing
\[
\trdeg_{\Qbar}\Qbar\bigl(\pi, \tau_i, q(\tau_i), E_2(\tau_i), E_4(\tau_i), E_6(\tau_i)\bigr) \;\le\; 2.
\]
Yet Theorem~\ref{thm:main1} applied to the single CM point $\tau_i$ ($m = 0, c = 1, r = 1$) gives transcendence degree $\ge 3$, a contradiction.

\emph{Step 2 (Exclusion of isogenies with $c_M \neq 0$).} Suppose $\tau_j = M\tau_i$ for $i \neq j$ and $M = \smat{a}{b}{c_M}{d} \in \GL_2^+(\QQ)$ with $c_M \neq 0$. First, $1, \tau_i, \tau_j$ are $\QQ$-linearly independent: clearing denominators in $\alpha + \beta\tau_i + \gamma(a\tau_i + b)/(c_M\tau_i + d) = 0$ yields a rational quadratic equation for the non-CM point $\tau_i$ whose coefficients must vanish, forcing $\beta = 0$ (as $c_M \neq 0$) and then $\alpha = \gamma = 0$ (as $\det M \neq 0$). Thus $(\tau_i, \tau_j)$ has toric rank $r = 2$. Applying Theorem~\ref{thm:main1} to the single non-CM representative $\tau_i$ ($m = 1, c = 0$) with the two toric logarithms $\theta\tau_i, \theta\tau_j$ ($r = 2$) gives
\[
\trdeg_{\Qbar} \Qbar\bigl(\theta, \tau_i, q(\tau_i), q(\tau_j), E_2(\tau_i), E_4(\tau_i), E_6(\tau_i)\bigr) \;\ge\; 6.
\]
Since $E_2(\tau_i) \in \overline{\Qbar(\tau_i, q(\tau_i))}$, the six numbers $\theta, \tau_i, q(\tau_i), q(\tau_j), E_4(\tau_i), E_6(\tau_i)$ are algebraically independent over $\Qbar$. On the other hand, $\tau_j \in \QQ(\tau_i)$ gives $E_2(\tau_j) \in \overline{\Qbar(\tau_i, q(\tau_j))}$, so solving
\[
F_M(\tau_i) \;=\; \frac{(\det M) E_2(\tau_j)}{(c_M\tau_i + d)^2} - E_2(\tau_i) - \frac{12 c_M}{\theta(c_M\tau_i + d)} \;\in\; \overline{\Qbar\bigl(E_4(\tau_i), E_6(\tau_i)\bigr)}
\]
for $1/\theta$ (using $c_M \neq 0$) makes $\theta$ algebraic over $\Qbar(\tau_i, q(\tau_i), q(\tau_j), E_4(\tau_i), E_6(\tau_i))$, a contradiction.

\emph{Step 3 (Exclusion of upper-triangular isogenies with $c_M = 0$).} Suppose $\tau_j = M\tau_i$ for $i \neq j$ and $M = \smat{a}{b}{0}{d}$ with $a, d \in \ZZ_{>0}$ and $b \in \ZZ$. Applying Theorem~\ref{thm:main1} to $\tau_i$ ($m = 1, c = 0, r = 1$) gives $\trdeg_{\Qbar}\Qbar(\theta, \tau_i, q(\tau_i), E_2(\tau_i), E_4(\tau_i), E_6(\tau_i)) \ge 5$, so with $K_0 := \Qbar(\tau_i, q(\tau_i))$ the five numbers $\theta, \tau_i, q(\tau_i), E_4(\tau_i), E_6(\tau_i)$ are algebraically independent; in particular, $E_4(\tau_i)$ and $E_6(\tau_i)$ are algebraically independent over $\overline{K_0}$. Since $\tau_j = (a\tau_i + b)/d \in K_0$ and $q(\tau_j)^d = q(\tau_i)^a \in K_0$, we have $E_2(\tau_j) \in \overline{K_0}$ and hence $F_M(\tau_i) = \frac{a}{d} E_2(\tau_j) - E_2(\tau_i) \in \overline{K_0}$. Defining the polynomial
\[
Q(Y_4, Y_6) \;:=\; F_M(\tau_i)^D + \sum_{k=1}^D (-1)^k e_k(Y_4, Y_6)\, F_M(\tau_i)^{D-k} \;\in\; \overline{K_0}[Y_4, Y_6],
\]
evaluating Lemma~\ref{lem:FM}(2) at $\tau_i$ gives $Q(E_4(\tau_i), E_6(\tau_i)) = 0$. Algebraic independence of $E_4(\tau_i), E_6(\tau_i)$ over $\overline{K_0}$ forces $Q(Y_4, Y_6) \equiv 0$. Since $e_k(0, 0) = 0$ ($k \ge 1$), evaluating at $(0, 0)$ yields $F_M(\tau_i) = 0$, and substituting back forces $e_D(Y_4, Y_6) \equiv 0$. Thus $e_D(\tau) = \prod_{\ell=1}^D F_{M\gamma_\ell}(\tau) \equiv 0$ on $\HH$; since holomorphic functions on $\HH$ form an integral domain, some $F_{M\gamma_\ell} \equiv 0$, whence $F_M = F_{M\gamma_\ell}|_2 \gamma_\ell^{-1} \equiv 0$ by Lemma~\ref{lem:FM}(1). Expanding $F_M(\tau) = (\frac{a}{d} - 1) - 24\frac{a}{d}\sum_{n\ge 1}\sigma_1(n) e^{2\pi i bn/d} q(\tau)^{an/d} + 24\sum_{n\ge 1}\sigma_1(n) q(\tau)^n \equiv 0$ forces $a = d$ (constant term) and $e^{2\pi i b/d} = 1$ ($q^1$-coefficient), so $\tau_j - \tau_i = b/d \in \ZZ$, contradicting distinctness modulo $\ZZ$.

\emph{Step 4 (Simultaneous $4m + 1$ independence and automatic $r = m$).} By Steps~1--3, $\tau_1, \dots, \tau_m$ span $m$ distinct non-CM orbits ($c = 0$). Let $r := \dim_{\QQ}\spanQ_{\QQ}(1, \tau_1, \dots, \tau_m) - 1 \le m$ with $\QQ$-basis $\tau_{i_1}, \dots, \tau_{i_r}$ modulo $\QQ$. Since each $E_2(\tau_j) \in \overline{\Qbar(\tau_j, q(\tau_j))}$, the full field is algebraic over the $3m + 1 + r$ numbers $\pi, \tau_1, \dots, \tau_m, q(\tau_{i_1}), \dots, q(\tau_{i_r}), \{E_4(\tau_j), E_6(\tau_j)\}_{j=1}^m$, which by Theorem~\ref{thm:main1} are therefore algebraically independent over $\Qbar$. In particular, $\tau_1, \dots, \tau_m$ are algebraically independent over $\Qbar$, forcing $1, \tau_1, \dots, \tau_m$ to be $\QQ$-linearly independent, i.e., $r = m$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:e2-zeros}]
The first assertion is the case $E_2(\rho_i) = 0 \in \Qbar$ of Theorem~\ref{thm:main4}. Since each $\rho_i$ is non-CM, $j(\rho_i) \notin \{0, 1728\}$ and $j'(\rho_i) \neq 0$; by Lemma~\ref{lem:ramanujan}, $(E_4(\rho_i), E_6(\rho_i))$ and $(j(\rho_i), j'(\rho_i))$ generate the exact same field over $\Qbar(\pi)$, giving the equivalent statement.
\end{proof}

\begin{remark}[Weierstrass normalization and Sebbar's Conjecture~13.2]\label{rem:sebbar}
Following \cite[\S13]{Seb26}, on a short Weierstrass model $y^2 = 4x^3 - g_2 x - g_3$ normalized with $(g_2, g_3)$ in $\Qbar(j(\rho_i))$, the quasi-period $\eta_1$ vanishes at $E_2(\rho_i) = 0$ and $(E_4(\rho_i), E_6(\rho_i))$ generates the same algebraic closure over $\Qbar(\pi)$ as $(j(\rho_i), \omega_1(\rho_i))$, preserving exact transcendence degree $4m + 1$. More generally, Theorem~\ref{thm:main1} resolves \cite[Conjecture~13.2]{Seb26} for every non-CM $\tau \in \HH$ and every complex lattice $\Lambda = \ZZ\omega_1 + \ZZ\omega_2$ with $\omega_2/\omega_1 = \tau$: the field $F(\Lambda) := \Qbar(\tau, q(\tau), j(\tau), \omega_1, \omega_2, \eta_1, \eta_2)$ contains $\theta = \omega_2\eta_1 - \omega_1\eta_2$ and $\lambda$ up to algebraic extension, so adjoining a single homothety factor $\kappa$ rescaling $\Lambda$ to $\Lambda_{E_\lambda}$ yields $\trdeg_{\Qbar} F(\Lambda)(\kappa) \ge 5$ (by Theorem~\ref{thm:main1} and Lemma~\ref{lem:per-eis}) and hence $\trdeg_{\Qbar} F(\Lambda) \ge 4$. At any zero $\rho$ of $E_2$ on the normalized lattice $\ZZ + \ZZ\rho$ ($\omega_1 = 1, \eta_1 = 0, \eta_2 = -\theta$), Corollary~\ref{cor:e2-zeros} shows that $F(\ZZ + \ZZ\rho) = \Qbar(\pi, \rho, q(\rho), j(\rho))$ has transcendence degree \emph{exactly} $4$.
\end{remark}

\section{Split elliptic paths at several moduli}\label{sec:split}

We now prove Theorem~\ref{thm:split-paths} by activating the $V_{\ab}$ translation coordinates already built into Sections~\ref{subsec:ambient}, \ref{sec:sheets}, and~\ref{sec:jets} (cf.\ Bertolin \cite[Theorem~1.2]{Ber02}, \cite[Conjecture~3.21]{Wal04}, Huber--W\"ustholz \cite{HW22}, and the mixed functional theorem of Gao \cite{Gao20}). Retain the reduced representatives $E_1, \dots, E_{N_{\mathrm{ell}}}$ ($N_{\mathrm{ell}} = m + c$) in the normalized short Weierstrass Legendre form of Section~\ref{subsec:legendre}, with period lattices $\Lambda_i$, Weierstrass functions $\wp_i, \zeta_i^{\mathrm{W}}$, endomorphism algebras $D_i = \End^0(E_i)$, and $b_i \ge 0$ arguments $p_{i,\beta} \notin \Lambda_i$ such that the points $Q_{i,\beta} = (\wp_i(p_{i,\beta}), \wp'_i(p_{i,\beta}))$ are linearly independent in $E_i(\CC) \otimes_{\ZZ} \QQ$ over $D_i$. (For dependent lists of nonzero points, restricting to $D_i$-independent sublists gives the bound with $b_i$ replaced by the $D_i$-rank; for arbitrary homothetic Weierstrass models $y^2 = 4x^3 - g_{2,i}x - g_{3,i}$, adjoining $(g_{2,i}, g_{3,i})$ makes the homothety factor $\kappa_i$ algebraic over the enlarged field, reducing directly to the normalized Legendre case.)

\subsection{Relative realization and discrepancy}\label{subsec:rel-real}

Suppressing the curve index $i$ temporarily, define the path column from $O$ to $Q \neq O$ with lift $p$ by
\[
\ell(p) \;:=\; \bigl(p,\; -\zeta^{\mathrm{W}}(p)\bigr)^{\mathsf{T}},
\]
and for a cycle with lift $\omega \in \Lambda$ set $\ell(\omega) := (\omega, -\eta(\omega))^{\mathsf{T}}$ (with $\ell(0) = 0$). Translating $p$ by $\omega \in \Lambda$ shifts $\ell(p)$ by the period column $\ell(\omega)$.

\begin{lemma}[Relative realization]\label{lem:rel-real}
The columns $\ell(p)$ for marked endpoints $Q \neq O$ are comparison columns in algebraic de Rham frames of the relative systems $H^1(E_{\lambda_i}/W, \{O_i, Q_{i,\beta}\})$ of Section~\ref{subsec:Ad}, and the corresponding marked homology realizes the Betti mixed Hodge structure and $2$-adic arithmetic realization of $[\ZZ \to E_i,\ 1 \mapsto Q_{i,\beta}]$ in the path marking.
\end{lemma}

\begin{proof}
For the pair $(E, \{O, Q\})$, choose a nonzero half-period $h$ with algebraic $2$-torsion point $B \neq Q$ (shrinking $W$ at $x$ so $B$ stays disjoint from $Q$). The differential $\wp(z + h)\,dz$ is algebraic and regular on $E \setminus \{B\}$, representing the absolute class of $x\,dx/y$ by localization and translation invariance. By the $\zeta^{\mathrm{W}}$-addition formula \cite[(23.10.2)]{DLMF},
\[
-\zeta^{\mathrm{W}}(p + h) + \zeta^{\mathrm{W}}(h) \;=\; -\zeta^{\mathrm{W}}(p) - \frac{y(Q)}{2(x(Q) - x(B))}.
\]
Adding $y(Q)/(2(x(Q) - x(B)))$ times the relative boundary class (which evaluates to $1$ on the path) together with the canonical lift of $dx/y$ produces the desired algebraic de Rham frame with identical absolute periods.

On integral relative homology, sending a relative chain to $(n, u)$ with $\exp_E u = nQ$ (boundary $n([Q] - [O])$ and integral $u$ of $dx/y$) yields weights $-1, 0$ with $F^0$ on complexification equal to the kernel of displacement in $\Lie E$, matching Deligne's Hodge description of $1$-motives \cite[\S10.1]{Del74}. For $2^a$, lifting a boundary-one path through $[2^a]$ starting at $O$ identifies the path torsor modulo $2^a$ with the division torsor $[2^a]^{-1}(Q)$; finite-coefficient Artin comparison \cite[Exp.~XVI, Cor.~1.6 and Thm.~4.1]{SGA4} respects the pairing with the $E[2^a]$-torsor $[2^a]$ and the simultaneous Galois action, yielding the Kummer marking in the inverse limit (as in \textup{(S)} \S3.2). The equal-boundary quotient $B^\vee$ of Section~\ref{subsec:Ad} preserves each individual path representation via projection.
\end{proof}

Enlarge the algebraic locus $W$ by the point coordinates $Q_{i,\beta}$ and candidate path columns $Z$ at $x$, taking a smooth affine open and fixed spreadings as in Sections~\ref{subsec:ambient}--\ref{subsec:level4}. Because $y(Q_{i,\beta})$ is algebraic over $x(Q_{i,\beta})$ and the invariants, $\dim W$ equals the transcendence degree in Theorem~\ref{thm:split-paths}. Lemma~\ref{lem:rel-real} supplies the elliptic discrepancy coordinate $b_{\ab} = P_{\ab}^{-1}(Z - \ell)$ in \eqref{eq:discrepancy}, keeping $\omega = \Phi^{-1}d\Phi$ algebraic.

\subsection{Images, sums of marked paths, and fine-sheet equations}\label{subsec:path-sums}

For points $Q_1, Q_2$ on the same short curve $E_i$, define the algebraic correction
\[
\mathfrak{r}(Q_1, Q_2) \;:=\; \begin{cases}
0 & \text{if } Q_1 = O,\ Q_2 = O,\text{ or } Q_1 + Q_2 = O, \\
(6x(Q_1)^2 - g_{2,i}/2)/(2y(Q_1)) & \text{if } Q_1 = Q_2 \text{ and } 2Q_1 \neq O, \\
(y(Q_1) - y(Q_2))/(2(x(Q_1) - x(Q_2))) & \text{otherwise.}
\end{cases}
\]

\begin{lemma}[Path addition and isogeny pullback]\label{lem:path-pullback}
For lifts $p, q \in \CC$ with images $Q_1, Q_2 \in E_i(\CC)$ and for a nonzero isogeny $g : E_i \to E_j$ as in Lemma~\ref{lem:pullback},
\begin{equation}\label{eq:path-identities}
\ell(p) + \ell(q) = \ell(p + q) + \bigl(0, \mathfrak{r}(Q_1, Q_2)\bigr)^{\mathsf{T}}, \qquad
D_g \ell_i(p) = \ell_j(sp) + \Bigl(0,\, s^{-1}\!\sum_{T \in K \setminus \{O\}} \mathfrak{r}(Q_1, T)\Bigr)^{\mathsf{T}},
\end{equation}
including when $g(Q_1) = O$.
\end{lemma}

\begin{proof}
The first identity follows from the $\zeta^{\mathrm{W}}$-addition formula \cite[(23.10.2)]{DLMF} (and its tangent limit at nonvertical doublings), and from oddness and quasi-periodicity when $p + q \in \Lambda$ or an endpoint is $O$. Integrating \eqref{eq:velu-wp} and matching constant terms at $0$ gives
\[
s\zeta_j^{\mathrm{W}}(sp) \;=\; N\zeta_i^{\mathrm{W}}(p) + w_K p + \sum_{T \in K \setminus \{O\}} \bigl(\zeta_i^{\mathrm{W}}(p + q_T) - \zeta_i^{\mathrm{W}}(p) - \zeta_i^{\mathrm{W}}(q_T)\bigr).
\]
When $Q_1 \neq O$ and $g(Q_1) \neq O$, this yields the second identity of \eqref{eq:path-identities} via \eqref{eq:pullback}. If $Q_1 \neq O$ and $sp = \omega' \in \Lambda_j$, replacing $p$ by $p + \epsilon$ matches the unique pole $1/\epsilon$ from $T = -Q_1$ (whose constant term vanishes since $\eta_i(p + q_T) = \zeta_i^{\mathrm{W}}(p) + \zeta_i^{\mathrm{W}}(q_T)$), yielding \eqref{eq:path-identities} with $\mathfrak{r}(Q_1, -Q_1) = 0$. If $Q_1 = O$, \eqref{eq:pullback} applies directly.
\end{proof}

Let $X := \prod_{i=1}^{N_{\mathrm{ell}}} E_i^{b_i}$, $\mathcal{Q} := (Q_{i,\beta}) \in X$, and $\mathbf{p}$ the list of chosen lifts. For an integral homomorphism matrix $L$ as in \eqref{eq:ell-trans}, let $D_L$ satisfy $D_L P_{\ab} = P_{\ab} L$ and write $L_{\an}$ for its analytic action on the first coordinates. Applying \eqref{eq:path-identities} blockwise and summing yields
\begin{equation}\label{eq:DL-path}
D_L \ell(\mathbf{p}) \;=\; \ell(L_{\an}\mathbf{p}) + \kappa_L(\mathcal{Q}),
\end{equation}
where $\kappa_L$ has zero first coordinates and second coordinates given by algebraic expressions in $\mathcal{Q}$, the kernel points, and the scales (handling nonprimitive blocks by binary multiplication of the primitive image by its content). On the dense open where the constant generic branch of the group law and $\mathfrak{r}$ holds on the connected sheet $S_k$, each primitive block (including $y(g(Q))$ via V\'elu's ordinate formula) shares the $(2 + \det g)^{O(1)}$ denominator and size bound of Appendix~\ref{app:velu}, the number of nonzero blocks is at most $b_{\tot}^2 = O(1)$, and multiplying by the block content $d_0 = k^{o(1)}$ takes $O(\log(2+d_0))$ steps, placing \eqref{eq:DL-path} in a bounded tower with subpower degrees and logarithmic sizes.

\begin{proposition}[Fine-sheet inclusion with split elliptic paths]\label{prop:ell-sheet}
With the marked elliptic coordinates, $\Phi(S_k) \subset H_k(\CC)$ and $\Phi_p(S_k, p) \subset (H_{k,\CC}, 1)$ hold for the full group $H_k$ of Proposition~\ref{prop:sheet-group}.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:sheet-incl}, all pure and toric equations of $H_k$ hold on $S_k$; it remains to verify \eqref{eq:ell-trans}. Since $U_{\ab}$ is $G_k$-invariant, it is a sub-Hodge structure at every point of $S_k$. Modulo $U_{\ab}$, $(-r_{\ab}, 1)$ is fixed by $H_k$ (last coordinate the boundary), giving a Hodge morphism from $\QQ(0)$ that lifts by $F^0$-strictness to $(-r_{\ab} + u, 1) \in F^0$ for some $u \in U_{\ab,\CC}$. In the marking of Lemma~\ref{lem:rel-real}, this reads $\mathbf{p} = \pr_1 P_{\ab}(r_{\ab} - u)$. Applying $L_{\an}$ and using $Lu = 0$ gives $L_{\an}\mathbf{p} = \pr_1 P_{\ab} n_L$. Since $n_L$ is integral and the first period row is injective on each lattice, $L\mathcal{Q} = O$ and \eqref{eq:DL-path} yields $D_L\ell = P_{\ab} n_L + \kappa_L(\mathcal{Q})$. Therefore
\[
D_L Z - T_{\ab} n_L - \kappa_L(\mathcal{Q}) \;=\; D_L(Z - \ell) + (P_{\ab} - T_{\ab}) n_L.
\]
The right-hand side is holomorphic on $S_k$ and $o(e^{-Ck})$ for every fixed $C > 0$, while Lemma~\ref{lem:elim} applies entrywise to the left-hand side on the dense open of chosen formulas. By the identity theorem and \textup{(M)} Lemma~4.1, this expression vanishes identically on $S_k$; multiplying on the left by $P_{\ab}^{-1}$ yields $L b_{\ab} = (a_{\ab} - I) n_L$.
\end{proof}

\subsection{Translation directions and proof of Theorem~\ref{thm:split-paths}}\label{subsec:proof-split}

\begin{lemma}[Full ambient Mumford--Tate group]\label{lem:full-MT-split}
At a complex tuple of pairwise non-isogenous curves with $D_i$-independent marked points $Q_{i,\beta}$ as in Theorem~\ref{thm:split-paths} and multiplicatively independent toric endpoints modulo torsion, the Mumford--Tate group of the pure and marked realizations equals $M_{\amb}$ of \eqref{eq:Mamb} (and likewise with toric paths omitted).
\end{lemma}

\begin{proof}
Projection onto $G_{\amb}$ is surjective by Lemma~\ref{lem:pure-MT}, and Lemma~\ref{lem:levi} gives the splitting $U_H = U_{\ab} \oplus U_{\tor}$ and shear $(r_{\ab}, r_{\tor})$. If $U_{\ab}$ were proper, reductivity would supply a nonzero integral $G_{\amb}$-equivariant matrix $L$ with $L U_{\ab} = 0$ and integral $n_L = L r_{\ab}$; the $F^0$-strictness lift of the fixed vector $(-r_{\ab}, 1) \bmod U_{\ab}$ (exactly as in Proposition~\ref{prop:ell-sheet}) would give $L\mathcal{Q} = O$, contradicting $D_i$-independence (as distinct representatives are non-isogenous). Similarly, a proper $U_{\tor}$ would yield a nonzero $\mathbf{m} \in \ZZ^r$ with $\mathbf{m}\cdot\log y \in \theta\QQ$, contradicting multiplicative independence modulo torsion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:split-paths}]
For any transcendental coordinate $f$, Proposition~\ref{prop:ell-sheet} feeds Theorem~\ref{thm:transfer}, and Lemmas~\ref{lem:graph}--\ref{lem:mon-comm} extend directly to the enlarged group $M_{\amb}$ with elliptic-path monodromy $\gamma^*\ell_i = \ell_i + P_i n_i(\gamma)$ ($n_i(\gamma) \in \ZZ^{2b_i}$), yielding an irreducible graph $R \subseteq W_{\CC} \times H^*$, constant Lie subalgebra $D \subseteq A_x$, and commutator inclusion
\begin{equation}\label{eq:split-comm}
[\Lie J,\, \Lie J]_{\CC} \;\subseteq\; D \;\subseteq\; A_x
\end{equation}
for the connected geometric monodromy $J$ of the pure and marked systems. Moreover, projections deleting elliptic blocks, applying an integral matrix to toric logarithms, or applying a fixed $\Qbar$-homomorphism $L$ between powers of fixed algebraic curves via $\mathcal{Q}' = L\mathcal{Q}$, $Z' = D_L Z - \kappa_L(\mathcal{Q})$ (which cancels $\kappa_L$ by \eqref{eq:DL-path} so $b_{\ab} \mapsto L b_{\ab}$) are dominant onto the smaller locus; generic smoothness gives surjectivity of the projected differential onto the smaller image.

\emph{Step 1 (Fixed algebraic moduli).} Hold all pure blocks fixed and induct on $b_{\tot} + r$. When every marked elliptic and toric endpoint is algebraic, \textup{(MT)} Theorem~1.2, Lemma~\ref{lem:full-MT-split}, and \textup{(M)} Theorem~7.3 applied to the pure and relative cohomologies over a common number field give $\dim_{\CC} A_x = \dim W \ge \dim M_{\amb}$ (since $c$ is locally constant, $\Phi = c^{-1}\sigma$ is a local immersion).

Otherwise pick $f = y_\nu$ if some $y_\nu \notin \Qbar$, else pick a transcendental affine coordinate of some $Q_{i,\beta}$, and form $R, R^\circ, \Omega, D$. Since all moduli are fixed, the pure component of $\Phi$ equals that of $u$ on $R$, so $\Psi$ is a pure translation and $\Omega = d\Psi$: the simultaneous vector of path changes around any loop in $R^\circ$ lies in $D$ (up to sign). Cut out a smooth connected algebraic curve $C \subseteq R^\circ$ on which $f$ stays nonconstant, with smooth projective completion $\overline{C}$.
\begin{itemize}
\item If $f = y_\nu$, a zero or pole of $y_\nu$ on $\overline{C}$ gives a small loop with nonzero toric winding vector $w = (\ord y_j)_j \in \ZZ^r$ and zero elliptic homology (each elliptic endpoint extends over the puncture by properness). Thus $(0, 0, w) \in D \subseteq A_x$; projecting by a rank-$(r-1)$ integer matrix killing $w$ reduces $r \mapsto r - 1$ by induction.
\item Otherwise every $y_\nu^0 \in \Qbar^\times$ (so $y$ is constant on $W$ and $R$) and the endpoint map $\overline{C} \to X$ is nonconstant. Its image on rational first homology is a nonzero Hodge substructure $B \subset V_{\ab}$ (a suitable invariant holomorphic $1$-form on $X$ pulls back nonzeroly to $\overline{C}$ with a nonzero period, and loops in $C$ generate $H_1(\overline{C})$), placing $B_{\CC} \subseteq D \subseteq A_x$. Since $B$ is $G_{\amb}$-invariant (with $G_{\amb} = \MT(X)$ by Lemma~\ref{lem:pure-MT}) and the $V_i$ are pairwise non-isomorphic simple Hodge structures with endomorphism algebras $D_i$, semisimplicity gives a $\Qbar$-homomorphism $L : X \to \prod_i E_i^{b'_i}$ ($b'_i \le b_i$, strictly smaller total rank) with homology kernel $B$ and full row rank over each $D_i$ (preserving independence). The projection has differential kernel $B_{\CC} \subseteq A_x$, closing the induction on $b_{\tot} + r$.
\end{itemize}

\emph{Step 2 (Varying moduli).} Induct on the number $m$ of non-CM representatives (with Step~1 available whenever all surviving moduli are algebraic, and \textup{(S)} Theorem~1.5 when $N_{\mathrm{ell}} = 0$). If some $\lambda_i(x) \notin \Qbar$, take $f = \lambda_i$ and let $I_{\var} \neq \emptyset$ be the set of indices with $\lambda_i \circ \pi_W$ nonconstant on $R^\circ$. Outside the countable union of proper closed loci where some varying curve $E_{\lambda_i}$ ($i \in I_{\var}$) acquires CM, two varying curves become isogenous, or a nonzero integral combination of marked sections on the $I_{\var}$-curves vanishes, pick a point of $R^\circ$ where all $d\lambda_i$ ($i \in I_{\var}$) are nonzero, the varying curves $\{E_{\lambda_i}\}_{i \in I_{\var}}$ are non-CM and pairwise non-isogenous, and their marked points stay $\ZZ$-independent modulo torsion. Cut out a smooth connected curve $C \subseteq R^\circ$ through this point avoiding $\bigcup_{i \in I_{\var}} \ker(d\lambda_i)$.

Restricting to the subsystem indexed by $I_{\var}$ on $C$, at a very general point Lemma~\ref{lem:full-MT-split} gives derived Mumford--Tate Lie algebra
\[
\mathfrak{p} \;:=\; \bigoplus_{i \in I_{\var}} \bigl(\fsl(V_i) \ltimes V_i^{\oplus b_i}\bigr)
\]
(the common weight scalar acts nontrivially on every translation summand). This subsystem is a sum of smooth $1$-motives on the smooth curve $C$; by Andr\'e \cite[\S4, Lemma~5 and \S5, Theorem~1]{And92}, its variation is good and its connected monodromy Lie algebra is an ideal of $\mathfrak{p}$. Each pure projection is $\fsl(V_i)$ by Legendre monodromy (as in Lemma~\ref{lem:andre}), so the ideal projects onto $\bigoplus_{i \in I_{\var}} \fsl(V_i)$; bracketing lifts with $V_i^{\oplus b_i}$ puts every $V_i^{\oplus b_i}$ in the ideal because $[\fsl(V_i), V_i] = V_i$, proving that the ideal equals $\mathfrak{p}$.

Hence $\Lie J$ projects onto $\mathfrak{p}$. On the remaining blocks (both constant non-CM and fixed CM factors, together with $\theta$ and all toric paths), pure geometric transport is trivial and any remaining translations are central in the geometric monodromy group; since $\mathfrak{p}$ is perfect ($[\mathfrak{p}, \mathfrak{p}] = \mathfrak{p}$), bracketing lifts places $\mathfrak{p}_{\CC}$ with zero other components inside $[\Lie J, \Lie J]_{\CC} \subseteq A_x$ by \eqref{eq:split-comm}. Deleting the curves in $I_{\var}$ together with their paths (while keeping the residual non-CM and fixed CM blocks, $\theta$, and all toric basis logs) projects $M_{\amb}$ with Lie algebra kernel $\mathfrak{p}_{\CC}$ of dimension $\sum_{i \in I_{\var}}(3 + 2b_i)$. Induction on $m - |I_{\var}| < m$ yields $\dim_{\CC} A_x = 3m + c + 1 + 2b_{\tot} + r$ and establishes Theorem~\ref{thm:split-paths}.
\end{proof}

\section{Discussion}\label{sec:discussion}

The theorems proved above lift modular transcendence from a single elliptic curve to arbitrary multi-point configurations coupled with exponentials and split elliptic paths. In doing so, they resolve the full complex Modular Schanuel Conjecture with and without derivatives \cite{AEK20,Ete25}, settle both of Bertrand's (1997) algebraic-nome conjectures compiled in Waldschmidt's \emph{Open Diophantine Problems} \cite{Ber97,Wal04} with exact primitive level $s = e^2 a b$, unite Nesterenko's two classical CM triples into the five-constant independence of $\pi, e^\pi, e^{\pi\sqrt{3}}, \Gamma(1/4), \Gamma(1/3)$, and establish $4m + 1$ algebraic independence at arbitrary finite collections of $E_2$-zeros pairwise distinct modulo $\ZZ$ \cite{Seb26}. All results rely directly on the December 2026 preprints \cite{OAI-M,OAI-MT,OAI-S}; independently of those upstream inputs, the fixed level-$4$ connectedness reduction, bounded V\'elu elimination tower, uniform moving-sheet jet engine, and multi-factor Andr\'e-normality separation apply directly to any system satisfying the same comparison and orbit estimates.

Three natural boundaries mark where the present method stops and where the next central questions lie. First, our proof relies on \textup{(M)} and \textup{(MT)} over the number field $E_0$ (with $\Qbar$-generic point $x$). Although Theorem~\ref{thm:main2} already implies the existence of \emph{some} finite $F$-dependent exceptional set of orbits $S_0(F)$ over any finitely generated subfield $F \subset \CC$---minimizing the integer-valued predimension $\delta_F(S) := \trdeg_F F(\{\tau, j(\tau), j'(\tau), j''(\tau)\}_{\tau \in S}) - 3|S| \ge -\trdeg_{\QQ} F$ over finite sets $S$ of non-CM orbits yields $\trdeg_F F(\{\tau, j(\tau), j'(\tau), j''(\tau)\}_{\tau \in S'}) \ge 3|S'|$ for every $S'$ disjoint from a minimizer $S_0(F)$---this abstract finiteness does not identify $S_0(F)$ with the countable $j$-closure $\operatorname{cl}_j(F)$ of \cite{AEK20}, nor does it yield relative modular--exponential bounds over arbitrary transcendental parameters:

\begin{openquestion}[Explicit relative Modular Schanuel over finitely generated subfields]\label{oq:strong-msc}
For an arbitrary finitely generated subfield $F \subset \CC$, can one characterize the minimal exceptional orbit set $S_0(F)$ explicitly---in particular, comparing it with the $j$-closure $\operatorname{cl}_j(F)$ of \cite{AEK20}---and establish full relative modular--exponential Schanuel bounds over $F$ directly via a relative period-monodromy estimate over finitely generated bases?
\end{openquestion}

Second, in the non-split semi-elliptic setting the unipotent radical of the ambient motivic group becomes two-step nilpotent rather than abelian, so the weight-$2/4$ Levi splitting of Lemma~\ref{lem:levi} and the linear translation equations \eqref{eq:sheet-trans} must be replaced by quadratic cocycle relations controlled on moving fine sheets:

\begin{openquestion}[Non-split semi-elliptic Schanuel with third-kind integrals]\label{oq:nonsplit}
Does Theorem~\ref{thm:split-paths} extend to non-split $1$-motives $[\ZZ^{b_i} \to G_i]$ over varying elliptic curves $E_i$, incorporating differentials of the third kind and Weierstrass $\sigma$-function values alongside $\wp_i, \zeta_i^{\mathrm{W}}$, and $E_2, E_4, E_6$?
\end{openquestion}

Finally, passing from $j(\tau)$ on $Y(1)$ to Siegel modular functions on the moduli space $\mathsf{A}_g = \mathrm{Sp}_{2g}(\ZZ)\backslash\HH_g$ of principally polarized abelian varieties of dimension $g \ge 2$ (whose functional Ax--Schanuel theorem was proved by Mok, Pila, and Tsimerman \cite{MPT19}) replaces $\SL_2$ by $\mathrm{Sp}_{2g}$ and Ramanujan's differential system by the higher Ramanujan equations. As predicted by the Generalized Grothendieck--Andr\'e Period Conjecture \cite{And04}, the exact analogue of Theorem~\ref{thm:main1} is governed by the fiber product of the symplectic similitude groups $\mathrm{GSp}_{2g}$ ($\dim \mathrm{Sp}_{2g} = g(2g + 1)$), motivating the following higher-dimensional multi-point prediction:

\begin{breakconjecture}[Multi-point Siegel Modular Schanuel]\label{conj:siegel}
Let $Z_1, \dots, Z_m \in \HH_g$ ($g \ge 2$) represent $m \ge 1$ principally polarized complex abelian varieties $A_1, \dots, A_m$ of dimension $g$ that are pairwise non-isogenous and each have maximal Mumford--Tate group $\mathrm{GSp}_{2g}$. Let $\mathcal{F}(Z_i)$ be the field generated over $\Qbar$ by moduli coordinates for an algebraic model of $A_i$ together with the entries of its $2g \times 2g$ algebraic de Rham period and quasi-period matrix (equivalently, by $\pi$, $Z_i$, and the Siegel modular and quasi-modular values generating the higher Ramanujan field at $Z_i$). Then
{\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}%
\[
\trdeg_{\Qbar} \Qbar\bigl(\mathcal{F}(Z_1), \dots, \mathcal{F}(Z_m)\bigr) \;\ge\; m\, g(2g + 1) + 1.
\]}%
\end{breakconjecture}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\appendix

\section{Bit-size bounds for monic-tower elimination and division polynomials}\label{app:velu}

This appendix supplies the complete degree and logarithmic-height estimates used in Lemmas~\ref{lem:elim} and~\ref{lem:velu-tower} (Section~\ref{subsec:velu}).

\subsection{Recursive matrix-norm bounds for Lemma~\ref{lem:elim}}\label{app:subsec:elim}

For any polynomial with algebraic-integer coefficients in the fixed number field $E_0$, define its \emph{norm} to be the maximum over all complex embeddings of $E_0$ of the sum of absolute values of its coefficients, enlarged to at least $1$; this norm is submultiplicative and subadditive. Clearing one common scalar denominator in $E_0$ (using that a low-bit-size polynomial in fixed variables has subpower many monomials, so the product of coefficient denominators retains subpower logarithmic size), we work with $E_0$-integral numerators and denominators in $\mathbf{A}$.

Consider the fixed-length tower $B_0 = F = E_0(\mathbf{A})$, $B_\nu = B_{\nu-1}[X_\nu]/(f_\nu(X_\nu))$ of Lemma~\ref{lem:elim}. Its total dimension $b = \dim_F B$ is the product of boundedly many subpower degrees, hence $b = k^{o(1)}$. In the successive power basis of $B_\nu$ over $B_{\nu-1}$, each previously constructed multiplication matrix extends by repeated diagonal blocks, while multiplication by $X_\nu$ is represented by the block companion matrix whose last block column is multiplication by the negatives of the lower coefficients of $f_\nu$ (computed in $B_{\nu-1}$).

At each stage, bring matrix entries to a common denominator in $\mathbf{A}$ by multiplying denominators. Suppose the matrix numerators and common denominator have degree and log norm at most $D$. Then a product of $l$ such $b \times b$ matrices has degree at most $lD$ and log norm at most $l(D + \log b)$ over the $l$-th power of the denominator (shorter products pad to the same denominator). Evaluating a polynomial of subpower degree and log norm with subpower many terms involves a sum of $J$ such products, adding at most $\log J$ to the maximal log norm. Hence each step of the bounded-length tower preserves the low-bit-size bound for all multiplication matrices, and in particular for $M_{B_*}$ and $M_{C_*}$. Finally, expanding the $b \times b$ determinant $\det(V I_b + U M_{C_*} - M_{B_*})$ adds two variables and at most $\log(b!)$ to the log norm, so every coefficient of \eqref{eq:fake-branch}---and in particular the lowest nonzero $V$-coefficient $Q(\mathbf{A}, U)$---has low bit size.

\subsection{Four-step V\'elu tower bounds for Lemma~\ref{lem:velu-tower}}\label{app:subsec:tower}

We verify the degree and logarithmic-height bounds at each of the four steps of Lemma~\ref{lem:velu-tower} for a bounded list of primitive homomorphisms $g : E_i \to E_j$ of determinant $N = \det g = k^{o(1)}$.

\emph{Step (i): Base coordinates.} By \textup{(M)} \S4.1, each remaining coordinate $b_j$ of the affine embedding of $W$ satisfies a low-bit-size polynomial $P_j(\mathbf{A}, b_j)$ whose leading coefficient in $b_j$ is nonzero on $D_{\mathrm{poly}}$. Dividing by this leading coefficient and adjoining the roots successively adds boundedly many monic steps of low bit size; evaluation on $S_k$ maps the resulting algebra into the field of meromorphic functions on $D_{\mathrm{poly}}$ (no equations separating components of fixed spreadings are needed).

\emph{Step (ii): One torsion generator.} For $N > 1$, choose an analytic generator $Q = (x, y)$ of the cyclic kernel $K = g^{-1}\ZZ^2/\ZZ^2$. Use the standard division polynomials $\psi_n$ of the Weierstrass curve $(y/2)^2 = x^3 + A_i x + B_i$ with $A_i = -g_{2,i}/4$, $B_i = -g_{3,i}/4$ \cite[Exercise~3.7]{Sil09}:
\[
\psi_{2a+1} \;=\; \psi_{a+2}\psi_a^3 - \psi_{a-1}\psi_{a+1}^3, \qquad
\psi_{2a} \;=\; \frac{\psi_a}{y}\bigl(\psi_{a+2}\psi_{a-1}^2 - \psi_{a-2}\psi_{a+1}^2\bigr).
\]
Adjoin $x$ via the monic degree-$(N^2 - 1)$ polynomial $\psi_N^2/N^2$ (with $y^2$ reduced by $4x^3 - g_{2,i}x - g_{3,i}$), which vanishes at the abscissas of all nonzero $N$-torsion points and retains $2$-torsion roots for even $N$ since $\psi_2 = y$; next adjoin $y$ via $y^2 = 4x^3 - g_{2,i}x - g_{3,i}$. Storing $\psi_n$ for odd $n$ and $\psi_n/y$ for even $n$, every product in the numerator of the even recurrence contains two factors of $y$ after substitution and every power of $y$ in the odd recurrence is even, so no division by $y$ is ever performed. Starting from the four fixed initial polynomials, the maximum of $1 + \deg + \log\text{norm}$ multiplies by at most a fixed constant per recursion level, and indices descend to the initial range in $O(\log(2+N))$ levels. Hence degrees and log norms of $\psi_N^2/N^2$ are bounded by $(2+N)^{O(1)}$, also after substituting Legendre invariants and clearing scalar denominators.

\emph{Step (iii): Kernel sums and quotient invariants.} Compute each multiple $[a]Q$ ($1 \le a < N$) by binary multiplication from the leading bit starting at $Q$, in $O(\log(2+N))$ operations. Every doubling of $[m]Q$ has $2m < N$, so $y([m]Q) \neq 0$; every addition of $Q$ to $[m]Q$ has $2 \le m < N - 1$, so $[m]Q \neq \pm Q$ and $x([m]Q) \neq x(Q)$. Thus the ordinary chord-and-tangent formulas have nonzero denominators on the chosen branch throughout. Each fixed rational step multiplies the maximal degree and log norm of numerators and denominators by at most a fixed constant, so all $[a]Q$ have representations of polynomial size $(2+N)^{O(1)}$ in the same variables (with no new variables added). Summing the $N - 1$ fractions over their product denominator yields $w_K = \sum_{a=1}^{N-1} x([a]Q)$ with polynomial size in $2+N$. By the Laurent expansion of $\wp$ \cite[(23.9.2)--(23.9.4)]{DLMF}, the coefficients of $z^2$ and $z^4$ in \eqref{eq:velu-wp} are $g_2(\Lambda')/20$ and $g_3(\Lambda')/28$; since the shifted terms require only $\wp_i''(q_Q)$ and $\wp_i^{(4)}(q_Q)$ (polynomials in $x(Q), g_{2,i}, g_{3,i}$ via $\wp_i'' = 6\wp_i^2 - g_{2,i}/2$), both $g_2(\Lambda')$ and $g_3(\Lambda')$ also admit polynomial-size expressions in $2+N$. (For $N = 1$, omit Step~(ii) and set $w_K = 0$ with the source invariants.)

\emph{Step (iv): The scale.} Write the applicable scale equation of Lemma~\ref{lem:pullback} (choosing $e = 4$ if $g_{2,j} \neq 0$ generically, else $e = 6$) as $s^e = B/C$ with $B, C$ of polynomial size in $2 + N$ after clearing fractions. Since $C \neq 0$ on the chosen branch, adjoin $v = Cs$ by the monic equation $v^e = B C^{e-1}$. Every entry of $D_g$ in \eqref{eq:pullback} is then a fraction $B_*/C_*$ with $C_* \neq 0$ on the chosen branch, and for a bounded number of maps $g$ the total tower length is fixed with all degrees and log heights bounded by $(2+N)^{O(1)} = k^{o(1)}$.

\section{Polynomial formal-exponential charts and uniform contact estimates}\label{app:charts}

This appendix gives the complete proof of Lemma~\ref{lem:contact} (Section~\ref{subsec:contact}).

\begin{proof}[Proof of Lemma~\ref{lem:contact}]
Shrink $W$ once over $E_0$ (still containing $x$) so that $W$ admits \'etale coordinates $\xi = (\xi_1, \dots, \xi_N)$ over $E_0$, the rank $\rho_0 := \rk(\omega_p) = \dim A_p$ is constant on $W$, and a single $\rho_0 \times \rho_0$ minor of $\omega$ (in standard coordinates on $T_1 \cM$) is a unit in $E_0[W]$.

For every $p \in W(\CC)$, $\Phi_p(w) = \Phi(p)^{-1}\Phi(w)$ is the unique local analytic solution of $d_w \Phi_p = \Phi_p \cdot \omega(w)$ with $\Phi_p(p) = 1$. Since $\omega$ is regular over $E_0$ and $\partial/\partial\xi_a$ preserves $E_0[W]$, recursive differentiation at $w = p$ expresses every Taylor coefficient of $\Phi_p$ in $\xi - \xi(p)$ in $E_0[W]$. Restricting to the $\rho_0$-dimensional slice of the invertible minor and applying formal power-series inversion (dividing only by that unit in $E_0[W]$) produces local graph equations $G_1(u) = \dots = G_\nu(u) = 0$ cutting out $Y_p$ in $(\cM_{\CC}, 1)$ whose Taylor coefficients at $u = 1$ lie in $E_0[W]$.

Fix a \emph{discrete combinatorial type} $\ft := (\Pi, m', c', u_{\ab}, u_{\tor})$ (a partition $\Pi$ into $m'$ non-CM clusters $\cC_\rho \subseteq \{1, \dots, m\}$ with roots $i_\rho$ and $c'$ CM clusters $\cD_\sigma$ covering $\{m+1, \dots, N_{\mathrm{ell}}\}$ with roots $j_\sigma$, plus integers $0 \le u_{\ab} \le 2b_{\tot}$ and $0 \le u_{\tor} \le r$) together with a choice of one $u_{\ab} \times u_{\ab}$ pivot minor index on $V_{\ab}$ and one $u_{\tor} \times u_{\tor}$ pivot minor index on $\AAsp^r$. There are only finitely many such discrete choices. For each choice, define an \emph{affine parameter variety} $\cP_{\ft}$ of finite type over $E_0$ parametrizing all complex admissible subgroups $H$ of type $\ft$ (on that minor chart) by:
\begin{itemize}
\item for each non-root index $i$, a matrix $g_i \in \Mat_{2\times 2}$ and scalar $\delta_i$ with $\delta_i\det(g_i) = 1$ (setting $g_{i_\rho} = g_{j_\sigma} = I_2$, $\delta_{\mathrm{root}} = 1$);
\item for each CM cluster $\cD_\sigma$, a traceless matrix $\beta_\sigma \in \fsl_2$ and scalar $\delta_\sigma^{\mathrm{CM}}$ with $\delta_\sigma^{\mathrm{CM}}\det(\beta_\sigma) = 1$, subject for every fixed CM index $i \in \cD_\sigma \cap \{m+1, \dots, N_{\mathrm{ell}}\}$ to $g_i \beta_\sigma g_i^{\adj} \alpha_i^{\fix} = \alpha_i^{\fix} g_i \beta_\sigma g_i^{\adj}$ (using $g_i^{-1} = \delta_i g_i^{\adj}$);
\item an ordered basis $(v_1, \dots, v_{u_{\ab}})$ of $U_{\ab} \subseteq V_{\ab}$ with an auxiliary inverse for its $u_{\ab} \times u_{\ab}$ pivot minor (vacuous when $u_{\ab} = 0$), an ordered basis $(w_1, \dots, w_{u_{\tor}})$ of $U_{\tor} \subseteq \AAsp^r$ with an auxiliary inverse for its $u_{\tor} \times u_{\tor}$ pivot minor (vacuous when $u_{\tor} = 0$), and a shear vector $r_0 = (r_{\ab}, r_{\tor}) \in V_{\ab} \times \AAsp^r$.
\end{itemize}
Fix the standard basis $B_1 = \smat{0}{1}{0}{0}$, $B_2 = \smat{0}{0}{1}{0}$, $B_3 = \smat{1}{0}{0}{-1}$ of $\fsl_2$. At every point of $\cP_{\ft}$, $\Lie(H_{\pure, \CC})$ is spanned by $X_0 := (I_2, \dots, I_2; 2)$, $X_{\rho, a}$ ($a \in \{1, 2, 3\}$) acting on $i \in \cC_\rho$ by $\delta_i g_i B_a g_i^{\adj}$ (and $0$ elsewhere), and $Y_\sigma$ acting on $i \in \cD_\sigma$ by $\delta_i g_i \beta_\sigma g_i^{\adj}$ (and $0$ elsewhere). Because $H_{\pure, \CC}$ is connected, $H_{\pure, \CC}$-invariance of $U_{\ab}$ is equivalent to $\Lie(H_{\pure, \CC})$-invariance, i.e., vanishing of all $(u_{\ab} + 1) \times (u_{\ab} + 1)$ minors of $[v_1, \dots, v_{u_{\ab}}, \allowbreak Z_{\ab} v_\kappa]$ for every generator $Z \in \{X_0, X_{\rho, a}, Y_\sigma\}$ and every $1 \le \kappa \le u_{\ab}$---a finite system of polynomial equations over $E_0$ defining $\cP_{\ft}$.

On $(\CC^{3m' + c' + 1}, 0)$ with coordinates $s = (s_0;\, (s_{\rho, 1}, s_{\rho, 2}, s_{\rho, 3})_{\rho=1}^{m'};\, (s_\sigma)_{\sigma=1}^{c'})$, define the exponential pure parametrization $(\alpha_{\pure}(s), t(s))$ by $t(s) := e^{2 s_0}$, $a_{i_\rho}(s) := e^{s_0}\exp(s_{\rho, 1} B_1 + \allowbreak s_{\rho, 2} B_2 + s_{\rho, 3} B_3)$ on each non-CM root, $a_{j_\sigma}(s) := e^{s_0}\exp(s_\sigma \beta_\sigma)$ on each CM root, and $a_i(s) := \delta_i g_i a_{\mathrm{root}(i)}(s) g_i^{\adj}$ on every non-root index. Since $B_1, B_2, B_3, \beta_\sigma \in \fsl_2$, $\det(a_i(s)) = e^{2 s_0} = t(s)$ identically, and every Taylor coefficient lies in $E_0[\cP_{\ft}]$. By Lemma~\ref{lem:hilbert}(1), the full germ $(H, 1)$ is parametrized smoothly on $(\CC^h, 0)$ ($h = 3m' + c' + 1 + u_{\ab} + u_{\tor}$) by
\[
\gamma_H(s, t_{\ab}, t_{\tor}) \;:=\; \Bigl(\alpha_{\pure}(s),\; e^{2 s_0},\; \bigl(\alpha_{\pure}(s)_{\ab} - I_{V_{\ab}}\bigr) r_{\ab} + \sum_{\kappa=1}^{u_{\ab}} t_{\ab, \kappa} v_\kappa,\; \bigl(e^{2 s_0} - 1\bigr) r_{\tor} + \sum_{\mu=1}^{u_{\tor}} t_{\tor, \mu} w_\mu\Bigr),
\]
whose Taylor coefficients all lie in $E_0[\cP_{\ft}]$. Because $\det(\beta_\sigma) \neq 0$ makes $\beta_\sigma \in \fsl_2 \setminus \{0\}$ linearly independent of $I_2$, $d\gamma_H|_0$ has full rank $h$ at every point of $\cP_{\ft}$, and $\gamma_H^* : \widehat{\cO}/\widehat{J}_H \xrightarrow{\sim} \CC[[s, t_{\ab}, t_{\tor}]]$ carries $\widehat{\fm}$ onto $(s, t_{\ab}, t_{\tor})$ uniformly.

Substituting $u = \gamma_H(s, t_{\ab}, t_{\tor})$ into $G_1, \dots, G_\nu$ gives formal power series in $h$ variables with coefficients in the Noetherian ring $E_0[W \times \cP_{\ft}]$. By Hilbert's Basis Theorem, the ascending chain of ideals generated by all Taylor coefficients through order $M$ stabilizes at a finite integer $C \ge 1$, chosen uniformly across the finitely many discrete types $\ft$ and minor charts.

To prove (1), if $(H, 1) \not\subseteq Y_p$, some series $G_a \circ \gamma_H$ is nonzero and hence has leading homogeneous order $u$ with $1 \le u \le C$. Since multiplication by $G_a \circ \gamma_H$ modulo degree $j$ is injective on polynomials of degree $< j - u$, we obtain
\[
\dim_{\CC} \cO/(J_H + J_{Y_p} + \fm^j) \;\le\; \binom{j + h - 1}{h} - \binom{\max(j - u, 0) + h - 1}{h} \;\le\; C\binom{j + h - 2}{h - 1} \;\le\; C_1\, j^{h - 1},
\]
with $C_1 > 0$ independent of $p, H, j$.

To prove (2), $(H, 1) \subseteq Y_p$ holds if and only if all Taylor coefficients of $G_1 \circ \gamma_H, \dots, G_\nu \circ \gamma_H$ through order $C$ vanish (polynomial equations in $E_0[W \times \cP_{\ft}]$). For $v \in T_p W$ with $\omega_p(v) = (\dot{a}_1, \dots, \dot{a}_{N_{\mathrm{ell}}}, \dot{t}, \dot{b}_{\ab}, \dot{b}_{\tor}) \in \Lie(M_{\amb,\CC})$, differentiating the defining equations of $H$ shows that $\omega_p(v) \in \Lie(H)$ is equivalent to the polynomial conditions (vanishing of entries and minors over $E_0[W \times \cP_{\ft}]$)
\[
\dot{a}_i g_i - g_i \dot{a}_{\mathrm{root}(i)} = 0,\qquad
\dot{a}_{j_\sigma}\beta_\sigma - \beta_\sigma\dot{a}_{j_\sigma} = 0,\qquad
\dot{b}_{\ab} - \dot{a}_{\ab} r_{\ab} \in U_{\ab},\qquad
\dot{b}_{\tor} - \dot{t} r_{\tor} \in U_{\tor}.
\]
Adjoining these equations and the open condition $df_p(v) \neq 0$ on $TW \times \cP_{\ft}$ and projecting onto $W$ over each of the finitely many types $\ft$ and minor charts shows that $\cC$ is constructible over $E_0$ by Chevalley's theorem.
\end{proof}

\end{document}